\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,listings,xcolor}
\usepackage[margin=25mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,bookmarksnumbered=true,pdfauthor={Jérôme Nicolas},
 pdftitle={A proof of the one-parameter Böttcher–Wenzel conjecture for q >= -1 and for structured matrices when q < -1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\F}{\mathrm F}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\K}{\mathscr K}

\newcommand{\Ran}{\operatorname{Ran}}

\newcommand{\rank}{\operatorname{rank}}
\makeatletter
\let\l@frontmatter\l@section
\def\toclevel@frontmatter{0}
\def\toclevel@part{0}
\renewcommand*{\l@section}{\@dottedtocline{1}{1.7em}{2em}}
\makeatother
\title{A proof of the one-parameter Böttcher--Wenzel conjecture for \(q\ge-1\) and for structured matrices when \(q<-1\)}
\author{Jérôme Nicolas\\[2pt]
\small Lycée Saint Charles, Marseille, France}
\date{30 November 2026}
\begin{document}
\maketitle

\begin{abstract}
Chruściński, Kimura, Ohno and Singal conjectured a sharp upper bound
for the real part of the Hilbert--Schmidt inner product of \(BA-AB\)
and \(BA-qAB\). We prove their conjecture for every real \(q\ge-1\)
and all complex \(n\times n\) matrices \(A,B\), in every dimension
\(n\ge2\). Either squared Frobenius norm in the bound can be replaced
by the sum of the squares of the two largest singular values, the
squared Ky Fan \((2),2\) norm. A projection onto a plane containing
a pair of corresponding left and right singular vectors for the
largest singular value gives the proof and recovers
Audenaert's commutator bound at \(q=1\). For \(q>-1\), if \(A\ne0\) and \(B\ne0\) attain the original Frobenius
bound, both are supported on a common plane. We classify these pairs
explicitly at \(q=0\).

For \(q<-1\), the bound holds when either argument has commuting Gram
matrices, satisfies a quadratic polynomial identity, or is nilpotent of
rank at most two. The proof for nilpotent matrices of rank two in
arbitrary dimension includes an exact integer-arithmetic certificate.
For an arbitrary first argument we give a necessary and sufficient
criterion using a test matrix. At rank two the conjecture is equivalent
to nonnegativity of an explicit \(4\times4\) determinant on its entire
parameter domain. For fixed \(q<-1\) and \(n\ge2\), the Ky Fan bound on
the first argument holds throughout a neighbourhood of every
\(A_0\in M_n(\mathbb C)\) with \(A_0^2\ne0\) that is unitarily similar
to a \(2\times2\) block extended by zeros.
We also identify the lower bound at \(q=0\) implied
by the conjecture as \(q\to-\infty\).
\end{abstract}


\section*{Introduction}
\addcontentsline{toc}{frontmatter}{Introduction}\label{sec:intro}
How large can the Frobenius norm of a commutator be when the Frobenius
norms of its two arguments are fixed? Böttcher and Wenzel conjectured
the optimal constant for real matrices in 2005 \cite{BW2005}. László
proved the inequality for real matrices of size three \cite{Laszlo2007}.
Vong and Jin and, independently, Lu proved it for real matrices of
arbitrary size \cite{VJ2008,Lu2011}, and Böttcher and Wenzel established
it for complex matrices \cite{BW2008}. Chruściński, Kimura, Ohno and
Singal (CKOS) asked how the answer changes when a real parameter
deforms one of the two commutators in the squared norm \cite{CKOS2023}.

Let \(M_n(\C)\) denote the complex \(n\times n\) matrices, \(X^*\) the
adjoint and \(\tr\) the trace. We use the Hilbert--Schmidt inner product
\(\langle X,Y\rangle=\tr(X^*Y)\), linear in \(Y\), and the Frobenius
norm \(\|X\|_{\F}=\langle X,X\rangle^{1/2}\). For \(q\in\R\), put
\([B,A]=BA-AB\) and \([B,A]_q=BA-qAB\).
The conjecture asserts that for every \(n\ge2\), all \(A,B\in M_n(\C)\)
and every real \(q\),
\begin{equation}\tag{CKOS}\label{eq:conj}
 f(A,B;q):=\Rea\langle[B,A],[B,A]_q\rangle
 \ \le\ c(q)\|A\|_{\F}^2\|B\|_{\F}^2,\qquad
 c(q):=\frac{1+q+\sqrt{2(1+q^2)}}2 .
\end{equation}
At \(q=1\) this is the Böttcher--Wenzel inequality. At \(q=0\),
averaging the functional over \(A\) and \(A^*\) gives the one used
to study quantum relaxation rates \cite{CFKO2021,CKOS2023}.
CKOS established this bound for all real \(q\) when \(n=2\) or \(A\)
is normal, noted the elementary case \(q=-1\), and reported numerical
optimisations up to size fifteen \cite{CKOS2023}.

Expanding the two commutators gives
\begin{equation}\tag{1}\label{eq:balance}
 f(A,B;q)=\frac{1+q}{2}\|[B,A]\|_{\F}^2+
 \frac{1-q}{2}\bigl(\|BA\|_{\F}^2-\|AB\|_{\F}^2\bigr).
\end{equation}
At \(q=-1\) only the difference of the squared product norms remains.
For fixed \(A,B\),
the left-hand side is affine in \(q\), whereas \(c\) is strictly convex.
Linear interpolation between bounds at two distinct parameters
therefore loses the proposed constant at every intermediate value.

\paragraph{Main results.}
For a matrix \(X\) with singular values \(s_1(X)\ge\cdots\ge s_n(X)\),
write \(S_2(X)=s_1(X)^2+s_2(X)^2=\|X\|_{(2),2}^2\), the square of
its Ky Fan \((2),2\) norm. Theorem~\ref{thm:projection} proves that for
every \(n\ge2\), all \(A,B\in M_n(\C)\) and every \(q\ge-1\),
\[
 f(A,B;q)\le c(q)\min\!\left\{S_2(A)\|B\|_{\F}^2,\,
                                \|A\|_{\F}^2 S_2(B)\right\}.
\]
For fixed \(A\), the deficit in the first bound is the sum of a quadratic form in \(B\),
diagonal in the matrix units built from the singular vectors of \(A\),
and a positive multiple of \(\|AB+tBA\|_{\F}^2\), where
\(t=(1+q)/(2(c(q)-q))\). Only one diagonal coefficient can be negative.
A \emph{leading singular pair} of \(A\) consists of unit vectors \(u,v\)
satisfying \(Av=s_1(A)u\) and \(A^*u=s_1(A)v\). Testing the square
against the projection onto a plane containing \(u,v\) controls \(v^*Bu\)
for \(t\ge0\), precisely when \(q\ge-1\). At \(q=1\) this proves
Audenaert's refinement \cite{Aud2010}. For \(q>-1\), equality in \eqref{eq:conj}
with \(A,B\ne0\) forces both matrices to be supported on a common plane
(Theorem~\ref{thm:support-rigidity}), recovering at \(q=1\) the
common-plane property of Cheng, Vong and Wenzel \cite{CVW2010}.
Section~\ref{sec:principles} closes with a comparison to related Ky Fan bounds.

For \(q<-1\), the conjecture remains open for arbitrary matrices.
Table~\ref{tab:known} gives the known cases, including weighted partial
permutations (at most one nonzero entry in each row and column in some
orthonormal basis) and nilpotent matrices of rank two. For the latter
class the proof uses the integer certificate in Appendix~\ref{app:certificate}.
For arbitrary \(A\), Theorem~\ref{thm:dual-test} gives an exact
criterion in terms of a test matrix. Minimising over the entries of
\(B\) outside its compression to the range of \(A\) gives a second
test. At rank two this reduces the conjecture to nonnegativity of an
explicit \(4\times4\) determinant throughout its parameter domain
(Remark~\ref{sx:lr:rank-two}). By reciprocity, the open upper bound is
equivalent to a lower bound on \((-1,0)\), with a conjectural endpoint
at zero (Proposition~\ref{qz:lower-endpoint}).

The two-dimensional bound also holds locally in a stronger form. For
fixed \(q<-1\) and \(n\), suppose \(A_0=T\oplus0\) in some orthonormal
basis, with \(T\) of size two and \(A_0^2\ne0\). Then the Ky Fan bound
holds near \(A_0\) in the full matrix space, even for perturbations
that increase the rank (Corollary~\ref{cor:local-support-plane}).
Near rank-one matrices with nonzero trace, \(s_1(A)^2\) alone suffices
(Proposition~\ref{prop:near-rank-one}).
Remark~\ref{rem:quartic-loss} compares two families approaching the same
rank-one square-zero matrix. At rank one, the smallest gap for
\(\|B\|_{\F}=1\) decays as the fourth power of the Frobenius distance
to the limit. At rank two, the same rate holds for the smallest quadratic
coefficient when a perturbation couples the equality block to its complement.

\paragraph{Quantum relaxation rates.}
Put \(f_0(A,B)=f(A,B;0)\) and \(c_0=c(0)=(1+\sqrt2)/2\).
Chruściński, Fujii, Kimura and Ohno (CFKO) introduced the average
\(r(A,B)=(f_0(A,B)+f_0(A^*,B))/2\) and proved
\(r(A,B)\le c_0\|A\|_{\F}^2\|B\|_{\F}^2\) \cite{CFKO2021}.
As CKOS observed, their conjecture at zero bounds each summand and
thus implies this estimate \cite{CKOS2023}. The relaxation rates of
a quantum Markov semigroup on \(M_n(\C)\) are the negatives of the real
parts of its generator eigenvalues, counted with algebraic multiplicity.
The conjecture that the largest rate is at most \(1/n\) times their
sum \cite{CKKS2021} has since been proved using Lyapunov exponents
\cite{MKC2025} and by an algebraic argument \cite{CvEKM2025}.
Here we bound \(f_0\) itself and classify its equality pairs.

\clearpage
\refstepcounter{table}\label{tab:known}
\subsection*{Table~\thetable.\enspace The CKOS inequality and related sharp bounds}
Here \(n\ge2\), and \(X\) denotes either argument. A bound with \(S_2(X)\)
uses the Frobenius norm for the other argument. The stable rank of
\(X\ne0\) is \(\sr(X)=\|X\|_{\F}^2/s_1(X)^2\).

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.235\linewidth}>{\raggedright\arraybackslash}p{.43\linewidth}>{\raggedright\arraybackslash}p{.294\linewidth}@{}}
\toprule
Parameter or hypothesis & Conclusion & Reference\\
\midrule
\multicolumn{3}{@{}l}{\textit{Results for arbitrary matrices and previously known cases}}\\[3pt]
\(q\ge-1\), all \(n\) & Sharp Ky Fan bound on either argument. For \(q>-1\), equality in \eqref{eq:conj} with \(A,B\ne0\) requires a common plane.
& Thms.~\ref{thm:projection}, \ref{thm:support-rigidity}. Equality at \(q=0\) in Prop.~\ref{qz:M2-pairs}.\\
\(q=1\), all \(n\) & Sharp commutator bound, Ky Fan refinement and equality cases.
& \cite{BW2008,Aud2010}. Frobenius equality \cite{CVW2010}, Ky Fan equality over \(\C\) \cite{CFL2013}.\\
\(q=-1\), all \(n\) & Sharp constant \(1\). An equality pair can require three dimensions.
& CKOS \cite{CKOS2023}. Equality in Cor.~\ref{cor:minus-one-equality}.\\
All \(q\), \(n=2\) or \(X\) normal & Frobenius bound. In dimension two, the eigenvalues of one argument determine if it has an equality partner.
& CKOS \cite[Thm.~1]{CKOS2023} and \eqref{eq:adjoint}. Equality test in Thm.~\ref{thm:two-dimensional}.\\
\midrule
\multicolumn{3}{@{}l}{\textit{Sufficient conditions for \(q<-1\), where the conjecture remains open}}\\[3pt]
A leading singular pair of \(X\) is collinear or orthogonal &
Bound with \(S_2(X)\). Includes binormal matrices (commuting Gram matrices) and weighted partial permutations.
& Thms.~\ref{thm:weighted}, \ref{thm:binormal}.\\
\(X^2=0\) & Optimal fixed-\(X\) coefficient \(c(q)s_1(X)^2\).
& Thm.~\ref{thm:square-fixed}.\\
Orthogonal sums of admissible blocks & The \(S_2\) bound passes to the sum. This covers quadratic matrices, those annihilated by a polynomial of degree two.
& Corollaries~\ref{sx:lr:sum-classes}, \ref{sx:lr:quadratic}.\\
\(X\) nilpotent of rank at most two & Includes all nilpotent \(3\times3\) matrices. Strict at rank two for every nonzero partner.
& Thm.~\ref{nx:theorem}. Separate factorisation in Appendix~\ref{app:three-paper}.\\
Stable rank or singular values of \(X\) & \(\sr(X)\ge c(1/q)\) gives \eqref{eq:conj}. \(S_2(X)\ge c(1/q)s_1(X)^2\) gives the bound with \(S_2(X)\).
& Cor.~\ref{cor:stable-rank-global} and \eqref{eq:negative-kyfan-threshold}.\\
Near \(X_0=T\oplus0\), with \(T\) of size two and \(T^2\ne0\) & For fixed \(q,n\), the bound with \(S_2(X)\) holds throughout a neighbourhood in \(M_n(\C)\).
& Cor.~\ref{cor:local-support-plane}. For the quartic criterion see Prop.~\ref{prop:near-rank-one}.\\
\midrule
\multicolumn{3}{@{}l}{\textit{Averaging over the first matrix and its adjoint}}\\[3pt]
\(q=0\), all \(n\) & Sharp constants \((1\pm\sqrt2)/2\) for \(r\). For traceless \(A\), replace \(\sqrt2\) by \(\sqrt{2(1-1/n)}\).
& CFKO \cite{CFKO2021}. For fixed square-zero \(A\), see Prop.~\ref{prop:square-zero-r-spectrum}.\\
All real \(q\), all \(n\) & Sharp two-sided bounds on the adjoint average.
& Prop.~\ref{sc:averaged-allq}.\\
\bottomrule
\end{tabular}
\end{center}

\medskip

\noindent\emph{Provenance.}
The results on weighted partial permutations first appeared in a manuscript
that \emph{Linear and Multilinear Algebra} declined to publish on
30 November 2026. The author no longer plans to seek journal publication
for any of his results presented here. To prepare this survey, he brought
together that manuscript and all the working notes he had written on the
conjecture over the preceding months. These cover, among other topics,
the case \(q=0\), low-rank matrices and approaches to the general case.
He provided these materials to AI assistants and
used their help to organise the results and edit them into a self-contained
account. The aim is to give readers who wish to pursue the conjecture a
clear picture of what is known and where the main difficulties remain.

\clearpage
\tableofcontents
\paragraph*{Reading guide.}
Part~\ref{part:projection} gives the projection proof, the common-plane
theorem and the equality classification at \(q=0\), followed by the
bounds for the adjoint average. Part~\ref{part:negative} treats the
structured classes and the fixed-rank reduction. Readers pursuing the
open problem can go directly to Section~\ref{sec:open} for the exact
test, the singular-coordinate formulas and constraints on a possible
counterexample. Section~\ref{sec:local-two} gives the local bounds
near rank two and rank one and compares their behaviour at the
square-zero limit.
\clearpage

\part{The projection argument, equality and the case \texorpdfstring{\(q=0\)}{q=0}}\label{part:projection}

\section{The sharp bound for \texorpdfstring{\(q\ge-1\)}{q at least minus one}}
\label{sec:principles}
For \(q\ge-1\) the proof of the conjecture gives a stronger result.
Theorem~\ref{thm:projection} shows that only the two largest singular
values of one argument enter the upper bound. To see why a plane
appears, we first locate the only potentially negative direction in
the deficit.
\medskip

\noindent\emph{Notation.}
We write \(E_{ij}=e_i e_j^*\) for the matrix units in an orthonormal
basis \((e_i)\), and \(I\) for the identity on the indicated space.
For a Hermitian operator \(H\), we denote its extreme eigenvalues by
\(\lambda_{\min}(H)\) and \(\lambda_{\max}(H)\), and write \(H\succeq0\)
when its quadratic form is nonnegative. The notation \(M_{k,\ell}(\C)\) denotes the complex
\(k\times\ell\) matrices, with the same Hilbert--Schmidt inner product
as for square matrices. We write \(\Ran X\) and \(\ker X\) for the range
and kernel of \(X\). When \(A\) is fixed, we put \(S=\|A\|_{\F}^2\)
and order its singular values as \(s_1\ge\cdots\ge s_n\ge0\).
For any \(X\in M_n(\C)\), we write \(\|X\|_{\op}=s_1(X)\) and
\(S_2(X)=s_1(X)^2+s_2(X)^2=\|X\|_{(2),2}^2\), the square of its
Ky Fan \((2),2\) norm. Its stable rank, for \(X\ne0\), is
\(\sr(X)=\|X\|_{\F}^2/\|X\|_{\op}^2\). An \emph{equality pair}
consists of two nonzero matrices attaining the Frobenius bound
\eqref{eq:conj}.

\begin{proposition}[Adjoints and the reciprocal parameter]\label{pr:symmetry}
For all \(A,B\) and every real \(q\),
\begin{equation}\label{eq:adjoint}
 f(A,B;q)=f(B^*,A^*;q).
\end{equation}
For \(q\ne0\), one also has \(f(A,B;q)=qf(B,A;1/q)\).
If \(q>0\), the conjectured upper bound for \((A,B)\) at \(q\)
is equivalent to the upper bound for \((B,A)\) at \(1/q\).
Define \(c_-(p)=(1+p-\sqrt{2(1+p^2)})/2\) for real \(p\).
If \(q<0\) and \(p=1/q\), the conjectured
upper bound is equivalent to the lower bound
\[
 f(B,A;p)\ \ge\ c_-(p)\|A\|_{\F}^2\|B\|_{\F}^2 .
\]
\end{proposition}
\begin{proof}
Expansion of the inner product gives
\begin{equation}\label{eq:exp}
 f(A,B;q)=\|BA\|_{\F}^2+q\|AB\|_{\F}^2
             -(1+q)\Rea\langle BA,AB\rangle .
\end{equation}
Taking adjoints of both products preserves their norms and the real
part of their inner product, proving \eqref{eq:adjoint}. Interchanging
the two products in \eqref{eq:exp} gives the reciprocal identity.
From \eqref{eq:conj}, \(c(q)/q=c(1/q)\) for \(q>0\) and
\(c(q)/q=c_-(1/q)\) for \(q<0\). Division by a negative \(q\)
reverses the inequality.
\end{proof}
For arbitrary complex square matrices of the same size, reciprocity reduces
the positive half-line to \(0<q\le1\), while on the negative
half-line it exchanges an upper bound for a lower bound.
The adjoint identity instead keeps the parameter fixed, so a
sufficient hypothesis on \(A\) that is invariant under adjoints may
equally be imposed on \(B\).

We shall freely use the invariance of \(f\) under simultaneous
unitary conjugation. For nonzero \(A,B\) its quotient by
\(\|A\|_{\F}^2\|B\|_{\F}^2\) is invariant under independent
nonzero scalar multiples of the arguments.

Fix \(A,q\). By cyclicity of the trace,
\(f(A,X;q)=\langle X,\K_{A,q}(X)\rangle\) for the self-adjoint operator
\begin{equation}\label{eq:K}
 \K_{A,q}(X)=XAA^*+qA^*AX-\tfrac{1+q}{2}(AXA^*+A^*XA).
\end{equation}
Thus \eqref{eq:conj} holds for a fixed \(A\) and every \(X\) exactly
when the \emph{deficit operator} \(c(q)S I-\K_{A,q}\) is positive
semidefinite. An elementary bound almost gives this positivity.
Indeed, the real symmetric matrix
\[
 M_q=\begin{pmatrix}1&-(1+q)/2\\-(1+q)/2&q\end{pmatrix}
\]
has largest eigenvalue \(c(q)\) and smallest eigenvalue \(c_-(q)\).
Applying the upper Rayleigh bound entrywise to the matrices \(BA\)
and \(AB\), and summing over all entries, gives
\begin{equation}\label{eq:envelope}
 f(A,B;q)\le c(q)\bigl(\|BA\|_{\F}^2+\|AB\|_{\F}^2\bigr).
\end{equation}
Because \(c(q)>q\), the eigenvector for the larger eigenvalue may
be written \((1,-t)^{\mathsf T}\), with a signed parameter \(t\).
For later use, define
\begin{equation}\label{nx:parameter}
 t=\frac{1+q}{2(c(q)-q)},\qquad D=1+2t-t^2,\qquad N=t^2+2t-1 .
\end{equation}
Indeed, the second row of the eigenvalue equation gives \(t\),
and the first follows from
\((c(q)-1)(c(q)-q)=(1+q)^2/4\).
Taking \(A=E_{12}\) and \(B=E_{11}-tE_{22}\) gives \(BA=E_{12}\)
and \(AB=-tE_{12}\), so equality in the scalar Rayleigh bound gives
equality in \eqref{eq:conj} for each \(q\). This is the sharpness
example in the two-dimensional proof of \cite[Theorem~1]{CKOS2023},
up to the adjoint identity, exchange of the two basis vectors and
scalar normalisation. In particular it is sharp for an upper bound
using \(S_2\) as well. At \(q=-1,0,1\) the corresponding values of
\(t\) are \(0,\sqrt2-1,1\). At \(q=-1\) the inequality itself follows
from \(f(A,B;-1)\le\|BA\|_{\F}^2\le\|A\|_{\F}^2\|B\|_{\F}^2\).
We shall also use \(c(q)\ge1+\max\{q,0\}\), as follows directly from
the formula for \(c(q)\) and was observed in \cite{CKOS2023}.

\subsection{The square in the deficit and its possible negative direction}

The eigenvector \((1,-t)^{\mathsf T}\) also determines the remainder
in \eqref{eq:envelope}. Its orthogonal direction \((t,1)^{\mathsf T}\)
is an eigenvector for \(c_-(q)\), so
\[
 c(q)I-M_q
 =\frac{c(q)-c_-(q)}{1+t^2}
        \begin{pmatrix}t\\1\end{pmatrix}\begin{pmatrix}t&1\end{pmatrix}.
\]
Applying this identity to each pair of entries of \(BA,AB\) shows
that the difference between the right- and left-hand sides of
\eqref{eq:envelope} is \((c(q)-q)\|AB+tBA\|_{\F}^2\).
Indeed, evaluating the lower right entry of the last display gives
\((c(q)-c_-(q))/(1+t^2)=c(q)-q\).

For any matrix \(C\), write \(L_C(X)=CX\) and \(R_C(X)=XC\), and put
\(\mathcal T(X)=A^*AX+XAA^*\), so that
\(\langle B,\mathcal T(B)\rangle=\|BA\|_{\F}^2+\|AB\|_{\F}^2\).
The eigenvalue equation for \(M_q\) and \eqref{nx:parameter} give
\(D=2/(c(q)-q)>0\), \(q=N/D\), \(Dc(q)=(1+t)^2\), and in
particular \(1-\sqrt2<t<1+\sqrt2\). For any real number \(U\),
subtracting \(f(A,B;q)\) from \(c(q)U\|B\|_{\F}^2\) and using
the previous square gives the operator identity
\begin{equation}\label{nx:deficit}
 \mathcal L_U:=D(c(q)U I-\K_{A,q})
 =(1+t)^2(UI-\mathcal T)+2(L_A+tR_A)^*(L_A+tR_A).
\end{equation}
We write \(\mathcal L=\mathcal L_S\) for the scaled Frobenius
deficit. The square in \eqref{nx:deficit} vanishes exactly when
\(AB=-tBA\), as it does for the equality pair above.

\begin{lemma}\label{nx:inertia}
If \(U\ge S_2(A)\), then \(c(q)U I-\K_{A,q}\) has at
most one negative eigenvalue, counted with multiplicity. In
particular, a strictly positive determinant makes the Frobenius
deficit positive definite.
\end{lemma}
\begin{proof}
Choose orthonormal singular vector bases with \(Av_i=s_i u_i\) and
\(A^*u_i=s_i v_i\). The operators \(v_i u_j^*\) form an
orthonormal eigenbasis of \(UI-\mathcal T\), with eigenvalues
\(U-s_i^2-s_j^2\). Since \(U\ge s_1^2+s_2^2\), only the index
\((1,1)\) can yield a negative eigenvalue. Adding the positive
semidefinite square in \eqref{nx:deficit} and applying the
min--max principle proves the claim. A positive determinant excludes
zero eigenvalues and forces an even number of negative ones.
\end{proof}

\subsection{Projection onto a leading singular plane}

When \(U\ge S_2(A)\), only the coefficient along the rank-one matrix
\(v_1u_1^*\) can contribute negatively to the first term in \eqref{nx:deficit}. To control the component
of \(B\) in this direction, we test \(AB+tBA\) against a matrix \(H\)
for which \(A^*H+tHA^*\) has a nonzero coefficient there.
The coefficients in the test below come directly from the weights
of the two terms in \eqref{nx:deficit}. Section~\ref{sec:open}
gives the corresponding exact dual criterion
(Theorem~\ref{thm:dual-test}).

\begin{lemma}\label{lem:projection-test}
Fix a real \(q\) and write \(k=1+t\). Let \(s=s_1(A)\),
choose \(R\ge s_2(A)^2\), and put \(U=s^2+R\), \(\delta=s^2-R\).
If \(\delta\le0\), then \(f(A,B;q)\le c(q)U\|B\|_{\F}^2\)
for every \(B\). When \(\delta>0\), choose unit vectors \(u,v\)
such that \(Av=su\) and \(A^*u=sv\). The same estimate holds if
there are matrices \(H,G\) and a nonzero scalar \(\alpha\) such that
\begin{equation}\label{eq:projection-test}
 A^*H+tHA^*=\alpha vu^*+G,\qquad
 v^*G=0,\quad Gu=0,\qquad
 |\alpha|^2\ge \tfrac12 k^2\delta\|H\|_{\F}^2+\|G\|_{\F}^2 .
\end{equation}
\end{lemma}

\begin{proof}
When \(\delta\le0\), \(2s^2\le U\), and the result follows from
\eqref{eq:envelope}. Suppose \(\delta>0\), and put
\[
 x=v^*Bu,\qquad Y=(I-vv^*)B(I-uu^*),\qquad Z=AB+tBA .
\]
The four orthogonal blocks of \(B\) formed by the left projection
onto \(\C v\) and the right projection onto \(\C u\) are invariant
under \(\mathcal T\). On \(vu^*\) the eigenvalue of \(UI-\mathcal T\)
is \(-\delta\). On either mixed block its eigenvalues are of the
form \(R-s_j^2\ge0\) for \(j\ge2\), and on the block containing
\(Y\) they are at least \(U-2s_2^2\ge\delta\). Thus
\[
 \langle B,(UI-\mathcal T)B\rangle
 \ge \delta(\|Y\|_{\F}^2-|x|^2).
\]
Now \(\langle H,Z\rangle=\overline{\alpha} x+\langle G,Y\rangle\),
since \(v^*G=Gu=0\) makes \(\langle G,B\rangle=\langle G,Y\rangle\).
Two applications of Cauchy--Schwarz give
\begin{align*}
 |\alpha|^2 |x|^2
 &\le (\|H\|_{\F}\|Z\|_{\F}+\|G\|_{\F}\|Y\|_{\F})^2\\
 &\le\left(\frac{\|H\|_{\F}^2}{2}+\frac{\|G\|_{\F}^2}{k^2\delta}\right)
       \bigl(2\|Z\|_{\F}^2+k^2\delta\|Y\|_{\F}^2\bigr).
\end{align*}
Condition~\eqref{eq:projection-test} bounds the first factor in the
last line by \(|\alpha|^2/(k^2\delta)\). Since \(\alpha\ne0\), the
resulting estimate and \eqref{nx:deficit} give
\[
 \langle B,\mathcal L_U B\rangle
 \ge 2\|Z\|_{\F}^2+k^2\delta\|Y\|_{\F}^2-k^2\delta|x|^2\ge0 .
\]
\end{proof}

The choice \(R=S-s^2\) tests the conjectured Frobenius bound. For
the theorem below we take \(R=s_2^2\), the smallest admissible value.

\begin{theorem}[Sharp bound in the Ky Fan \((2),2\) norm]\label{thm:projection}
For all \(A,B\in M_n(\C)\), \(n\ge2\), and every \(q\ge-1\),
\begin{equation}\label{eq:two-singular-bound}
 f(A,B;q)\le c(q)\min\bigl\{S_2(A)\|B\|_{\F}^2,\,
                              \|A\|_{\F}^2 S_2(B)\bigr\}.
\end{equation}
The coefficient \(c(q)\) is optimal for each \(q\) and \(n\).
In particular, \eqref{eq:conj} holds throughout \(q\ge-1\).
\end{theorem}
\begin{proof}
Set \(R=s_2(A)^2\) in Lemma~\ref{lem:projection-test}. The first
case of the lemma covers \(s_1=s_2\), so suppose \(s=s_1>s_2\).
In the decomposition \(A=suv^*+C\) we have
\(Cv=C^*u=0\) and \(\|C\|_{\op}=s_2\). Let \(P\) be an orthogonal
projection onto a plane containing \(u,v\), extending their span by
one direction if they are collinear. Then
\[
 A^*P+tPA^*=ksvu^*+G,\qquad G=C^*P+tPC^*,\qquad v^*G=0,\quad Gu=0 .
\]
Since \(C^*u=0\), the restriction of \(C^*\) to the plane has rank
at most one, as does \(C^*P\). Since \(Cv=0\), the range of \(C^*\)
lies in \(v^\perp\), which \(P\) preserves. Thus \(PC^*\) takes
values in the line \(\Ran P\cap v^\perp\). Both products have
Frobenius norm equal to their operator norm and at most \(s_2\). Since \(q\ge-1\)
is equivalent to \(t\ge0\), it follows that \(\|G\|_{\F}\le k s_2\).
Using \(\|P\|_{\F}^2=2\), we obtain
\[
 \tfrac12 k^2\delta\|P\|_{\F}^2+\|G\|_{\F}^2
 \le k^2(\delta+s_2^2)=k^2s^2 .
\]
Thus \(H=P\) meets \eqref{eq:projection-test} and gives the first
bound in \eqref{eq:two-singular-bound}. Apply it to \((B^*,A^*)\)
and use \eqref{eq:adjoint} to obtain the second. The equality pair
following \eqref{eq:envelope} is supported on a common plane, where
\(S_2\) is the squared Frobenius norm, so it proves sharpness for
both upper bounds simultaneously.
\end{proof}

We call \(f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2\) the \emph{one-sided
Ky Fan bound} on the first argument. For \(q<-1\) the parameter
\(t\) is negative. At the one step that
uses its sign, the triangle inequality then gives only
\(\|G\|_{\F}\le(1+|t|)s_2\). Section~\ref{sec:open} asks whether
another choice of test can give the Ky Fan bound throughout this range.

\begin{remark}[Another proof at \(q=1\)]\label{rem:ordinary-commutator}
At \(q=1\) the projection proof gives Audenaert's refinement
\(\|[A,B]\|_{\F}^2\le2S_2(A)\|B\|_{\F}^2\), and hence the
Böttcher--Wenzel inequality. Audenaert proves the refinement using
a variance inequality \cite[Corollary~5]{Aud2010}, and Cheng, Fong
and Lei characterise its equality cases for complex matrices. Their paper
also treats two inequalities for \(AB-BA^{\mathsf T}\) \cite{CFL2013}.
Lu's argument for real matrices uses an independent eigenvector at the
largest positive eigenvalue \cite{Lu2011,Lu2012}. In its complex
form, Ge, Li, Lu and Zhou obtain even multiplicity for each positive
eigenvalue \cite[Proposition~2.2(c)]{GLLZ2020}. Here this argument
recovers the inequality directly from \eqref{eq:envelope}.

Indeed, the antilinear map \(\mathcal A(X)=[A,X]^*\) satisfies
\(\mathcal A^2=-\K_{A,1}\) by \eqref{eq:K}, and
\(\langle X,\mathcal A(X)\rangle=\overline{\tr([A,X]X)}=0\).
If the largest eigenvalue \(\lambda\) of \(\K_{A,1}\) is positive,
any associated nonzero eigenvector \(X\) has an orthogonal companion
\(\mathcal A(X)\ne0\) in the same eigenspace. We may therefore
choose a unit top eigenvector \(Y\perp v_1u_1^*\). On this
orthogonal complement, the eigenvalues of \(\mathcal T\) are at most
\(S_2(A)\) by the computation in Lemma~\ref{nx:inertia}. Hence
\(\lambda=f(A,Y;1)\le2\langle Y,\mathcal T(Y)\rangle\le2S_2(A)\),
which also holds when \(\lambda=0\). For comparisons with other
proofs of the classical inequality see \cite{CJV2015,LW2017}.
\end{remark}

\subsection{The two-dimensional inequality and equality}
CKOS established the bound in dimension two for every real parameter
\cite[Theorem~1]{CKOS2023}. A factorisation in a Schur basis also
identifies exactly which first arguments have an equality partner,
information we shall use both to classify equality at \(q=0\) and
to describe the rank-two boundary of the open problem.

\begin{theorem}\label{thm:two-dimensional}
For \(A,B\in M_2(\C)\), inequality \eqref{eq:conj} holds for every
real \(q\). Fix \(q\) and \(A\ne0\), and let \(a,b\) be its two
eigenvalues, counted with multiplicity. With \(t\) from
\eqref{nx:parameter}, there exists a nonzero \(B\) attaining equality
if and only if \((a+tb)(b+ta)=0\).
\end{theorem}
\begin{proof}
The two-dimensional proof of \cite[Theorem~1]{CKOS2023} completes
squares in the entries of the two matrices. We reorganise those
squares so that the determinant can be read from the eigenvalues.
Use unitary Schur form and adjust a basis phase to write
\(A=\left(\begin{smallmatrix}a&z\\0&b\end{smallmatrix}\right)\)
with \(z\ge0\). Set \(k=1+t\), \(S=|a|^2+|b|^2+z^2\), and list the
entries of the second matrix in the order
\[
 B=\begin{pmatrix}x&y\\w&v\end{pmatrix},\qquad
 \xi=(x,v,y,w)^{\mathsf T}.
\]
In these coordinates the quadratic form of \(\mathcal L\) is a
sum of four squared moduli. More precisely,
\begin{equation}\label{eq:schur-gram}
 D\bigl(c(q)S\|B\|_{\F}^2-f(A,B;q)\bigr)=\|\mathcal C_t\xi\|^2,\quad
 \mathcal C_t=\begin{pmatrix}
 \sqrt2\,tz&\sqrt2\,z&\sqrt2(a+tb)&0\\
 0&0&0&\sqrt2(b+ta)\\
 k\bar b&k\bar a&-kz&0\\
 ka&-kb&0&(1-t)z
 \end{pmatrix}.
\end{equation}
To check the identity, the first two rows are \(\sqrt2\) times the
off-diagonal entries of \(AB+tBA\) in \eqref{nx:deficit}.
Expanding the remaining terms in that equation gives
\(k^2|\bar b x+\bar a v-zy|^2+|k(ax-bv)+(1-t)zw|^2\),
the squares from the last two rows. Thus the deficit is positive
semidefinite for every \(a,b,z\).

Expansion along the second row of \(\mathcal C_t\) leaves, after extracting
scalar factors, the determinant
\[
 \det\begin{pmatrix}tz&z&a+tb\\
     \bar b&\bar a&-z\\ a&-b&0\end{pmatrix}
   =-(a+tb)(z^2+|a|^2+|b|^2).
\]
It follows that
\begin{equation}\label{eq:det2}
 \det \mathcal C_t=-2k^2S(a+tb)(b+ta),\qquad
 \det\mathcal L=4k^4 S^2|a+tb|^2|b+ta|^2 .
\end{equation}
For \(A\ne0\), \(S>0\) and \(k>0\). Hence \(\mathcal C_t\) has a nonzero kernel
exactly when the stated eigenvalue condition holds.
\end{proof}
A nonzero \(A\) therefore admits an equality partner precisely when
its eigenvalues can be ordered as \(\lambda,-t\lambda\) for some
\(\lambda\in\C\), with \(\lambda=0\) allowed. Thus the same \(t\) that selects an
equality partner for \(E_{12}\) determines which spectra of \(A\)
admit a partner. The condition can be checked without choosing an
order, since \((a+tb)(b+ta)=t(\tr A)^2+(1-t)^2\det A\).
It reduces to \(\tr A=0\) at \(q=1\), and to \(\det A=0\) at \(q=-1\).
The partner itself can depend on the off-diagonal entry in the Schur
form of \(A\).

\paragraph*{Related Ky Fan bounds.}
The same Ky Fan norm occurs in bounds for the deformed commutator
itself. For \(q\ge0\) and normal \(A\), CKOS obtain
\(\|AB-qBA\|_{\F}^2\le(1+q^2)S_2(A)\|B\|_{\F}^2\)
\cite[Proposition~1]{CKOS2022}. For arbitrary \(A\) and \(q\ge0\),
Nobori's estimate for the same squared norm involves both \(S_2(A)\)
and the smallest singular value \(s_n(A)\). At \(q=1\) it recovers
Audenaert's inequality \cite[Theorem~1.1, (4)--(5)]{Nobori2026}.
For products of the form \(XZY-YZX\), Shi and Zhang use the Ky Fan
norm on the outer factor \(X\) and the operator norm on \(Z\)
\cite{SZ2026}, while Suzuki obtains a sharp bound with the Ky Fan
norm on the middle factor \(Z\) and Frobenius norms on \(X,Y\)
\cite[Theorem~1.2]{Suzuki2026}. Suzuki's result also proves the
weighted Frobenius conjecture of Mayumi, Kimura, Ohno and Chruściński
\cite{MKOC2024}. Suzuki notes that an earlier preprint by Shikunov proves
the weighted inequality by a similar argument with a different final step
\cite{Shikunov2026,Suzuki2026}.

\section{The common support of a pair attaining equality}
\label{sec:rigidity}

For \(q>-1\), equality in the Frobenius bound forces both matrices
to act on a common plane. The two largest singular values in
Theorem~\ref{thm:projection} already force each matrix to have rank
at most two. To see why their ranges and the ranges of their adjoints
must all lie in the same plane, we first record what compression
does to the deficit. This calculation applies also to \(q<-1\).

\begin{proposition}[Compression to the two-sided support]
\label{sx:lr:support}
For \(A\ne0\), its \emph{two-sided support}
\(V_A=\Ran A+\Ran A^*\) has dimension at most \(2\operatorname{rank}A\).
Let \(V\) be any subspace containing \(V_A\), with orthogonal
projection \(P_V\). On \(V\oplus V^\perp\), write
\[
 A=A_V\oplus0,\qquad
 B=\begin{pmatrix}B_{11}&B_{12}\\ B_{21}&B_{22}\end{pmatrix},
 \qquad A_V=A|_V .
\]
For every real \(q\),
\begin{equation}
 f(A,B;q)=f(A_V,B_{11};q)+q\|A_VB_{12}\|_{\F}^2
                                  +\|B_{21}A_V\|_{\F}^2 .
 \label{sx:lr:zero-block}
\end{equation}
In particular, writing
\(\Delta_q(A,B)=c(q)\|A\|_{\F}^2\|B\|_{\F}^2-f(A,B;q)\), one has
\begin{equation}
 \Delta_q(A,B)\ge\Delta_q(A_V,B_{11})+
 \bigl(c(q)\|A\|_{\F}^2-\max\{1,q\}\|A\|_{\op}^2\bigr)
             \|B-P_V B P_V\|_{\F}^2 .
 \label{eq:support-remainder}
\end{equation}
The CKOS inequality holds for \(A\) and every \(B\) if and only if it
holds for \(A_V\) and every \(B_{11}\). When \(\dim V=1\), the
compressed commutator vanishes and \(f(A_V,B_{11};q)=0\).
If \(q\ne-1\) or
\(\operatorname{rank}A\ge2\), the equivalence extends to strict
inequality for all nonzero second arguments. In that case, whenever
the CKOS inequality holds for \(A\), equality requires \(B=P_V B P_V\).
\end{proposition}

\begin{proof}
Both ranges in the definition of \(V_A\) have dimension
\(\operatorname{rank}A\). As \(A\) takes values in \(V\) and vanishes
on \(V^\perp\subseteq(\Ran A^*)^\perp=\ker A\), it has the stated block form.
The two products are
\[
 BA=\begin{pmatrix}B_{11}A_V&0\\ B_{21}A_V&0\end{pmatrix},
 \qquad
 AB=\begin{pmatrix}A_V B_{11}&A_VB_{12}\\0&0\end{pmatrix}.
\]
Their only common block is the upper-left one, which gives
\eqref{sx:lr:zero-block} on expanding \eqref{eq:exp}. Each of the
other product terms is bounded above by
\(\max\{1,q\}\|A\|_{\op}^2\) times the squared Frobenius norm of the
corresponding block of \(B\). The squares of the norms of
\(B_{12},B_{21},B_{22}\) sum to \(\|B-P_VBP_V\|_{\F}^2\), which yields
\eqref{eq:support-remainder}. Its coefficient is nonnegative since
\(c(q)\ge\max\{1,q\}\) and \(\|A\|_{\op}\le\|A\|_{\F}\).
The first inequality is strict for \(q\ne-1\), by the formula for
\(c(q)\), and the second is strict at rank at least two. Finally, taking
\(B=B_{11}\oplus0\) gives the converse in both equivalences.
\end{proof}

At \(q=1\), Cheng, Vong and Wenzel characterised the pairs attaining
equality in the B\"ottcher--Wenzel inequality, including their common
two-dimensional support \cite[Theorems~3.1 and~3.2]{CVW2010}. The
next theorem extends that support property to the whole interval
\(-1<q<\infty\).

\begin{theorem}[A common plane for every pair attaining equality]
\label{thm:support-rigidity}
Let \(q>-1\). Nonzero matrices \(A,B\) attain equality in
\eqref{eq:conj} if and only if they are simultaneously unitarily
similar to \(A_2\oplus0,B_2\oplus0\), where
\(A_2,B_2\in M_2(\C)\) attain equality at the same \(q\).
\end{theorem}

\begin{proof}
It suffices to find a plane containing \(V_A\). Indeed, applying
Proposition~\ref{sx:lr:support} to that plane shows that \(B\) is
supported there as well, since its coefficient in
\eqref{eq:support-remainder} is positive and
Theorem~\ref{thm:projection} makes the compressed deficit nonnegative.
The converse follows by adjoining common zero blocks.

Equality in the Frobenius bound and Theorem~\ref{thm:projection}
imply \(\|A\|_{\F}^2=s_1^2+s_2^2\), where \(s_1\ge s_2\) are its
largest singular values. If \(A\) has rank one, \(\dim V_A\le2\).
Otherwise take a singular value decomposition
\(A=s_1u_1v_1^*+s_2u_2v_2^*\), where \(s_2>0\). In
Lemma~\ref{lem:projection-test} use \(s=s_1\), \(R=s_2^2\),
\(S=s_1^2+s_2^2\), \(\delta=s_1^2-s_2^2\), and \(k=1+t\).
The assumption \(q>-1\) gives \(t>0\).

Suppose first that \(s_1>s_2\) and \(x=v_1^*Bu_1\ne0\). A strict
inequality in \eqref{eq:projection-test} would give a strictly positive
deficit in the Cauchy--Schwarz step of Lemma~\ref{lem:projection-test},
because its left side controls a nonzero multiple of \(|x|^2\). For
the test \(H=P\) in Theorem~\ref{thm:projection}, where \(P\) projects
onto a plane containing \(u_1,v_1\), equality therefore requires,
with \(C=s_2u_2v_2^*\),
\[
 k\|C\|_{\F}=\|C^*P+tPC^*\|_{\F}
 \le\|C^*P\|_{\F}+t\|PC^*\|_{\F}\le k\|C\|_{\F}.
\]
Since \(t>0\), both projected norms equal \(\|C\|_{\F}\), giving
\(PC^*=C^*=C^*P\). Thus \(A=PAP\).

Suppose next that \(s_1>s_2\) and \(x=0\). The operator
\(SI-\mathcal T\) in \eqref{nx:deficit} is diagonal on the singular
matrix units \(v_i u_j^*\), with eigenvalues \(S-s_i^2-s_j^2\).
It is positive semidefinite on the orthogonal complement of
\(v_1u_1^*\), to which \(B\) belongs. Therefore both terms of
\eqref{nx:deficit} vanish, giving
\begin{equation}
 (SI-\mathcal T)B=0,\qquad AB=-tBA .
 \label{eq:rigidity-kernel}
\end{equation}
The first equation gives \(B=\alpha v_1u_2^*+\beta v_2u_1^*\). Hence
\[
 AB=s_1\alpha u_1u_2^*+s_2\beta u_2u_1^*,\qquad
 BA=s_2\alpha v_1v_2^*+s_1\beta v_2v_1^* .
\]
At least one coefficient is nonzero. The two-sided support of \(AB\)
is consequently \(\operatorname{span}\{u_1,u_2\}\), including when
only one coefficient is nonzero. The support of \(BA\) is
\(\operatorname{span}\{v_1,v_2\}\). The second equation in
\eqref{eq:rigidity-kernel} identifies these planes, whose sum is \(V_A\).

Finally, if \(s_1=s_2=s\), the operator \(SI-\mathcal T\) is
positive semidefinite on the full space, so \eqref{eq:rigidity-kernel}
holds again. Write \(U,V:\C^2\to\C^n\) for the isometries with
columns \(u_1,u_2\) and \(v_1,v_2\). The first equation gives
\(B=VLU^*\) for some nonzero \(L\in M_2(\C)\), so the products
\(AB=sULU^*\) and \(BA=sVLV^*\) have the same nonzero Frobenius norm.
The second equation thus forces \(t=1\), equivalently \(q=1\), and
taking traces yields \(\tr L=0\). A nonzero matrix supported on a line
is a nonzero scalar multiple of the orthogonal projection onto that
line, so the traceless matrix \(L\) has two-sided support \(\C^2\).
Consequently \(AB=-BA\) has two-sided support both \(\Ran U\) and
\(\Ran V\). These two planes coincide and their sum is \(V_A\).
\end{proof}

The common-plane conclusion concerns equality in the Frobenius
bound. Equality in the Ky Fan bound can persist after adding
an orthogonal summand to just one matrix. For example, let \(q>-1\),
so \(t>0\), and take \(A=\operatorname{diag}(1,-t,a)\),
\(B=E_{21}\) in \(M_3(\C)\), where \(0<|a|\le\min\{1,t\}\).
Then \(BA=B\), \(AB=-tB\) and \(S_2(A)=1+t^2\). The Rayleigh
identity for \(M_q\) gives \(f(A,B;q)=c(q)S_2(A)\|B\|_{\F}^2\),
although \(A\) has rank three.

\begin{corollary}[Equality at the endpoint \(q=-1\)]
\label{cor:minus-one-equality}
After independent Frobenius normalisation of \(A,B\ne0\), equality
at \(q=-1\) holds exactly when \(A=uv^*\) and \(B=wu^*\) for unit
vectors \(u,v,w\) with \(v^*w=0\).
\end{corollary}

\begin{proof}
Equality requires \(\|BA\|_{\F}=1\) and \(AB=0\).
Since \(\|BA\|_{\F}\le\|B\|_{\F}\|A\|_{\op}\), the normalised
matrix \(A\) has rank one, say \(A=uv^*\). Then
\(\|Bu\|^2=1=\|B\|_{\F}^2\), so \(B\) vanishes on \(u^\perp\)
and \(B=wu^*\) with \(w=Bu\) unit. The product \(AB\) vanishes
precisely when \(v^*w=0\), and these forms attain equality.
\end{proof}

For example, \((A,B)=(E_{12},E_{31})\) in \(M_3(\C)\) attains
equality at \(q=-1\) and its two supports together span \(\C^3\).
Thus the restriction \(q>-1\) in Theorem~\ref{thm:support-rigidity}
is necessary.

\section{Equality and the adjoint average at \texorpdfstring{\(q=0\)}{q=0}}
\label{qz:section}

Theorem~\ref{thm:projection} settles the case \(q=0\) that connects
CKOS's conjecture to quantum relaxation rates. We determine exactly
which pairs attain the upper bound, both for \(f_0\) itself and for its
adjoint average \(r\). The corresponding lower bound for \(f_0\)
remains open. Its relation to negative parameters will appear in
Proposition~\ref{qz:lower-endpoint}.

Recall \(f_0(A,B)=\|BA\|_{\F}^2-\operatorname{Re}\langle BA,AB\rangle\)
and \(c_0=(1+\sqrt2)/2\). Write \(\rho=\sqrt2-1\), so that
\begin{equation}
 2c_0\rho=1,\qquad c_0\rho^2=c_0-1,\qquad \rho^2+2\rho=1 .
 \label{qz:constants}
\end{equation}
In the notation of \eqref{eq:support-remainder}, the sharp upper
bound reads
\begin{equation}
 \Delta_0(A,B)=c_0\|A\|_{\F}^2\|B\|_{\F}^2-f_0(A,B)\ge0.
 \label{qz:conjecture}
\end{equation}
We consider pairs of nonzero matrices throughout the equality classification.

\subsection{What averaging over the adjoint removes}

The identity of CKOS expressing \(r\) as the adjoint average of \(f_0\)
\cite[Eq.~(6)]{CKOS2023} lets us compute exactly what is lost in taking
that average. The mixed products in \(f_0(A,B)\) and \(f_0(A^*,B)\)
have the same real part, since
\(
 \overline{\operatorname{tr}(A^*B^*AB)}
 =\operatorname{tr}(B^*A^*BA)
 =\operatorname{tr}(AB^*A^*B).
\)
Consequently
\begin{equation}
 f_0(A,B)=r(A,B)
   +\frac12\bigl(\|BA\|_{\F}^2-\|BA^*\|_{\F}^2\bigr).
 \label{qz:f-r}
\end{equation}
The upper bound for \(r\) has the same coefficient \(c_0\) as
\eqref{qz:conjecture}. The correction in \eqref{qz:f-r} explains why the
two functionals have different equality cases. Write the remainder for
the averaged bound as
\begin{equation}
 \Sigma_r(A,B):=c_0\|A\|_{\F}^2\|B\|_{\F}^2-r(A,B).
 \label{qz:r-deficit}
\end{equation}
For a Hermitian first argument, the proof of
\cite[Proposition~3]{CFKO2021} diagonalises that argument and completes
a square in each off-diagonal term. The passage to a general first
argument uses the additivity of \(r\) over the Hermitian parts
\cite[Eq.~(19) and Theorem~1]{CFKO2021}. We follow that proof,
retaining the diagonal contributions and the unused squared eigenvalues
in every off-diagonal coefficient. This gives the exact remainder
below, whose zero set will determine all equality pairs.

\begin{proposition}[Exact remainder]
\label{qz:remainder}
Let \(H=H^*\), and choose a unitary matrix \(U\) such that
\(U^*HU=\operatorname{diag}(h_1,\ldots,h_n)\), with real \(h_i\).
Write \(\widetilde B=U^*BU=(\widetilde b_{ij})\).  Then
\begin{align}
 \Sigma_r(H,B)
 &=c_0\|H\|_{\F}^2\sum_i|\widetilde b_{ii}|^2\notag\\
 &\quad+c_0\sum_{i\ne j}|\widetilde b_{ji}|^2
 \left((\rho h_i+h_j)^2+
       \sum_{k\notin\{i,j\}}h_k^2\right).
 \label{qz:remainder-formula}
\end{align}
Moreover, if
\[
 A=X+iY,\qquad X=\frac{A+A^*}{2},\qquad
 Y=\frac{A-A^*}{2i},
\]
then
\begin{equation}
 \Sigma_r(A,B)=\Sigma_r(X,B)+\Sigma_r(Y,B).
 \label{qz:remainder-split}
\end{equation}
In particular, \(r(A,B)\le c_0\|A\|_{\F}^2\|B\|_{\F}^2\) for all
\(A,B\).
\end{proposition}

\begin{proof}
For self-adjoint \(H\), the adjoint average gives
\(r(H,B)=f_0(H,B)\).  In the specified eigenbasis,
\[
 r(H,B)=\sum_{i\ne j}|\widetilde b_{ji}|^2(h_i^2-h_ih_j).
\]
The coefficient of \(|\widetilde b_{ji}|^2\), for \(i\ne j\), in
the deficit is therefore
\begin{align*}
 c_0\sum_k h_k^2-h_i^2+h_ih_j
 &=(c_0-1)h_i^2+c_0h_j^2+h_ih_j
   +c_0\sum_{k\notin\{i,j\}}h_k^2\\
 &=c_0\left((\rho h_i+h_j)^2+
   \sum_{k\notin\{i,j\}}h_k^2\right),
\end{align*}
by \eqref{qz:constants}.  The diagonal coefficients are
\(c_0\|H\|_{\F}^2\), proving \eqref{qz:remainder-formula}.

For the second assertion, direct expansion of the real quadratic form
\(f_0\) in its first argument gives
\[
 f_0(X+iY,B)+f_0(X-iY,B)
 =2f_0(X,B)+2f_0(Y,B).
\]
Here \(f_0(iY,B)=f_0(Y,B)\), and the terms involving both \(X\)
and \(Y\) cancel.  Since \(X\) and \(Y\) are self-adjoint,
the adjoint average yields
\(r(A,B)=r(X,B)+r(Y,B)\).  Also
\(\|A\|_{\F}^2=\|X\|_{\F}^2+\|Y\|_{\F}^2\), because
\(\operatorname{tr}(XY)\) is real.  Subtraction proves
\eqref{qz:remainder-split}.  Both terms on its right are nonnegative by
\eqref{qz:remainder-formula}.
\end{proof}

\begin{theorem}[Equality in the sharp \(r\)-bound]
\label{qz:r-equality}
Let \(A,B\in M_n(\mathbb C)\) be nonzero.  Then
\[
 r(A,B)=c_0\|A\|_{\F}^2\|B\|_{\F}^2
\]
if and only if there are orthonormal vectors \(u,v\in\mathbb C^n\)
and nonzero complex numbers \(\alpha,\beta\) such that
\begin{equation}
 A=\alpha(uu^*-\rho vv^*),\qquad B=\beta vu^*.
 \label{qz:r-equality-form}
\end{equation}
Thus \(A\) is normal of rank two and \(B\) has rank one and square
zero.  Both matrices vanish on the orthogonal complement of
\(\operatorname{span}\{u,v\}\).
\end{theorem}

\begin{proof}
CFKO exhibit attaining pairs in their proof for Hermitian matrices
and in their two-dimensional argument
\cite[Proposition~3 and Appendix~A]{CFKO2021}. To classify them,
first take \(A=H=H^*\ne0\). Equality in \eqref{qz:remainder-formula}
forces every diagonal entry of \(\widetilde B\) to vanish. Since
\(B\ne0\), there must be an off-diagonal entry
\(\widetilde b_{ji}\ne0\), whose coefficient can vanish only if
\[
 h_j=-\rho h_i,\qquad h_k=0\quad(k\notin\{i,j\}).
\]
Since \(H\ne0\), both displayed eigenvalues are nonzero. Every
further nonzero entry of \(\widetilde B\) would have to use the
same two indices, and the reverse entry is excluded because
\(\rho h_j+h_i=(1-\rho^2)h_i\ne0\). Thus
\[
 H=h(uu^*-\rho vv^*),\qquad B=\beta vu^*,
\]
with \(h\in\mathbb R\setminus\{0\}\), \(\beta\ne0\), and
\(u,v\) the corresponding eigenvectors.  Conversely, these forms make
every term of \eqref{qz:remainder-formula} vanish.

For general \(A=X+iY\), equation \eqref{qz:remainder-split} shows
that equality holds precisely when each nonzero Hermitian part attains
equality with the same \(B\). The initial and final lines of \(B\),
\(\Ran B^*=\mathbb C u\) and \(\Ran B=\mathbb C v\), fix both
projections in the Hermitian classification, so the same ordered
pair \(uu^*,vv^*\) works for \(X\) and \(Y\).
Consequently
\(X=x(uu^*-\rho vv^*)\) and
\(Y=y(uu^*-\rho vv^*)\), for real \(x,y\) not both zero.
Taking \(\alpha=x+iy\) proves necessity.  The same decomposition,
or substitution into the adjoint average, proves sufficiency.
\end{proof}

\subsection{All equality pairs for \texorpdfstring{$f_0$}{f0}}

Theorem~\ref{thm:support-rigidity} places every equality pair for
\(f_0\) on a common two-dimensional subspace. We determine its two
nonzero blocks explicitly, starting with the possible first arguments.

\begin{corollary}
\label{qz:M2}
Let \(A\in M_2(\mathbb C)\) be nonzero.  There exists a nonzero
\(B\in M_2(\mathbb C)\) such that
\begin{equation}
 f_0(A,B)=c_0\|A\|_{\F}^2\|B\|_{\F}^2
 \label{qz:M2-equality}
\end{equation}
if and only if the two eigenvalues of \(A\), counted with multiplicity,
are
\begin{equation}
 \{\lambda,-\rho\lambda\}\quad\text{for some }\lambda\in\mathbb C.
 \label{qz:M2-eigenvalues}
\end{equation}
The value \(\lambda=0\) gives precisely the nonzero square-zero
matrices.  If \(\lambda\ne0\), then, up to unitary similarity and
multiplication by a nonzero complex scalar, the first argument has the form
\begin{equation}
 A_s=\begin{pmatrix}1&s\\0&-\rho\end{pmatrix},\qquad s\ge0.
 \label{qz:M2-ray}
\end{equation}
\end{corollary}

\begin{proof}
At \(q=0\), the parameter \((1+q)/(2(c(q)-q))\) in
Theorem~\ref{thm:two-dimensional} is \(1/(2c_0)=\rho\).
Its equality criterion therefore gives \eqref{qz:M2-eigenvalues}.
The Cayley--Hamilton theorem gives \(A^2=0\) when both eigenvalues
vanish, and a square-zero matrix has only zero eigenvalues.  If \(\lambda\ne0\), choose
the order \(\lambda,-\rho\lambda\) in a Schur triangularisation,
divide by \(\lambda\), and conjugate by a diagonal unitary matrix
to make the upper-right entry nonnegative.  This gives
\eqref{qz:M2-ray}.
\end{proof}

\begin{proposition}[All equality pairs in every dimension]
\label{qz:M2-pairs}
For \(s\ge0\), put \(N_s=1+\rho^2+s^2\), and define
\begin{equation}
 B_s=
 \begin{pmatrix}
 -s(s^2+2\rho)&2\rho s^2\\
 2N_s&\rho s(s^2-2\rho)
 \end{pmatrix}.
 \label{qz:M2-B}
\end{equation}
For fixed \(A=A_s\) in \(M_2(\mathbb C)\), the space of all matrices \(B\) satisfying
\eqref{qz:M2-equality} is
\(\mathbb C B_s\). For the square-zero representative \(A=E_{12}\),
this space is
\(\mathbb C\operatorname{diag}(1,-\rho)\).

For \(n\ge2\), every equality pair for \(f_0\) is obtained by
extending one of these two-dimensional pairs by zero on an orthogonal
complement, applying a common unitary similarity, and multiplying
the two matrices by independent nonzero scalars.
\end{proposition}

\begin{proof}
Write \(B=\left(\begin{smallmatrix}x&y\\ w&v\end{smallmatrix}\right)\).
For \(A=A_s\), substitute \(a=1\), \(b=-\rho\), \(z=s\) and
\(t=\rho\) in the factorisation \eqref{eq:schur-gram}. The second
row of the Schur factor vanishes. Dividing the other rows by their constant
factors and using \((1-\rho)/(1+\rho)=\rho\), we see that equality
is equivalent to the three equations
\[
 \rho s x+sv+(1-\rho^2)y=0,\qquad
 -\rho x+v-sy=0,\qquad
 x+\rho v+\rho s w=0.
\]
The coefficient matrix on \(x,v,y\) has determinant
\(-(1-\rho^2)(1+\rho^2+s^2)\ne0\). Thus \(w\) determines the
remaining entries uniquely, even at \(s=0\). Setting \(w=2N_s\)
and solving gives the entries in \eqref{qz:M2-B}.

For \(A=E_{12}\) the same factorisation has \(a=b=0\) and \(z=1\).
Its three nonzero rows give \(\rho x+v=0\), \(y=0\) and \(w=0\),
as required. Simultaneous unitary similarity and independent
nonzero scalings preserve equality, so these two calculations also
give the equality spaces for the first arguments in
Corollary~\ref{qz:M2}. In arbitrary dimension the common subspace
given by Theorem~\ref{thm:support-rigidity} must have dimension two, because
on a common one-dimensional support the two matrices commute and
\(f_0=0\). Restriction to the plane preserves the functional and both
norms, as does extension by zero. More quantitatively,
\eqref{eq:support-remainder} bounds the loss due to the part of
\(B\) outside any supporting plane for \(A\).
\end{proof}

Among \(2\times2\) matrices, existence of an equality partner
depends only on the eigenvalues of the first argument, by
Corollary~\ref{qz:M2}. It therefore survives arbitrary similarity of
that argument. In higher dimension the common support is an additional
condition.

For every \(s>0\), the matrix \(A_s\) is invertible and nonnormal.
Since
\[
 \det B_s=-\rho s^2(s^2+2)^2\ne0,
\]
its equality partners in dimension two are invertible as well.
Theorem~\ref{qz:r-equality} then gives strict inequality for the
corresponding \(r\)-bound. At \(s=0\), the normal first argument
\(\operatorname{diag}(1,-\rho)\) and its partner
\(2(1+\rho^2)E_{21}\) attain the sharp \(r\)-bound. At the other end of
the family,
\[
 \frac{A_s}{\sqrt{1+\rho^2+s^2}}\longrightarrow E_{12}
 \qquad(s\longrightarrow\infty).
\]
Thus the family of first arguments admitting equality joins a normal matrix to a
square-zero limit after Frobenius normalisation.

The classification also gives the optimal stable-rank restriction
on an equality pair,
\begin{equation}
 \max\{\operatorname{sr}(A),\operatorname{sr}(B)\}\le1+\rho^2
 =4-2\sqrt2 .
 \label{qz:extreme-stable-rank}
\end{equation}
Indeed the singular values \(s_1\ge s_2\) of \(A_s\) satisfy
\(s_1s_2=|\det A_s|=\rho\) and \(s_1^2\ge1+s^2\), the squared
norm of its first row. Hence
\(\operatorname{sr}(A_s)=1+\rho^2/s_1^4\le1+\rho^2\), with
equality precisely at \(s=0\). The square-zero representative has
stable rank one. The same bound for \(B\) follows by adjoint symmetry.

\subsection{Three comparisons of products}

The following comparisons detect strictness using products of the given
matrices, without finding a common two-dimensional support.

\begin{proposition}
\label{qz:comparisons}
Every equality pair satisfies
\begin{equation}
 \|BA\|_{\F}>\|AB\|_{\F},\qquad
 \|BA\|_{\F}\ge\|BA^*\|_{\F},\qquad
 \|BA\|_{\F}\ge\|A^*B\|_{\F}.
 \label{qz:three-comparisons}
\end{equation}
Within such a pair, equality in the second comparison is equivalent
to \(A\) being normal, and equality in the third to \(B\) being normal.
For any pair satisfying \(\|BA\|_{\F}\le\|AB\|_{\F}\), the stronger bound
\(f_0(A,B)\le\|A\|_{\F}^2\|B\|_{\F}^2\) holds.
\end{proposition}

\begin{proof}
Expansion gives
\[
 f_0(A,B)=\frac12\|[B,A]\|_{\F}^2
 +\frac12\bigl(\|BA\|_{\F}^2-\|AB\|_{\F}^2\bigr).
\]
When \(\|BA\|_{\F}\le\|AB\|_{\F}\), the second summand is nonpositive
and Theorem~\ref{thm:projection} at \(q=1\) bounds the first by
\(\|A\|_{\F}^2\|B\|_{\F}^2\). Since \(c_0>1\), this excludes equality
for nonzero \(A,B\). For an equality pair, \eqref{qz:f-r} gives
\[
 \tfrac12\bigl(\|BA\|_{\F}^2-\|BA^*\|_{\F}^2\bigr)=\Sigma_r(A,B)\ge0.
\]
If the difference vanishes, Theorem~\ref{qz:r-equality} makes \(A\)
normal. Conversely, \(AA^*=A^*A\) implies \(\|BA\|_{\F}=\|BA^*\|_{\F}\)
by cyclicity of the trace. For the third comparison apply the second
to \((B^*,A^*)\), using the symmetry \eqref{eq:adjoint}.
\end{proof}

The same two products give a direct diagonalisation of \(f_0\).
In the order \(BA,AB\), the scalar matrix \(M_0\) from
Section~\ref{sec:principles} has orthogonal eigenvectors \((1,-\rho)\)
and \((\rho,1)\), with eigenvalues \(c_0\) and \(-\rho/2\). Resolving
both products into these directions gives
\begin{equation}
 f_0(A,B)=\frac{c_0}{1+\rho^2}\|BA-\rho AB\|_{\F}^2
          -\frac{\rho}{2(1+\rho^2)}\|\rho BA+AB\|_{\F}^2.
 \label{sc:product-splitting}
\end{equation}

\begin{example}[Both squares are needed]\label{qz:splitting-obstruction}
A single square in \eqref{sc:product-splitting} would suffice to
prove the sharp bound if
\(\|BA-\rho AB\|_{\F}^2\le(1+\rho^2)\|A\|_{\F}^2\|B\|_{\F}^2\).
The corresponding bound for the deformed commutator does hold when
one argument is normal. CKOS also give a counterexample on
\(2\times2\) matrices at deformation parameter \(2\)
\cite[Proposition~2 and the example following it]{CKOS2022}.
At the particular parameter \(\rho\) required here, take
\[
 A=\begin{pmatrix}5&8\\0&-2\end{pmatrix},\qquad
 B=\begin{pmatrix}-3&1\\9&0\end{pmatrix}.
\]
Indeed \(\|A\|_{\F}^2\|B\|_{\F}^2=93\cdot91=8463\), while
\[
 \|BA-\rho AB\|_{\F}^2
 =\left\|\begin{pmatrix}-15&-26\\45&72\end{pmatrix}
          -\rho\begin{pmatrix}57&5\\-18&0\end{pmatrix}\right\|_{\F}^2
 =15314-3606\sqrt2.
\]
The normalised squared norm is therefore \(1.20694\ldots\), exceeding
\(1+\rho^2=4-2\sqrt2=1.17157\ldots\) by a little over three per cent.
The same pair has \(f_0(A,B)=9905<8463c_0\). The loss comes from
discarding the second square.
\end{example}

\subsection{The mixed term in Hermitian parts}

For Hermitian \(X,Y\), the two signs in \(X\pm iY\) separate
the averaged remainder from the term that distinguishes \(f_0\) from
\(r\). This also gives an equivalent formulation of the sharp bound
that can be compared with the open lower endpoint.

\begin{proposition}
\label{qz:mixed}
Let \(A=X+iY\), where \(X=X^*\) and \(Y=Y^*\).  Then
\begin{equation}
 c_0\|A\|_{\F}^2\|B\|_{\F}^2-f_0(A,B)
 =\Sigma_r(X,B)+\Sigma_r(Y,B)
   +2\operatorname{Im}\langle BX,BY\rangle.
 \label{qz:mixed-identity}
\end{equation}
The universal upper bound \eqref{qz:conjecture} is equivalent to
either of the following estimates for all Hermitian \(X,Y\) and all \(B\).
Theorem~\ref{thm:projection} therefore gives
\begin{align}
 2\bigl|\operatorname{Im}\langle BX,BY\rangle\bigr|
 &\le\Sigma_r(X,B)+\Sigma_r(Y,B),
 \label{qz:mixed-target}\\
 \bigl|\operatorname{Im}\langle BX,BY\rangle\bigr|^2
 &\le \Sigma_r(X,B)\,\Sigma_r(Y,B).
 \label{qz:mixed-product}
\end{align}
Equality in the sharp \(f_0\)-bound is equivalent to
\begin{equation}
 \Sigma_r(X,B)=\Sigma_r(Y,B)=-\operatorname{Im}\langle BX,BY\rangle .
 \label{qz:mixed-equality}
\end{equation}
\end{proposition}

\begin{proof}
Put \(P=BX\) and \(Q=BY\).  The Hilbert--Schmidt inner product is
linear in its second argument, so
\[
 \frac12\bigl(\|BA\|_{\F}^2-\|BA^*\|_{\F}^2\bigr)
 =\frac12\bigl(\|P+iQ\|_{\F}^2-\|P-iQ\|_{\F}^2\bigr)
 =-2\operatorname{Im}\langle P,Q\rangle.
\]
Combining this equality with \eqref{qz:f-r} and
\eqref{qz:remainder-split} proves \eqref{qz:mixed-identity}.
Apply Theorem~\ref{thm:projection} to \(X+iY\) and \(X-iY\) with
the same \(B\). Both deficits are nonnegative, while changing \(Y\)
to \(-Y\) reverses the mixed term and preserves the two remainders.
This proves \eqref{qz:mixed-target}. Conversely,
\eqref{qz:mixed-target} makes \eqref{qz:mixed-identity} nonnegative
for every \(A\), since \(A=X+iY\) exhausts the whole matrix space.

For \(s>0\), replacing \((X,Y)\) by \((sX,s^{-1}Y)\) leaves the
mixed term unchanged. The right side of \eqref{qz:mixed-target}
becomes \(s^2\Sigma_r(X,B)+s^{-2}\Sigma_r(Y,B)\). Its infimum over
\(s>0\) is \(2\sqrt{\Sigma_r(X,B)\Sigma_r(Y,B)}\), including when a
remainder vanishes. This proves \eqref{qz:mixed-product} from
\eqref{qz:mixed-target}, and the arithmetic--geometric mean inequality
gives the converse. Set \(a=\Sigma_r(X,B)\), \(b=\Sigma_r(Y,B)\)
and \(w=\operatorname{Im}\langle BX,BY\rangle\). Then \(a,b\ge0\) and
\[
 \Delta_0(A,B)=a+b+2w\ge a+b-2\sqrt{ab}
 =(\sqrt a-\sqrt b)^2 .
\]
It follows that \(\Delta_0(A,B)=0\) if and only if \(a=b=-w\).
\end{proof}

Cyclicity of the trace gives
\[
 2i\,\operatorname{Im}\langle BX,BY\rangle
   =\operatorname{tr}\!\bigl(B^*B(YX-XY)\bigr).
\]
Thus the mixed term vanishes for normal \(A\). At the other extreme,
take \(A=A_s,\ B=B_s\) with \(s>0\) in Proposition~\ref{qz:M2-pairs}.
Here \(\Delta_0=0\) and \(\Sigma_r(A,B)>0\) since \(A_s\) is nonnormal.
By \eqref{qz:remainder-split} and \eqref{qz:mixed-equality}, both factors
on the right of \eqref{qz:mixed-product} are equal and strictly positive.
The coefficient \(1\) in \eqref{qz:mixed-product} is therefore sharp.

The two factors in \eqref{qz:mixed-product} can be computed from
\eqref{qz:remainder-formula} in eigenbases of \(X\) and \(Y\)
respectively. They do not directly polarise to the mixed term.
Indeed, let \(G_B\) be the Hermitian form obtained by polarising
\(A\mapsto\Sigma_r(A,B)\). On comparing
\(\Sigma_r(X+iY,B)
 =\Sigma_r(X,B)+\Sigma_r(Y,B)-2\operatorname{Im}G_B(X,Y)\)
with \eqref{qz:remainder-split}, we find
\(\operatorname{Im}G_B(X,Y)=0\) for all Hermitian \(X,Y\).
In contrast, \(\operatorname{Im}\langle BX,BY\rangle\) can be nonzero.
For example, take
\[
 X=\begin{pmatrix}-1&0\\0&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&1\\1&-1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&-1+i\\0&-1\end{pmatrix}.
\]
Direct multiplication gives \(\langle BX,BY\rangle=1-i\),
\(r(X,B)=0\), \(r(Y,B)=12\), and
\(\|B\|_{\F}^2=\|X\|_{\F}^2+\|Y\|_{\F}^2=4\).
Consequently
\[
 2|\operatorname{Im}\langle BX,BY\rangle|=2
 <\Sigma_r(X,B)+\Sigma_r(Y,B)=8\sqrt2-4
 <\|BX\|_{\F}^2+\|BY\|_{\F}^2=10 .
\]
Bounding the mixed term by the sum of these two squared norms already
loses too much to recover \eqref{qz:mixed-target}.

\section{Two-sided bounds for the relaxation-rate functional}
\label{sec:r-spectrum}

The sharp lower bound for \(r\) leads to a candidate lower bound for
\(f_0\), and hence to the limiting case \(q\to-\infty\) of the
conjecture. We first make this link precise. We then describe how the
two bounds for \(r\) change under a trace constraint, when the
operator norm replaces the Frobenius norm, and for square-zero first
arguments. We conclude by extending the adjoint average to every
real parameter.

The sharp Frobenius estimates of CFKO \cite[Theorem~1]{CFKO2021}
are
\begin{equation}
 \gamma\|A\|_{\F}^2\|B\|_{\F}^2
 \le r(A,B)\le c_0\|A\|_{\F}^2\|B\|_{\F}^2,\qquad
 \gamma=\frac{1-\sqrt2}{2}.
 \label{qz:r-two-sided}
\end{equation}
Proposition~\ref{qz:remainder} and Theorem~\ref{qz:r-equality}
give the upper bound and its equality cases. The lower remainder
links the relaxation-rate functional to an open endpoint of the CKOS
problem.

\subsection{The lower endpoint of the negative-parameter problem}

Write
\(\Lambda_r(A,B)=r(A,B)-\gamma\|A\|_{\F}^2\|B\|_{\F}^2\).
For \(H=H^*\), use an orthonormal eigenbasis of \(H\), with real
eigenvalues \(h_i\) and entries \(\widetilde b_{ji}\) of \(B\) in
that basis. The lower square completion of CFKO
\cite[Proposition~3]{CFKO2021}, with all remaining terms retained,
gives
\begin{align}
 \Lambda_r(H,B)
 &=-\gamma\|H\|_{\F}^2\sum_i|\widetilde b_{ii}|^2\notag\\
 &\quad+\sum_{i\ne j}|\widetilde b_{ji}|^2
 \left[c_0(h_i-\rho h_j)^2-\gamma
       \sum_{k\notin\{i,j\}}h_k^2\right].
 \label{qz:lower-average}
\end{align}
Indeed the corresponding coefficient in \(r(H,B)\) is
\(h_i^2-h_i h_j\), and \(1-\gamma=c_0\), \(c_0\rho^2=-\gamma\),
\(2c_0\rho=1\). For \(A=X+iY\) with Hermitian \(X,Y\), additivity
of \(r\) and of the squared norm gives
\(\Lambda_r(A,B)=\Lambda_r(X,B)+\Lambda_r(Y,B)\). This proves
nonnegativity of \(\Lambda_r\) for every pair.

For the lower endpoint CFKO give \(A=\operatorname{diag}(1,\rho)\),
\(B=E_{12}\), extended by zero to larger matrices
\cite[proof of Proposition~3]{CFKO2021}. The vanishing of all terms
in \eqref{qz:lower-average} describes every pair of nonzero matrices
attaining that endpoint. Precisely, they have the form
\begin{equation}
 A=\alpha(\rho uu^*+vv^*),\qquad B=\beta vu^* ,
 \label{qz:lower-r-equality}
\end{equation}
for orthonormal \(u,v\) and nonzero scalars \(\alpha,\beta\).
Indeed, if \(\widetilde b_{ji}\ne0\) in the Hermitian case, then
\(i\ne j\), \(h_i=\rho h_j\ne0\), and all other eigenvalues vanish.
The reverse entry is excluded by \(h_j-\rho h_i\ne0\).
For general \(A\), its nonzero Hermitian parts must attain equality
with the same \(B\). The range and adjoint range of \(B\) fix the projections
\(vv^*\) and \(uu^*\) exactly as in Theorem~\ref{qz:r-equality}.
Conversely, the displayed form gives equality by substitution.

For the unsymmetrised functional \(f_0\), the same number \(\gamma\)
occurs at the endpoint of the reciprocal problem. The following
proposition records the precise implication and a criterion for the
endpoint itself.

\begin{proposition}[The lower endpoint for \(f_0\)]
\label{qz:lower-endpoint}
If \eqref{eq:conj} holds for every \(q<-1\) in a given dimension,
then in that dimension
\begin{equation}
 f_0(A,B)\ge\gamma\|A\|_{\F}^2\|B\|_{\F}^2\qquad\text{for all }A,B .
 \label{qz:lower-target}
\end{equation}
The assertion \eqref{qz:lower-target} is equivalent to
\begin{equation}
 |\operatorname{Im}\langle BX,BY\rangle|^2
 \le \Lambda_r(X,B)\Lambda_r(Y,B)
 \label{qz:lower-mixed}
\end{equation}
for every Hermitian \(X,Y\) and every \(B\) of that dimension.
In every dimension \(n\ge2\), no universal lower coefficient larger
than \(\gamma\) is possible.
\end{proposition}

\begin{proof}
For \(q<-1\), Proposition~\ref{pr:symmetry} rewrites the upper
bound as a lower bound with coefficient \(c_-(p)\) for \(p=1/q\).
Let \(p\to0^-\). Continuity of \(f(B,A;p)\) and \(c_-(p)\), with
\(c_-(0)=\gamma\), proves the first assertion after exchanging the
two arguments.

For \(A=X+iY\), \eqref{qz:f-r} gives
\[
 f_0(A,B)-\gamma\|A\|_{\F}^2\|B\|_{\F}^2
 =\Lambda_r(X,B)+\Lambda_r(Y,B)-2\operatorname{Im}\langle BX,BY\rangle .
\]
Applying the asserted lower bound for both signs of \(Y\) bounds
\(2|\operatorname{Im}\langle BX,BY\rangle|\) by the sum of the
two remainders. Replacing \((X,Y)\) by \((sX,Y/s)\) and taking the
infimum over \(s>0\) gives \eqref{qz:lower-mixed}, also when a
remainder vanishes. Conversely, \eqref{qz:lower-mixed} and the
arithmetic--geometric mean inequality give \eqref{qz:lower-target}.

Finally, take the Hermitian matrix \(A=\operatorname{diag}(\rho,1)\)
and \(B=E_{21}\), extending by zero in larger dimensions. Here
\(f_0(A,B)=r(A,B)=\gamma\|A\|_{\F}^2\|B\|_{\F}^2\) by
\eqref{qz:lower-r-equality}.
\end{proof}

For \(p\le-1\), the lower bound with coefficient \(c_-(p)\) follows
from Theorem~\ref{thm:projection} at \(1/p\). For \(-1<p<0\), it is
equivalent to the open CKOS upper bound at \(q=1/p\). At \(p=0\)
the preceding pair shows that the largest possible lower coefficient
is at most \(\gamma\). Whether \(\gamma\) works for every pair is
exactly the question in \eqref{qz:lower-mixed}, and
Corollary~\ref{nx:negative-endpoint} proves the lower bound strictly
when one matrix is nilpotent of rank two and the other is nonzero.
For positive \(p\) the proposed coefficient \(c_-(p)\) fails already
at \(p=1/2\). To see this, take
\[
 A=\begin{pmatrix}0&1&0\\0&3&4\\0&0&2\end{pmatrix},\qquad
 B=\begin{pmatrix}0&2&1\\-2&9&13\\1&0&12\end{pmatrix}.
\]
Here \(\|BA\|_{\F}^2=5182\), \(\|AB\|_{\F}^2=9136\) and
\(\langle BA,AB\rangle=6829\). Since \(\|A\|_{\F}^2=30\) and
\(\|B\|_{\F}^2=404\), \eqref{eq:exp} yields
\[
 \frac{f(A,B;1/2)}{\|A\|_{\F}^2\|B\|_{\F}^2}
 =-\frac{329}{8080}
 <\frac{3-\sqrt{10}}4=c_-(1/2).
\]
The strict comparison follows from \(6389^2>10\cdot2020^2\).

\subsection{Traceless and square-zero first arguments}

For traceless \(A\), CFKO sharpen both constants by exploiting the
identity \(\sum_i h_i=0\) in the Hermitian case and then passing to
Hermitian parts \cite[Proposition~4 and Theorem~2]{CFKO2021}. The
proof below expresses this scalar optimisation as a rank-two eigenvalue
calculation on the trace-zero hyperplane.

\begin{proposition}[The traceless bounds of Chruściński, Fujii, Kimura and Ohno]
\label{qz:traceless-r}
If \(\operatorname{tr}A=0\), put
\(\gamma_{\pm,n}=(1\pm\sqrt{2(1-1/n)})/2\). Then
\[
 \gamma_{-,n}\|A\|_{\F}^2\|B\|_{\F}^2
 \le r(A,B)\le
 \gamma_{+,n}\|A\|_{\F}^2\|B\|_{\F}^2 .
\]
Both coefficients are optimal in each dimension \(n\ge2\).
\end{proposition}

\begin{proof}
For a traceless Hermitian \(A\), its vector of eigenvalues
\(h=(h_1,\ldots,h_n)\) lies in the real hyperplane
\(\mathbf1^\perp\), where \(\mathbf1=(1,\ldots,1)\).
Let \(P\) denote orthogonal projection onto this hyperplane.
For \(i\ne j\) set \(u=Pe_i\) and \(v=e_i-e_j\).
Then the coefficient of \(|b_{ji}|^2\) in the eigenbasis above is
\[
 h_i(h_i-h_j)=(h\cdot u)(h\cdot v).
\]
The symmetric matrix of this form is \((uv^{\mathsf T}+vu^{\mathsf T})/2\).
Here \(u\cdot v=1\) and \(\|u\|\|v\|=\sqrt{2(1-1/n)}\).
For \(n>2\) the vectors are independent. Applying the matrix to
\(u/\|u\|\pm v/\|v\|\) gives the eigenvalues \(\gamma_{\pm,n}\),
and the form vanishes on their orthogonal complement. For \(n=2\)
the vectors are positively proportional, giving the bound
\(0\le(h\cdot u)(h\cdot v)\le\|h\|^2\).
The diagonal coefficients vanish in all dimensions. Summing over
the entries of \(B\) proves the bounds for Hermitian \(A\).
For a general traceless \(A\), both Hermitian parts are traceless,
so their bounds add by \eqref{qz:remainder-split}.

For \(n>2\), take \(B=E_{ji}\) and let \(A\) be diagonal with
\(h=u/\|u\|\pm v/\|v\|\). Both endpoints are attained. In dimension
two take \(A=\operatorname{diag}(1,-1)\). The choices \(B=E_{21}\)
and \(B=I\) attain the upper and lower endpoints, respectively.
\end{proof}

We now measure \(A\) in operator norm. When \(A^2=0\), a spectral
calculation will also determine the best upper and lower bounds for
each fixed \(A\).

\begin{proposition}
\label{prop:r-universal-mixed}
For arbitrary complex square matrices of the same size,
\begin{equation}
\label{eq:r-universal-mixed}
 -\frac14\|A\|_{\op}^2\|B\|_{\F}^2
 \le r(A,B)\le
 2\|A\|_{\op}^2\|B\|_{\F}^2.
\end{equation}
Both constants are optimal in every dimension at least two.
\end{proposition}

\begin{proof}
Put \(M=\|A\|_{\op}\|B\|_{\F}\). Both products \(BA,AB\) have
Frobenius norm at most \(M\), so \(f_0(A,B)\le2M^2\) by its
definition. Replacing \(A\) by \(A^*\) and averaging gives the
upper bound. For the lower bound put \(x=\|BA\|_{\F}\) and
\(y=\|BA^*\|_{\F}\). Since
\(\|AB\|_{\F},\|A^*B\|_{\F}\le M\), expansion of the definition
and Cauchy--Schwarz yield
\[
 r(A,B)\ge\frac12\bigl(x^2+y^2-Mx-My\bigr)
 =\frac12\bigl((x-M/2)^2+(y-M/2)^2\bigr)-\frac{M^2}{4}.
\]
For \(B=E_{12}\), the choices
\(A=\operatorname{diag}(1,1/2)\) and
\(A=\operatorname{diag}(1,-1)\) attain the lower and upper bounds,
respectively.  Appending zero rows and columns gives the examples in
larger dimensions.
\end{proof}

For a square-zero first argument, the sign of \(r(A,B)\) for varying
\(B\) is determined by the nonzero singular values of \(A\). The next
proposition gives all the eigenvalues of the form in \(B\).

\begin{proposition}
\label{prop:square-zero-r-spectrum}
Let \(A\in M_n(\mathbb C)\setminus\{0\}\) satisfy \(A^2=0\).
Write \(\ell=\operatorname{rank} A\), and let
\(d_1\ge\cdots\ge d_\ell>0\) be its nonzero singular values.
Define the self-adjoint operator \(\mathcal R_A\) on the
Hilbert--Schmidt matrix space by
\begin{equation}
\label{eq:r-superoperator}
 \mathcal R_A(X)
 =\frac12X(AA^*+A^*A)
 -\frac12\bigl(AXA^*+A^*XA\bigr).
\end{equation}
Then \(r(A,B)=\langle B,\mathcal R_A(B)\rangle\).
The eigenvalues of \(\mathcal R_A\) are listed below with multiplicity.
\begin{itemize}
\item \(d_j(d_j+d_i)/2\) and \(d_j(d_j-d_i)/2\), once each for every
ordered pair \(1\le i,j\le \ell\).
\item \(d_j^2/2\), repeated \(2(n-\ell)\) times for each \(1\le j\le \ell\).
\item \(0\), repeated a further \(n(n-2\ell)\) times.
\end{itemize}
Multiplicities are added when listed values coincide.  In particular,
\begin{equation}
\label{eq:r-extreme-eigenvalues}
 \lambda_{\max}(\mathcal R_A)=d_1^2,
 \qquad
 \lambda_{\min}(\mathcal R_A)
 =\frac12\min_{1\le j\le \ell}d_j(d_j-d_1).
\end{equation}
Consequently \(r(A,B)\ge0\) for every \(B\) if and only if all the
nonzero singular values of \(A\) are equal.
\end{proposition}

\begin{proof}
The formula for \(\mathcal R_A\) follows by averaging
\(\K_{A,0}\) and \(\K_{A^*,0}\).  Since
\(\Ran A\subseteq\ker A\), the subspaces
\(U=\Ran A\) and
\(V=\Ran A^*=(\ker A)^\perp\) are
orthogonal.  Both have dimension \(\ell\), hence \(2\ell\le n\).
Singular-value decomposition of the bijection \(A:V\to U\) gives
orthonormal bases \(u_1,\dots,u_\ell\) and \(v_1,\dots,v_\ell\) such that
\(Av_i=d_i u_i\).  In the decomposition
\(U\oplus V\oplus W\), where \(W=(U\oplus V)^\perp\),
\[
 A=\begin{pmatrix}0&D&0\\0&0&0\\0&0&0\end{pmatrix},
 \qquad D=\operatorname{diag}(d_1,\dots,d_\ell),
 \qquad AA^*+A^*A=\operatorname{diag}(D^2,D^2,0).
\]
Writing \(X=(X_{ij})_{1\le i,j\le3}\) in this decomposition gives
\begin{equation}
\label{eq:r-block-form}
 2\mathcal R_A(X)=
 \begin{pmatrix}
 X_{11}D^2-DX_{22}D&X_{12}D^2&0\\
 X_{21}D^2&X_{22}D^2-DX_{11}D&0\\
 X_{31}D^2&X_{32}D^2&0
 \end{pmatrix}.
\end{equation}
For vectors \(\xi,\eta\) in these orthonormal bases, let
\(E_{\xi\eta}=\xi\eta^*\).  On each two-dimensional space
\(\operatorname{span}\{E_{u_i u_j},E_{v_i v_j}\}\), the matrix of
\(\mathcal R_A\) is
\[
 \frac12\begin{pmatrix}
 d_j^2&-d_i d_j\\
 -d_i d_j&d_j^2
 \end{pmatrix}.
\]
These spaces give the first family of eigenvalues.  The blocks
\(X_{12},X_{21},X_{31},X_{32}\) give \(d_j^2/2\) with total
multiplicity \(2(n-\ell)\) for each \(j\).  The remaining blocks
\(X_{13},X_{23},X_{33}\), whose combined dimension is \(n(n-2\ell)\),
are annihilated.  This accounts for all \(n^2\) dimensions.

The largest listed value is \(d_1^2\).  In the family
\(d_j(d_j-d_i)/2\), the smallest value for fixed \(j\) occurs at
\(i=1\), while all other families are nonnegative. This proves
\eqref{eq:r-extreme-eigenvalues} and the final assertion.
\end{proof}

\begin{corollary}
\label{cor:square-zero-r-bounds}
If \(A\in M_n(\mathbb C)\) satisfies \(A^2=0\), then
\begin{align}
\label{eq:r-square-zero-op}
 -\frac18\|A\|_{\op}^2\|B\|_{\F}^2
 &\le r(A,B)\le\|A\|_{\op}^2\|B\|_{\F}^2,\\
\label{eq:r-square-zero-F}
 \frac{1-\sqrt2}{4}\|A\|_{\F}^2\|B\|_{\F}^2
 &\le r(A,B)\le\|A\|_{\F}^2\|B\|_{\F}^2.
\end{align}
The upper constants are optimal in every dimension at least two, and
the lower constants are optimal in every dimension at least four.
In dimensions two and three the sharp lower bound is \(r(A,B)\ge0\).
\end{corollary}

\begin{proof}
There is nothing to prove if \(A=0\).  Otherwise retain the notation
of Proposition~\ref{prop:square-zero-r-spectrum}.  The operator-norm
lower bound follows from
\[
 \frac12d_j(d_j-d_1)
 =\frac12(d_j-d_1/2)^2-\frac18d_1^2
 \ge-\frac18\|A\|_{\op}^2.
\]
For the Frobenius lower bound, the elementary inequality
\[
 t^2-st\ge\frac{1-\sqrt2}{2}(s^2+t^2)
 \qquad(s,t\in\mathbb R)
\]
follows by taking the smallest eigenvalue of
\(\begin{psmallmatrix}0&-1/2\\-1/2&1\end{psmallmatrix}\).
For \(i\ne j\) this gives
\[
 \frac12d_j(d_j-d_i)
 \ge\frac{1-\sqrt2}{4}(d_i^2+d_j^2)
 \ge\frac{1-\sqrt2}{4}\sum_{h=1}^{\ell} d_h^2.
\]
The terms with \(i=j\) in the minus branch are zero, and the remaining
eigenvalues are nonnegative. This proves the lower bounds.  The upper bounds follow from
\(\lambda_{\max}(\mathcal R_A)=d_1^2\le\|A\|_{\F}^2\).

For sharpness of the upper bounds take
\(A=E_{12}\) and \(B=E_{11}-E_{22}\).  For the lower bounds, in
dimension four put
\[
 C_u=E_{13}+uE_{24},\qquad B=E_{12}+E_{34},\qquad0<u\le1.
\]
Direct substitution gives
\[
 r(C_u,B)=u^2-u,\qquad
 \|C_u\|_{\op}^2=1,\qquad
 \|C_u\|_{\F}^2=1+u^2,\qquad
 \|B\|_{\F}^2=2.
\]
Taking \(u=1/2\) gives equality in the lower bound
\eqref{eq:r-square-zero-op}, and taking \(u=\sqrt2-1\) gives equality in
the lower bound~\eqref{eq:r-square-zero-F}.  The examples extend by
zero blocks to every larger dimension.  Finally, a nonzero square-zero
matrix in dimension two or three has rank one, and its associated
operator \(\mathcal R_A\) is positive semidefinite with a zero
eigenvalue, by Proposition~\ref{prop:square-zero-r-spectrum}.
\end{proof}

\subsection{The adjoint average for every parameter}

At \(q=0\) the following two-sided estimate is Theorem~1 of
CFKO \cite{CFKO2021}. When \(A\) is normal, replacing its diagonal
entries in an eigenbasis by their conjugates leaves \(f(A,B;q)\)
unchanged. The upper bound on the adjoint average then coincides
with the normal-matrix result of CKOS \cite[Theorem~1]{CKOS2023}.
Combining their diagonal calculation for Hermitian matrices with
CFKO's additivity over the Hermitian parts yields both endpoints
for arbitrary \(A,B\) and every real \(q\).

\begin{proposition}[The adjoint average for general \(q\)]
\label{sc:averaged-allq}
Let \(q\in\mathbb R\), and define
\[
 r_q(A,B)=\tfrac12\bigl(f(A,B;q)+f(A^*,B;q)\bigr).
\]
Then \(r_q(A,B)=r(A,B)+q\,r(A,B^*)\), and
\begin{equation}
 c_-(q)\|A\|_{\F}^2\|B\|_{\F}^2
 \ \le\ r_q(A,B)\ \le\
 c(q)\|A\|_{\F}^2\|B\|_{\F}^2 .
 \label{sc:averaged-sharp}
\end{equation}
For each real \(q\), both constants are attained in every dimension \(n\ge2\).
\end{proposition}

\begin{proof}
Expansion gives \(f(A,B;q)=f_0(A,B)+q f_0(B,A)\). Averaging this
identity over \(A,A^*\) and using \eqref{eq:adjoint} proves the first
claim. Applying the additivity of \(r\) to \(B\) and \(B^*\) shows
that \(r_q\) is additive over the Hermitian parts of its first argument. If \(A=H=H^*\) has eigenvalues \(h_i\), then
in an eigenbasis the coefficient of \(|b_{ji}|^2\) in
\(r_q(H,B)=f(H,B;q)\) is
\[
 h_i^2+q h_j^2-(1+q)h_i h_j
 =\begin{pmatrix}h_i&h_j\end{pmatrix}
 M_q\begin{pmatrix}h_i\\h_j\end{pmatrix}.
\]
The diagonal coefficients vanish. For \(i\ne j\), the eigenvalues
\(c_-(q)\le0<c(q)\) of \(M_q\), together with
\(h_i^2+h_j^2\le\|H\|_{\F}^2\), give both bounds.
Summing over the Hermitian parts proves \eqref{sc:averaged-sharp}.
For either endpoint let \(A\) be real diagonal with
\((h_i,h_j)\) a corresponding unit eigenvector of \(M_q\) at two
distinct indices, all other entries zero, and take \(B=E_{ji}\).
\end{proof}

\clearpage

\part{Structured matrices and the remaining negative parameters}\label{part:negative}

\section{Weighted partial permutations, square-zero and binormal matrices}
\label{sec:weighted}

Theorem~\ref{thm:projection} leaves the range \(q<-1\) open for general
matrices. We begin with a class on which the two matrix products in
\eqref{eq:exp} split into orthogonal parts. The splitting gives a
direct proof for all \(q\), and in the square-zero subclass one can
determine the exact maximum for each fixed matrix.

A weighted partial permutation matrix has at most one nonzero entry in
each row and each column. Since \eqref{eq:conj} is invariant under
simultaneous unitary similarity, we consider every \(A\) that admits
such a representation in some orthonormal basis \(e_1,\ldots,e_n\).
In that basis, with \(E_{ij}=e_i e_j^*\), this means
\begin{equation}
\label{eq:weighted-form}
 A=\sum_{j\in \mathcal J}w_jE_{\pi(j),j},
\end{equation}
where \(\mathcal J\subseteq\{1,\ldots,n\}\), \(\pi:\mathcal J\to\{1,\ldots,n\}\) is
injective, and \(w_j\in\mathbb C\setminus\{0\}\) for \(j\in \mathcal J\).
Thus \(Ae_j=w_j e_{\pi(j)}\) on \(\mathcal J\), and \(Ae_j=0\) otherwise.
The arrows \(j\to\pi(j)\) form disjoint directed paths and cycles,
including loops. By unitary diagonalisation, every normal matrix is
represented by loops. A directed path gives a weighted shift, that is,
a nilpotent Jordan block with nonzero weights in place of ones.
Cycles also give nonsingular nonnormal examples. In dimension three, for instance,
\[
 C_\varepsilon=E_{21}+\varepsilon E_{32}+\varepsilon E_{13},
 \qquad 0<\varepsilon<1,
\]
satisfies \(C_\varepsilon^3=\varepsilon^2 I\), while
\(C_\varepsilon^*C_\varepsilon=\operatorname{diag}(1,\varepsilon^2,\varepsilon^2)\)
and \(C_\varepsilon C_\varepsilon^*=\operatorname{diag}(\varepsilon^2,1,\varepsilon^2)\).

\begin{theorem}
\label{thm:weighted}
If \(A\in M_n(\C)\) admits a weighted partial permutation
representation, then for all \(B\in M_n(\C)\) and all real \(q\),
\begin{equation}
\label{eq:weighted-bound}
 f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2 .
\end{equation}
If \(B\) admits such a representation, then
\(f(A,B;q)\le c(q)\|A\|_{\F}^2 S_2(B)\).
For every fixed \(q\), the constant \(c(q)\) is optimal on this class in
each dimension \(n\ge2\).
\end{theorem}

\begin{proof}
If \(A=0\) both estimates are immediate. For \(A\) of the form
\eqref{eq:weighted-form}, the eigenvalues of \(A^*A\) are the weights
\(|w_j|^2\), completed with zeros. Hence \(U=S_2(A)\) bounds the sum
of the squared moduli of any two weights with distinct indices.
The only entries of \(B\) that can contribute to the diagonals of \(BA\) or \(AB\) are
\(B_{j,\pi(j)}\) for \(j\in \mathcal J\). This singles out the subspace
\[
 \mathcal V=\operatorname{span}\{E_{j,\pi(j)}:j\in \mathcal J\}.
\]
Write \(B=B_{\mathcal V}+B_\perp\), with \(B_{\mathcal V}\in\mathcal V\) and \(B_\perp\in\mathcal V^\perp\)
in the Hilbert--Schmidt inner product. If
\(B_{\mathcal V}=\sum_{j\in \mathcal J} b_j E_{j,\pi(j)}\), then
\[
 B_{\mathcal V}A=\sum_{j\in \mathcal J}w_jb_jE_{jj},\qquad
 AB_{\mathcal V}=\sum_{j\in \mathcal J}w_jb_jE_{\pi(j),\pi(j)}.
\]
Both matrices are diagonal, whereas \(B_\perp A\) and \(AB_\perp\) have
zero diagonal. Orthogonality in each term of \eqref{eq:exp} gives
\begin{equation}
\label{eq:weighted-orthogonal-splitting}
 f(A,B;q)=f(A,B_{\mathcal V};q)+f(A,B_\perp;q).
\end{equation}

To bound the second term, put \(p_j=|w_j|^2\) if \(j\in \mathcal J\) and \(p_j=0\)
otherwise. Similarly let \(r_k=|w_j|^2\) if \(k=\pi(j)\) and \(r_k=0\)
if \(k\notin\pi(\mathcal J)\). For \(X\in\mathcal V^\perp\), multiplying by \(A\)
scales and reorders the relevant rows and columns, giving
\[
 \|XA\|_{\F}^2+\|AX\|_{\F}^2
 =\sum_{j,k=1}^n (p_j+r_k)|X_{jk}|^2 .
\]
If \(X_{jk}\ne0\), two positive summands \(p_j,r_k\) come from
distinct weights. Indeed, they can arise from the same index only
when \(k=\pi(j)\), in which case \(X_{jk}=0\) by orthogonality.
Thus each contributing coefficient is at most \(U\), and
\eqref{eq:envelope} yields
\begin{equation}
\label{eq:weighted-offgraph}
 f(A,X;q)\le c(q)U\|X\|_{\F}^2
 \qquad(X\in\mathcal V^\perp).
\end{equation}

On \(\mathcal V\), the two displayed diagonal products have the same Frobenius
norm, since \(\pi\) is injective. Equation~\eqref{eq:exp} therefore gives
\[
 f(A,B_{\mathcal V};q)=\frac{1+q}{2}\|B_{\mathcal V}A-AB_{\mathcal V}\|_{\F}^2
 =\frac{1+q}{2}
   \left\|\sum_{j\in \mathcal J}w_jb_j(e_j-e_{\pi(j)})\right\|^2 .
\]
The last vector is the image of \(b=(b_j)_{j\in \mathcal J}\) under the
weighted incidence matrix \(C\) whose \(j\)-th column is
\(w_j(e_j-e_{\pi(j)})\). For each vertex \(i\), let \(d_i\) be the
sum of \(|w_j|^2\) over its incident nonloop edges. There is at most
one incoming and one outgoing edge, so \(d_i\le U\). For every
\(y\in\C^n\),
\[
 \|C^*y\|^2=\sum_{j\in\mathcal J}|w_j|^2|y_j-y_{\pi(j)}|^2
       \le 2\sum_i d_i |y_i|^2\le 2U\|y\|^2 .
\]
For \(q\ge-1\) the contribution from \(\mathcal V\) is therefore at
most \((1+q)U\|B_{\mathcal V}\|_{\F}^2\), and for \(q<-1\) it is
nonpositive. Since \(c(q)\ge\max\{0,1+q\}\), combining this estimate
with \eqref{eq:weighted-offgraph} in the orthogonal splitting
\eqref{eq:weighted-orthogonal-splitting} proves \eqref{eq:weighted-bound}.

Taking adjoints reverses every edge and conjugates its weight, so the
class is closed under adjoints. The result for a structured second
argument follows from \eqref{eq:adjoint}. Finally, the equality pair
after \eqref{eq:envelope} has first argument \(E_{12}\), which belongs
to the class in every dimension \(n\ge2\).
\end{proof}

The proof recovers the normal case of \cite{CKOS2023} and treats
paths and cycles with the same estimate. When \(A^2=0\), an
orthonormal basis can be chosen so that all paths have a single edge.
In this situation the largest weight controls the entire quadratic form.

\begin{theorem}
\label{thm:square-fixed}
If \(A\in M_n(\mathbb C)\) satisfies \(A^2=0\), then
\begin{equation}
\label{eq:square-fixed}
 f(A,B;q)\le c(q)\|A\|_{\op}^2\|B\|_{\F}^2
 \qquad(B\in M_n(\mathbb C),\ q\in\mathbb R).
\end{equation}
For each fixed \(A\ne0\) and real \(q\), a nonzero \(B\) attains
equality. Equivalently,
\(\lambda_{\max}(\K_{A,q})=c(q)\|A\|_{\op}^2\).
If \(B^2=0\), the corresponding bound is
\begin{equation}
\label{eq:square-fixed-second}
 f(A,B;q)\le c(q)\|A\|_{\F}^2\|B\|_{\op}^2,
\end{equation}
with equality for a suitable nonzero \(A\) whenever \(B\ne0\).
\end{theorem}

\begin{proof}
It suffices to consider \(A\ne0\). Since
\(\operatorname{Ran} A\subseteq\ker A\), the left and right singular
spaces \(\Ran A\) and \((\ker A)^\perp\) are orthogonal.
Consequently a singular-value decomposition gives
\[
 A=\sum_{i=1}^r d_i u_i v_i^*,\qquad
 r=\operatorname{rank} A,\qquad d_1\ge\cdots\ge d_r>0,
\]
where all \(2r\) vectors \(u_i,v_i\) together form an orthonormal
system and \(d_1=\|A\|_{\op}\). Complete this system to an
orthonormal basis and write \(E_{\xi\eta}=\xi\eta^*\) for its
matrix units.

In \eqref{eq:K}, the terms \(A^*XA\) and \(AXA^*\) give the only
couplings between different matrix units. For each pair \(i,j\),
they couple \(E_{v_i v_j}\) with \(E_{u_i u_j}\). On their span, in
the indicated order, \(\K_{A,q}\) has matrix
\[
 D_{ij}M'_qD_{ij},\qquad
 D_{ij}=\operatorname{diag}(d_i,d_j),\qquad
 M'_q=\begin{pmatrix}q&-(1+q)/2\\-(1+q)/2&1\end{pmatrix}.
\]
Interchanging the two coordinates of \(M_q\) gives \(M'_q\),
so \(M'_q\preceq c(q)I_2\). This bounds the restriction of \(\K_{A,q}\)
by \(c(q)D_{ij}^2\preceq c(q)d_1^2I_2\).
When \(i=j=1\) the restriction is \(d_1^2M'_q\) and attains the
stated upper bound.

On each remaining matrix unit \(E_{\xi\eta}\), the operator acts by
the scalar \(a_\eta+qb_\xi\), where
\(a_{u_j}=d_j^2\), \(b_{v_i}=d_i^2\), and the
unlisted values are zero. These scalars are at most
\((1+\max\{q,0\})d_1^2\le c(q)d_1^2\).
This accounts for an orthonormal basis of the full matrix space and
proves \eqref{eq:square-fixed} with attainment. Applying it to
\(B^*,A^*\) gives \eqref{eq:square-fixed-second} by \eqref{eq:adjoint}.
\end{proof}

For a nonzero square-zero first argument, equality in the original
Frobenius bound is possible precisely at rank one. Indeed, equality
with a nonzero partner forces \(\|A\|_{\F}=\|A\|_{\op}\) by
\eqref{eq:square-fixed}, and attainment in the theorem proves the
converse. The same reasoning applies to a square-zero second argument.
At \(q=1\), the fixed-matrix upper bound also follows from the
Cartesian-variance estimate in the proof of \cite[Corollary~5]{Aud2010}.

A path with two edges already shows the limit of the operator-norm
bound. With \(N_3=E_{12}+E_{23}\) and \(B=\operatorname{diag}(1,-2,1)\),
one has \(\|N_3\|_{\op}=1\), \(\|B\|_{\F}^2=6\), and
\[
 f(N_3,B;1)=\|[N_3,B]\|_{\F}^2=18
 >c(1)\|N_3\|_{\op}^2\|B\|_{\F}^2=12 .
\]

The commutation identity \([AA^*,A^*A]=0\) defines the class of
\emph{binormal} matrices \cite{Campbell1972,Campbell1974}.

\begin{proposition}
\label{prop:weighted-boundary}
Every matrix admitting a weighted partial permutation representation
satisfies \([AA^*,A^*A]=0\). The converse fails. For \(u>0\), \(u\ne1\), the matrix
\[
 W_u=\begin{pmatrix}
 1/\sqrt2&1/\sqrt2&0\\
 0&0&u\\
 1/\sqrt2&-1/\sqrt2&0
 \end{pmatrix}
\]
has commuting \(W_uW_u^*\) and \(W_u^*W_u\) and has no such
representation.
\end{proposition}

\begin{proof}
In the basis of \eqref{eq:weighted-form}, both \(AA^*\) and \(A^*A\)
are diagonal. For the displayed example, direct multiplication gives
\[
 W_uW_u^*=\operatorname{diag}(1,u^2,1),\qquad
 W_u^*W_u=\operatorname{diag}(1,1,u^2).
\]
When \(u\ne1\), the ordered pairs of diagonal entries are distinct,
so the three joint eigenspaces are the coordinate lines. Every
orthonormal basis diagonalising both matrices is therefore obtained by
permuting the coordinate vectors and multiplying them by phases.
Such operations preserve the number of nonzero entries in each row
up to permutation of the rows. Two rows of \(W_u\) have two nonzero
entries, which rules out \eqref{eq:weighted-form}. At \(u=1\) the
matrix is unitary and belongs to the class by normality.
\end{proof}

The commutation test identifies precisely which triangular nilpotents admit the path representation
in dimension three. If \(A=aE_{12}+bE_{23}+cE_{13}\), then
\[
 [AA^*,A^*A]_{13}=\overline{ab}\,c^2 .
\]
For \(abc\ne0\), Proposition~\ref{prop:weighted-boundary} rules out a
weighted partial permutation representation in every orthonormal basis.
If any one of \(a,b,c\) vanishes, \(A\) is either already of the form
\eqref{eq:weighted-form} or is square-zero. Theorem~\ref{nx:theorem} treats \(abc\ne0\)
through the rank of the matrix.

\subsection{Leading singular directions for the remaining parameters}

When \(q<-1\), the sign of \(t\) prevents the projection used in
Theorem~\ref{thm:projection} from giving the required estimate in
general. If the two leading singular directions coincide or are
orthogonal, the test matrix can be chosen to take advantage of the
new sign.

\begin{theorem}[Leading singular vectors]\label{thm:binormal}
Let \(A\ne0\), and let \(u,v\) be unit vectors with
\(Av=s_1(A)u\) and \(A^*u=s_1(A)v\). If \(u\perp v\) or
\(u,v\) are collinear, then
\[
 f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2
 \qquad(B\in M_n(\C),\ q\in\R).
\]
The estimate holds in particular for every binormal \(A\). A
corresponding hypothesis on \(B\) gives the upper bound
\(c(q)\|A\|_{\F}^2 S_2(B)\). The coefficient \(c(q)\) is sharp.
\end{theorem}
\begin{proof}
It remains to consider \(q<-1\). Choose \(R=s_2(A)^2\) in
Lemma~\ref{lem:projection-test}, put \(s=s_1(A)\), and write
\(A=suv^*+C\) as in Theorem~\ref{thm:projection}. If \(s_1=s_2\),
the first case of the lemma gives the result directly, for any
leading singular directions. Suppose \(s_1>s_2\). If the directions
are collinear, take \(H=uu^*=vv^*\). Then
\(A^*H+tHA^*=ksvu^*\), and \eqref{eq:projection-test} follows
from \(s^2\ge\delta\).

For \(u\perp v\), take \(H=uu^*-vv^*\). We have \(Hu=u\), \(Hv=-v\),
\(\|H\|_{\F}^2=2\), \(\|H\|_{\op}=1\), and
\[
 A^*H+tHA^*=(1-t)svu^*+G,\qquad G=C^*H+tHC^* .
\]
Here \(v^*G=Gu=0\). Also
\(C^*H=-(C^*v)v^*\) and \(HC^*=u(Cu)^*\), so their Frobenius
norms are at most \(\|C\|_{\op}=s_2\). Since \(t<0\),
\(\|G\|_{\F}\le(1-t)s_2\) and \(k^2=(1+t)^2\le(1-t)^2\).
Consequently
\[
 \tfrac12 k^2\delta\|H\|_{\F}^2+\|G\|_{\F}^2
 \le(1-t)^2(\delta+s_2^2)=(1-t)^2s^2 ,
\]
as required by \eqref{eq:projection-test}.

For binormal \(A\) with \(s_1>s_2\), the rank-one spectral
projections \(vv^*,uu^*\) of its commuting Gram matrices commute.
Their ranges coincide or are orthogonal, so the bound applies.
Taking adjoints interchanges the two leading directions and preserves
binormality, which gives the conclusion for \(B\) by
\eqref{eq:adjoint}. Finally, the pair \(E_{12},E_{11}-tE_{22}\) is
binormal in each argument and attains both bounds.
\end{proof}

Every weighted partial permutation is binormal by
Proposition~\ref{prop:weighted-boundary}, so the leading-direction
theorem also gives the bound with \(S_2(A)\) for every weighted partial
permutation \(A\). The direct
proof above also splits the quadratic form along the edges of the
weighted partial permutation and their orthogonal complement.
The criterion extends beyond binormality even at small stable rank.
For example, \(A=4E_{12}+E_{21}+E_{31}\) has \(u=e_1\), \(v=e_2\)
and stable rank \(9/8\), whereas \([A^*A,AA^*]_{23}=16\).

\section{Sharp mixed-norm bounds}
\label{sec:universal-mixed}

How much of the conjectured estimate survives when one Frobenius norm
is replaced by an operator norm? We determine the optimal coefficient
for this pair of norms and use it to restrict the singular values of a
possible counterexample at \(q<-1\). The argument starts with the
product estimate \eqref{eq:envelope}, which gives
\[
 f(A,B;q)\le c(q)\bigl(\|BA\|_{\F}^2+\|AB\|_{\F}^2\bigr)
 \le 2c(q)\|A\|_{\op}^2\|B\|_{\F}^2 .
\]
Thus \(\sr(A)\ge2\) suffices for every real \(q\), as does \(\sr(B)\ge2\)
by adjoint symmetry. For \(q<-1\) the question is therefore confined
to pairs in which the leading singular value of each matrix carries
more than half its squared Frobenius norm. The three-cycle
\(C_\varepsilon\) of Section~\ref{sec:weighted} has stable rank
\(1+2\varepsilon^2\). For \(0<\varepsilon<1/\sqrt2\), this is below
two, yet Theorem~\ref{thm:weighted} covers \(C_\varepsilon\) with
every second argument.

Keeping track of the two product norms separately gives the optimal
coefficient in the mixed-norm estimate.

\begin{theorem}
\label{thm:universal-mixed}
Define
\begin{equation}
\label{eq:universal-g}
 g(q)=
 \begin{cases}
 -\dfrac{(1-q)^2}{4q},&q<-\dfrac13,\\[2mm]
 2(1+q),&q\ge-\dfrac13 .
 \end{cases}
\end{equation}
For all \(A,B\in M_n(\mathbb C)\) and all real \(q\),
\begin{equation}
\label{eq:universal-mixed}
 f(A,B;q)\le g(q)
 \min\bigl\{\|A\|_{\op}^2\|B\|_{\F}^2,\,
              \|A\|_{\F}^2\|B\|_{\op}^2\bigr\}.
\end{equation}
The coefficient \(g(q)\) is optimal for each \(q\), already for real
\(2\times2\) matrices.
\end{theorem}

\begin{proof}
Assume \(A,B\ne0\) and put \(m=\|A\|_{\op}\|B\|_{\F}\),
\(s=\|BA\|_{\F}/m\) and \(u=\|AB\|_{\F}/m\). Both \(s\) and \(u\)
belong to \([0,1]\). By \eqref{eq:exp} and Cauchy--Schwarz,
\[
 \frac{f(A,B;q)}{m^2}
 \le s^2+qu^2+|1+q|su
 \le 1+qu^2+|1+q|u .
\]
The last quadratic attains its maximum on \([0,1]\) at \(u=1\) for
\(q\ge-1/3\). For \(q<-1/3\) the maximum is at its vertex
\(u=|1+q|/(-2q)\). Substitution gives \(g(q)\) in both cases, which proves
the estimate with \(\|A\|_{\op}^2\|B\|_{\F}^2\). Adjoint symmetry
gives the other mixed-norm estimate.

For sharpness, take \(B=E_{12}\) and \(A=\operatorname{diag}(a,1)\),
with \(a=(1+q)/(2q)\) for \(q<-1/3\) and \(a=-1\) otherwise.
Then \(|a|\le1\), so the smaller norm product in
\eqref{eq:universal-mixed} equals one. Since \(BA=E_{12}\) and
\(AB=aE_{12}\), direct substitution gives
\(f(A,B;q)=1+qa^2-(1+q)a=g(q)\). If either argument vanishes, both sides of the estimate vanish.
\end{proof}

\begin{corollary}
\label{cor:stable-rank-global}
Let \(A,B\ne0\). The conjectured inequality \eqref{eq:conj} holds if
\[
 \max\{\operatorname{sr}(A),\operatorname{sr}(B)\}\ge g(q)/c(q).
\]
In particular, \(\operatorname{sr}(A)\ge g(q)/c(q)\) suffices for
every \(B\). For \(q<-1\) the threshold satisfies
\begin{equation}\label{eq:negative-mixed-threshold}
 \frac{g(q)}{c(q)}=c(1/q),\qquad 1<c(1/q)<\frac{1+\sqrt2}{2}.
\end{equation}
It decreases strictly with \(q\) and takes every value in the indicated
open interval.
\end{corollary}

\begin{proof}
The minimum in \eqref{eq:universal-mixed} equals
\(\|A\|_{\F}^2\|B\|_{\F}^2/
\max\{\operatorname{sr}(A),\operatorname{sr}(B)\}\).
For \(q<-1\), the identity
\(c(q)c_-(q)=-(1-q)^2/4\) and the negative-parameter reciprocal
relation give \(g(q)/c(q)=c_-(q)/q=c(1/q)\). On \((-1,0)\),
\[
 c'(p)=\tfrac12\left(1+\frac{\sqrt2\,p}{\sqrt{1+p^2}}\right)>0.
\]
As \(q\) increases from \(-\infty\) to \(-1\), its reciprocal decreases
from \(0\) to \(-1\), giving the claimed range and monotonicity.
\end{proof}

The same mixed-norm estimate gives a different test for the
one-sided Ky Fan bound at a fixed \(q<-1\). For a nonzero \(A\),
\begin{equation}\label{eq:negative-kyfan-threshold}
 1+\frac{s_2(A)^2}{s_1(A)^2}\ge c(1/q)
 \quad\Longrightarrow\quad
 f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2
 \quad\text{for every }B .
\end{equation}
Indeed the hypothesis is precisely \(g(q)s_1(A)^2\le c(q)S_2(A)\).
Only the two leading singular values enter this test. The
stable rank in Corollary~\ref{cor:stable-rank-global} includes the
entire tail and yields the original Frobenius bound.

\section{Rank one, orthogonal sums and quadratic matrices}
\label{sx:lr:support-section}

For \(q<-1\), the two-sided support from
Proposition~\ref{sx:lr:support} brings every rank-one matrix within
reach of the two-dimensional theorem. More generally, when \(A\) is
an orthogonal sum, its off-diagonal interactions with \(B\) have a
direct bound. These two reductions also preserve the two-singular-value bound on the
first argument, as we now show for every real \(q\). In this section
we put \(S_2(X)=s_1(X)^2\) for a scalar block, equivalently extending
it by one zero singular value.

\begin{corollary}[Rank-one matrices]
\label{sx:lr:rank-one-support}
For every real \(q\) and every dimension, the CKOS inequality holds
whenever either \(A\) or \(B\) has rank one.
\end{corollary}

\begin{proof}
If \(A\) has rank one, take \(V=V_A=\Ran A+\Ran A^*\), so that \(\dim V\le2\). When \(\dim V=2\) apply
Theorem~\ref{thm:two-dimensional} to \(A_V\). When \(\dim V=1\) the
two scalar products \(B_{11}A_V\) and \(A_V B_{11}\) coincide, so the functional
vanishes on that block. Proposition~\ref{sx:lr:support} proves the
bound in either case, and the adjoint symmetry \eqref{eq:adjoint}
transfers it to a rank-one second argument.
\end{proof}

The rank-one case includes matrices outside the weighted partial
permutation class. Indeed, take unit vectors \(u,v\) such that \(0<|u^*v|<1\). For \(A=uv^*\),
the two Gram matrices \(AA^*=uu^*\) and \(A^*A=vv^*\) are rank-one
projections onto distinct, nonorthogonal lines. They do not commute,
so Proposition~\ref{prop:weighted-boundary} rules out a weighted partial
permutation representation.

For an orthogonal sum of several blocks, the second matrix can mix
the summands. Each rectangular block of \(B\) interacts with just two
summands of \(A\), which allows the same product estimate to control
all off-diagonal contributions.

\begin{proposition}[Orthogonal sums]
\label{sx:lr:direct-sums}
Let \(A=\bigoplus_{i=1}^{\ell}A_i\), with \(\ell\ge2\). For every real
\(q\),
\begin{equation}
 \lambda_{\max}(\K_{A,q})
 \le\max\left\{
     \max_i\lambda_{\max}(\K_{A_i,q}),\,
     c(q)\max_{i\ne j}
       \bigl(\|A_i\|_{\op}^2+\|A_j\|_{\op}^2\bigr)
     \right\}.
 \label{sx:lr:sum-bound}
\end{equation}
In particular, if each \(A_i\) satisfies the CKOS bound against every
matrix of its own size, then \(A\) satisfies the bound against every
matrix of the full size.
\end{proposition}

\begin{proof}
Write \(B=(B_{ij})\) in the same decomposition. The \((i,j)\) blocks
of \(BA\) and \(AB\) are \(B_{ij}A_j\) and \(A_iB_{ij}\), respectively.
The Frobenius inner product sums over these blocks, so the diagonal
blocks contribute \(f(A_i,B_{ii};q)\). For \(i\ne j\), put \(X=B_{ij}\)
and apply the scalar estimate underlying \eqref{eq:envelope} to the
two rectangular matrices \(XA_j,A_iX\). Their contribution is at most
\[
 c(q)\bigl(\|XA_j\|_{\F}^2+\|A_iX\|_{\F}^2\bigr)
 \le c(q)\bigl(\|A_j\|_{\op}^2+\|A_i\|_{\op}^2\bigr)\|X\|_{\F}^2.
\]
Summing and using \(\sum_{i,j}\|B_{ij}\|_{\F}^2=\|B\|_{\F}^2\)
gives \eqref{sx:lr:sum-bound} by the Rayleigh principle. Since
\(\|A_j\|_{\op}^2+\|A_i\|_{\op}^2\le\sum_k\|A_k\|_{\F}^2
=\|A\|_{\F}^2\) for distinct \(i,j\), the last assertion follows.
\end{proof}

\begin{corollary}[Orthogonal sums of known cases]
\label{sx:lr:sum-classes}
For fixed \(q\), the class of first arguments satisfying
\eqref{eq:conj} against every second argument is closed under
orthogonal direct sums. The same closure holds for the class satisfying
\(f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2\) against every partner. For every real \(q\), this includes all
matrices unitarily similar to a direct sum of blocks of size at most
two. More generally, the summands may belong to different classes
for which the bound holds at the same \(q\).
\end{corollary}

\begin{proof}
Apply Proposition~\ref{sx:lr:direct-sums}. For a scalar summand the
diagonal-block functional vanishes, and a two-dimensional summand is
covered by Theorem~\ref{thm:two-dimensional}. All matrices on the full
space are allowed as second arguments, including those with
nonzero entries between different summands. For the stronger form,
the singular values of the sum consist of those of the individual
blocks, including multiplicities. Thus both \(S_2(A_i)\) and
\(\|A_i\|_{\op}^2+\|A_j\|_{\op}^2\) for \(i\ne j\) are at most \(S_2(A)\).
The diagonal and off-diagonal estimates in \eqref{sx:lr:sum-bound}
give the strengthened closure. On blocks of size at most two,
\(S_2(A_i)=\|A_i\|_{\F}^2\), so the two-dimensional theorem proves
this stronger assertion for their sum.
\end{proof}

For instance, \(\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)
\oplus[1]\) belongs to this class although its minimal polynomial
\(x^2(x-1)\) has degree three. A different use of closure is to combine
a nilpotent \(3\times3\) block, covered by Theorem~\ref{nx:theorem},
with a weighted partial permutation block of arbitrary size.
Adjoint symmetry transfers each such conclusion to the second argument.

\begin{corollary}[Quadratic matrices]
\label{sx:lr:quadratic}
If \(A\) or \(B\) is annihilated by a nonzero polynomial of degree at
most two, then the CKOS inequality holds for every real \(q\).
When the polynomial condition holds for \(A\), one has
\(f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2\). When it holds for \(B\), one has
\(f(A,B;q)\le c(q)\|A\|_{\F}^2 S_2(B)\).
In particular, the bounds hold for arbitrary idempotents, which may
be oblique projections. The rank-one case in Corollary~\ref{sx:lr:rank-one-support} follows as well, since
\((uv^*)^2=(v^*u)uv^*\).
\end{corollary}

\begin{proof}
First suppose \((A-\lambda I)(A-\mu I)=0\), allowing repeated roots.
For \(U=\ker(A-\lambda I)\), the inclusion
\(\operatorname{Ran}(A-\mu I)\subseteq U\) yields
\[
 A=\begin{pmatrix}\lambda I&T\\0&\mu I\end{pmatrix}
 \quad\text{on }U\oplus U^\perp.
\]
Take a singular value decomposition of \(T:U^\perp\to U\). Each
matched pair of left and right singular vectors spans a reducing
plane on which \(A\) has matrix
\(\left(\begin{smallmatrix}\lambda&s\\0&\mu\end{smallmatrix}\right)\),
where \(s\) is the corresponding singular value. Any remaining basis
vectors span scalar blocks. Corollary~\ref{sx:lr:sum-classes} now gives
the bound for \(A\). An annihilating polynomial of degree one makes \(A\) scalar
and is covered by taking \(\lambda=\mu\). Finally, conjugating the
coefficients of an annihilating polynomial for \(B\) gives one for
\(B^*\). Thus \eqref{eq:adjoint} proves the claim for \(B\) as well.
\end{proof}

\section{An exact reduction at fixed rank}
\label{sx:lr:section}

Proposition~\ref{sx:lr:support} puts every rank-\(r\) matrix on a
space of dimension at most \(2r\). For the remaining problem at
\(q<-1\), the number of unknowns in the second matrix can be reduced
further. Fix the compression \(X\) of \(B\) to \(\Ran A\), and minimise
the CKOS deficit over the other blocks of \(B\). At rank \(r\ge2\), the minimiser
is unique because those blocks have positive definite quadratic
coefficients. The resulting Hermitian form has only \(r^2\) complex
coordinates and detects equality as well as positivity, for every
real \(q\).

Fix \(q\in\mathbb R\) and let \(A\in M_n(\mathbb C)\) have rank
\(r\ge2\). Put \(U=\Ran A\), \(m=n-r\), and use the
orthogonal decomposition \(U\oplus U^\perp\) to write
\begin{equation}
 A=\begin{pmatrix}T&Z\\0&0\end{pmatrix},\qquad
 \mathsf{A}=\begin{pmatrix}T&Z\end{pmatrix},\qquad
 W=\mathsf{A}\mathsf{A}^*=TT^*+ZZ^*,\qquad M=ZZ^*.
 \label{sx:lr:blocks}
\end{equation}
Thus \(T=A|_U\), \(Z:U^\perp\to U\), and \(\mathsf{A}:\mathbb C^n\to U\)
is onto. In particular \(W\) is positive definite on \(U\), and
\(0\le M\le W\). Choose an orthonormal eigenbasis \(e_1,\ldots,e_r\)
of \(W\) with eigenvalues \(w_1\ge\cdots\ge w_r>0\). Set
\begin{equation}
 S=\operatorname{tr}W=\|A\|_{\F}^2,\qquad
 \lambda=c(q)S,\qquad h=\frac{1+q}{2},\qquad \tau_j=\lambda-w_j.
 \label{sx:lr:parameters}
\end{equation}
For a prescribed \(X\in M_r(\mathbb C)\), define
\begin{equation}
 F=W(\lambda I_U-qW)^{-1},\qquad
 u_j(X)=(hXT-qTX)e_j\quad(1\le j\le r).
 \label{sx:lr:F-u}
\end{equation}
The matrix \(F\) weights the contribution of \(B|_{U^\perp}\), the columns
indexed by \(U^\perp\). The vectors \(u_j(X)\) specify the linear terms in the component of
\(B|_U\) taking values in \(U^\perp\).

\begin{theorem}[Reduction to the range of \(A\)]
\label{sx:lr:reduction}
With the notation above, the minimum of
\(\lambda\|B\|_{\F}^2-f(A,B;q)\) among all \(B\) with prescribed
upper-left block \(X\) is
\begin{align}
 \Phi_{A,q}(X)
 ={}&\lambda\|X\|_{\F}^2-\operatorname{tr}(XWX^*)-q\|TX\|_{\F}^2
       +2h\operatorname{Re}\langle XT,TX\rangle\notag\\
 &-h^2\operatorname{tr}(F X M X^*)
       -\sum_{j=1}^r
       u_j(X)^*M(\tau_jI_U-qM)^{-1}u_j(X).
 \label{sx:lr:Phi}
\end{align}
All inverses in this formula and in \eqref{sx:lr:F-u} exist.
The CKOS bound holds for this \(A\) and every \(B\) if and only if \(\Phi_{A,q}\)
is positive semidefinite. The bound is strict for every \(B\ne0\)
if and only if \(\Phi_{A,q}\) is positive definite.
\end{theorem}

\begin{proof}
\emph{The free blocks.}
Group the columns of \(B\) according to \(U\oplus U^\perp\), writing
\begin{equation}
 B=\begin{pmatrix}B_U&Y\end{pmatrix},\qquad B_U=\binom{X}{R},\qquad
 R\in M_{m,r}(\mathbb C),\quad Y\in M_{n,m}(\mathbb C).
 \label{sx:lr:B-blocks}
\end{equation}
If \(m=0\), the blocks \(R,Y\) are absent. Direct multiplication gives
\begin{equation}
 BA=B_U\mathsf{A},\qquad AB=\begin{pmatrix}\mathsf{A}B_U&\mathsf{A}Y\\0&0\end{pmatrix},\qquad
 \mathsf{A}B_U=TX+ZR,
 \label{sx:lr:products}
\end{equation}
and hence
\begin{align}
 \|BA\|_{\F}^2
 &=\operatorname{tr}(XWX^*)+\operatorname{tr}(RWR^*),\notag\\
 \|AB\|_{\F}^2&=\|TX+ZR\|_{\F}^2+\|\mathsf{A}Y\|_{\F}^2,\notag\\
 \langle BA,AB\rangle
 &=\langle XT,TX+ZR\rangle+\langle XZ,\mathsf{A}Y\rangle.
 \label{sx:lr:expanded-products}
\end{align}
Thus \(R\) and \(Y\) can be minimised independently.

\emph{Positivity of the quadratic coefficients.}
Put \(q_+=\max\{q,0\}\). The hypothesis \(r\ge2\) gives
\(S>w_1\), and \(c(q)\ge1+q_+\) implies
\begin{equation}
 \eta:=\lambda-(1+q_+)w_1>0.
 \label{sx:lr:eta}
\end{equation}
The top eigenvalue of \(\mathsf{A}^*\mathsf{A}\) is \(w_1\), and
\(\|Z\|_{\op}^2=\|M\|_{\op}\le w_1\). It follows that
\begin{align}
 H_Y&:=\lambda I_{\mathbb C^n}-q\mathsf{A}^*\mathsf{A}
       \ \ge\ (\lambda-q_+w_1)I_{\mathbb C^n}>0,
       \label{sx:lr:HY}\\
 H_j&:=\tau_jI_{U^\perp}-qZ^*Z
       \ \ge\ \eta I_{U^\perp},\qquad
 \tau_jI_U-qM\ge\eta I_U.
       \label{sx:lr:Hj}
\end{align}
The same estimates show that \(\lambda I_U-qW>0\).

\emph{Minimisation over \(Y\).}
Substituting \eqref{sx:lr:expanded-products} in \eqref{eq:exp}, the
\(Y\)-dependent terms in the deficit are
\[
 \operatorname{tr}(Y^*H_YY)
 +2h\operatorname{Re}\langle \mathsf{A}^*XZ,Y\rangle.
\]
Completing the square gives the unique minimiser
\begin{equation}
 Y_X=-hH_Y^{-1}\mathsf{A}^*XZ.
 \label{sx:lr:Y-min}
\end{equation}
To evaluate the minimum, use \((\lambda I_U-qW)\mathsf{A}=\mathsf{A}H_Y\), which yields
\begin{equation}
 \mathsf{A}H_Y^{-1}\mathsf{A}^*=W(\lambda I_U-qW)^{-1}=F.
 \label{sx:lr:push-G}
\end{equation}
The minimum is therefore
\(-h^2\operatorname{tr}((XZ)^*F(XZ))
=-h^2\operatorname{tr}(F X M X^*)\).

\emph{Minimisation over \(R\).}
In the eigenbasis of \(W\),
\(\operatorname{tr}(RWR^*)=\sum_j w_j\|Re_j\|^2\).
Writing \(r_j=Re_j\), we can thus collect the terms involving \(R\)
column by column. They are
\[
 \sum_{j=1}^r\left(r_j^*H_jr_j
          +2\operatorname{Re}\bigl(u_j(X)^*Zr_j\bigr)\right).
\]
Since each \(H_j\) is positive definite, the unique minimiser \(R_X\)
satisfies
\begin{equation}
 R_Xe_j=-H_j^{-1}Z^*u_j(X)\qquad(1\le j\le r).
 \label{sx:lr:R-min}
\end{equation}
Using \((\tau_jI_U-qM)Z=ZH_j\) gives
\begin{equation}
 ZH_j^{-1}Z^*=M(\tau_jI_U-qM)^{-1}.
 \label{sx:lr:push-Z}
\end{equation}
Consequently the minimum over these columns is the negative sum in
\eqref{sx:lr:Phi}. The terms independent of \(R,Y\) give its first
line. Together the two completions of squares yield
\begin{align}
 \lambda\|B\|_{\F}^2-f(A,B;q)
 ={}&\Phi_{A,q}(X)+\|H_Y^{1/2}(Y-Y_X)\|_{\F}^2\notag\\
 &+\sum_{j=1}^r\|H_j^{1/2}(R-R_X)e_j\|^2.
 \label{sx:lr:completion}
\end{align}
The vector norms in the last sum are Euclidean. Since the minimum is
taken over exactly those \(B\) whose compression to \(U\) equals the
prescribed operator \(X\), its value is independent of the eigenbasis
chosen to evaluate \eqref{sx:lr:Phi}, including within a repeated
eigenspace of \(W\). The
equivalence for nonnegative forms follows by taking the minimum for
each \(X\). If \(\Phi_{A,q}\) is positive definite, then every
\(X\ne0\) gives a positive deficit. For \(X=0\) the minimising blocks
vanish, and the squared terms are positive unless \(B=0\). Conversely,
if the full deficit is positive for every \(B\ne0\), its minimum at
a prescribed \(X\ne0\) is attained at a nonzero matrix and is positive.
\end{proof}

\begin{corollary}[Inertia and equality]
\label{sx:lr:inertia}
Let \(\mathscr S_{A,q}\) denote the self-adjoint operator on
\(M_r(\mathbb C)\) representing \(\Phi_{A,q}\) in the Hilbert--Schmidt
inner product. The full deficit \(\lambda I-\K_{A,q}\) has the same
number of negative and zero eigenvalues as \(\mathscr S_{A,q}\),
and \(n^2-r^2\) additional positive eigenvalues, counted with
multiplicity. The map
\begin{equation}
 X\longmapsto B_X=\begin{pmatrix}\binom{X}{R_X}&Y_X\end{pmatrix}
 \label{sx:lr:kernel-lift}
\end{equation}
is a linear bijection between the two kernels, from the reduced
operator to the full one. If \(\mathscr S_{A,q}\ge0\), it gives all
second arguments attaining equality.
\end{corollary}

\begin{proof}
Both \(R_X\) and \(Y_X\) depend linearly on \(X\), so
\((X,R,Y)\mapsto(X,R-R_X,Y-Y_X)\) is an invertible linear change of
coordinates. By \eqref{sx:lr:completion}, it splits the deficit as an
orthogonal sum of \(\Phi_{A,q}\) and a positive definite form of
dimension \(mr+nm=n^2-r^2\). Sylvester's law of inertia gives the
eigenvalue counts. The kernel in the new coordinates consists of
\((X,0,0)\) with \(X\in\ker\mathscr S_{A,q}\), which in the original
coordinates gives precisely \eqref{sx:lr:kernel-lift}. For a positive
semidefinite form, the kernel is the set of vectors at which the form
vanishes.
\end{proof}

\begin{remark}[The rank-two test]
\label{sx:lr:rank-two}
At rank two, \(\Phi_{A,q}\) has four complex coordinates and involves
only \(2\times2\) inverses. Its possible input data admit a simple
description. Scale \(A\) to \(\|A\|_{\F}=1\), which preserves the CKOS
inequality, and use the eigenbasis of \(W\). Then
\[
 W=\operatorname{diag}(w,1-w),\qquad
 \tfrac12\le w<1,\qquad
 TT^*\le W,\qquad M=W-TT^*.
\]
Conversely, for any such \(w\) and \(T\in M_2(\mathbb C)\), the matrix
\[
 A=\begin{pmatrix}T&M^{1/2}\\0&0\end{pmatrix}\in M_4(\mathbb C)
\]
has rank two, since \(\begin{pmatrix}T&M^{1/2}\end{pmatrix}
\begin{pmatrix}T&M^{1/2}\end{pmatrix}^*=W>0\). It realises exactly
these data. At a generic point with \(w>1/2\), the real parameter
\(w\) and the four complex entries of \(T\) initially give nine real
parameters. Diagonal unitary conjugation in this eigenbasis removes
one relative phase, and an overall scalar phase of \(A\) removes
another. Thus seven real parameters remain at a generic point for
fixed \(q\).

To display the reduced matrix, stack the two columns
of \(X\) into a vector \(\operatorname{vec}X\), in that order.
With \(\otimes\) denoting the Kronecker product, put
\[
 U_T=T^{\mathsf T}\otimes I_2,\quad V_T=I_2\otimes T,\quad
 \mathsf{V}=hU_T-qV_T,\qquad
 L_j=M(\tau_jI_2-qM)^{-1}\quad(j=1,2).
\]
Indeed, \(U_T\) and \(V_T\) represent right and left multiplication
by \(T\), so \(\mathsf{V}\operatorname{vec}X\) stacks the two vectors
\(u_j(X)\). Formula~\eqref{sx:lr:Phi} now reads
\(\Phi_{A,q}(X)=(\operatorname{vec}X)^*\mathscr S_{A,q}
                     \operatorname{vec}X\), where the explicit
\(4\times4\) Hermitian matrix in this basis is
\begin{align}
 \mathscr S_{A,q}={}&\lambda I_4-W\otimes I_2-q V_T^*V_T
           +h(U_T^*V_T+V_T^*U_T)\notag\\
 &{}-h^2 M^{\mathsf T}\otimes F
     -\mathsf{V}^*\operatorname{diag}(L_1,L_2)\mathsf{V} .
 \label{sx:lr:matrix-four}
\end{align}
This matrix has at most one negative eigenvalue, by
Lemma~\ref{nx:inertia} and Corollary~\ref{sx:lr:inertia}.
A positive determinant proves strictness and a negative determinant
disproves positivity. At a single zero of the determinant one still needs information
on the signs of the other eigenvalues.

For a fixed \(q\), the CKOS inequality holds for every first argument
of rank two in every dimension and every second argument if and only if
\(\det\mathscr S_{A,q}\ge0\) on the entire parameter set above.
Indeed, the parametrisation realises every admissible point and every
positive semidefinite matrix has nonnegative determinant. For the
converse, join any admissible
\((W,T)\) by a straight segment to
\((I_2/2,I_2/\sqrt2)\). The segment stays admissible because
\(TT^*\preceq W\) is equivalent to positivity of the block matrix
\(\left(\begin{smallmatrix}W&T\\T^*&I_2\end{smallmatrix}\right)\),
which depends affinely on the data. At the scalar endpoint,
\(M=0\), \(f(T,X;q)=0\) and the reduced operator is \(c(q)I_4\).
Along the segment the determinant is a rational function without
poles by Theorem~\ref{sx:lr:reduction}. Since it is positive at one
endpoint, it has only finitely many zeros. Global nonnegativity of the
determinant would therefore give positive definiteness along the
segment away from those zeros, and positive semidefiniteness at the
zeros by continuity.

For the weighted Frobenius conjecture, Suzuki uses a determinant identity
to prove that his \(4\times4\) Hermitian matrix is positive semidefinite
on its admissible parameter set \cite[Theorem~3.6]{Suzuki2026}.
For the mixed functional at fixed \(q<-1\), a decomposition of
\(\det\mathscr S_{A,q}\) as a sum of products of functions nonnegative
throughout our parameter set would settle the rank-two case.
Each product would have to vanish on the planar equality family
described in Section~\ref{sec:rank-two-contraction}.

These same coordinates give the dimension of the two-sided support.
The projection of \(\Ran A^*\) onto \(U^\perp\) has range
\(\Ran Z^*\). Hence
\begin{equation}
 \dim(\Ran A+\Ran A^*)=2+\operatorname{rank}Z
                      =2+\operatorname{rank}M .
 \label{sx:lr:dimension-M}
\end{equation}
The nilpotent subfamily is precisely \(T^2=0\).
Indeed, nilpotence of \(A\) makes \(T=A|_U\) nilpotent on a plane,
and conversely \(A^3=T^2A\) after identifying the range with \(U\).
This is the family treated in the following section.
\end{remark}

\begin{example}[The face \(M=0\)]\label{sx:lr:example}
Here \(ZZ^*=0\), so \(Z=0\), \(W=TT^*\) and \(A=T\oplus0\).
Both minimising blocks in \eqref{sx:lr:Y-min} and
\eqref{sx:lr:R-min} vanish. Thus for a rank-two first argument
\[
 \Phi_{A,q}(X)=c(q)\|T\|_{\F}^2\|X\|_{\F}^2-f(T,X;q).
\]
In a Schur basis for \(T\), the matrix of this form is the Gram
matrix in \eqref{eq:schur-gram} divided by \(D\). In particular, if
\(a,b\) are the two eigenvalues of \(T\), \eqref{eq:det2} gives
\[
 \det\mathscr S_{A,q}
 =\frac{4(1+t)^4\|T\|_{\F}^4}{D^4}|a+tb|^2|b+ta|^2.
\]
Consequently the form is positive semidefinite everywhere on this
face and singular precisely at the displayed zeros. For example,
at \(q=-2\) one has \(t=3-\sqrt{10}\). Taking
\(T=\operatorname{diag}(1,-t)\) and \(X=E_{21}\) gives
\(XT=X\), \(TX=-tX\) and \(\Phi_{A,-2}(X)=0\).
\end{example}

\begin{remark}[The specialisation \(q=0\)]
\label{sx:lr:q-zero}
Here \(h=1/2\), \(F=W/\lambda\), and the spectral decomposition of
\((\lambda I_U-W)^{-1}\) combines the column terms in \eqref{sx:lr:Phi}
into one trace. This gives the basis-independent expression
\begin{align*}
 \Phi_{A,0}(X)
 ={}&\lambda\|X\|_{\F}^2-\operatorname{tr}(XWX^*)
       +\operatorname{Re}\langle XT,TX\rangle\\
 &-\frac1{4\lambda}\operatorname{tr}(W X M X^*)
   -\frac14\operatorname{tr}
       \bigl(MXT(\lambda I_U-W)^{-1}T^*X^*\bigr),
 \qquad \lambda=\frac{1+\sqrt2}{2}\,S .
\end{align*}
\end{remark}

\section{Nilpotent matrices of rank at most two}
\label{nx:section}

Remark~\ref{sx:lr:rank-two} identifies the nilpotent part of the
rank-two problem by the condition \((A|_{\Ran A})^2=0\).
Already in dimension three this includes matrices outside the binormal
class. Indeed, every nilpotent \(3\times3\) matrix is unitarily similar
to \(aE_{12}+bE_{23}+cE_{13}\). At \(c=0\) this is a weighted shift,
whereas for \(abc\ne0\) its Gram matrices do not commute, as shown in
Section~\ref{sec:weighted}. The next theorem covers this entire
family and every nilpotent matrix of rank two in higher dimensions.
At rank two, the common-plane theorem gives strictness when \(q>-1\),
and the operator-norm estimate below gives strictness at \(q=-1\).
For \(q<-1\) we use the
computer-assisted determinant certificate in Appendix~\ref{app:certificate},
whose calculations take place in an integer polynomial ring.

\begin{theorem}[Nilpotent matrices of rank at most two]
\label{nx:theorem}
Let \(n\ge2\), and let \(A\in M_n(\mathbb C)\) be nilpotent with
\(\operatorname{rank} A\le2\). Then
\[
 f(A,B;q)\le c(q)\|A\|_{\F}^2\|B\|_{\F}^2
 \qquad\bigl(B\in M_n(\mathbb C),\ q\in\mathbb R\bigr).
\]
If \(\operatorname{rank} A=2\), the inequality is strict for every
\(B\ne0\). For each fixed \(q\), the constant \(c(q)\) is optimal in
every dimension \(n\ge2\). It remains optimal under the restriction
\(\operatorname{rank} A=2\) in every dimension \(n\ge3\).
\end{theorem}

\begin{proof}
The case \(A=0\) is immediate, and Corollary~\ref{sx:lr:rank-one-support}
settles rank one for all \(q\). Suppose that \(A\) has rank two and
\(B\ne0\). For \(q>-1\), Theorem~\ref{thm:projection} gives the bound.
If equality held, Theorem~\ref{thm:support-rigidity} would put \(A\)
on a two-dimensional reducing subspace, with zero restriction on its
orthogonal complement. A nilpotent operator on a plane has rank at
most one. At \(q=-1\) we have \(c(-1)=1\) and
\[
 f(A,B;-1)=\|BA\|_{\F}^2-\|AB\|_{\F}^2
 \le\|A\|_{\op}^2\|B\|_{\F}^2
 <\|A\|_{\F}^2\|B\|_{\F}^2,
\]
because \(A\) has two nonzero singular values.

For \(q<-1\), Proposition~\ref{sx:lr:support} and the normal form in
Lemma~\ref{nx:normal-form} reduce strictness to a block \(N_4\) of size
four. Write \(S=\|N_4\|_{\F}^2\) and take \(t,D\) from
\eqref{nx:parameter}, so \(1-\sqrt2<t<0\) and \(D>0\). The operator
\(\mathcal L_t=D(c(q)SI-\K_{N_4,q})\) has two scalar blocks equal to
\((1+t)^2S\). Lemma~\ref{nx:arithmetic} proves that the determinant
of the remaining block is positive. Thus \(\det\mathcal L_t>0\), and
Lemma~\ref{nx:inertia} gives positive definiteness of the full deficit.

For sharpness, take \(A=E_{12}\) and
\(B=(E_{11}-tE_{22})/(1+t^2)^{1/2}\), now with \(t\) corresponding
to any fixed real \(q\). This is the unit equality pair of
Section~\ref{sec:principles}. In dimension \(n\ge3\), keep \(B\) fixed
and put \(A_\varepsilon=E_{12}+\varepsilon E_{23}\). Each
\(A_\varepsilon\) with \(\varepsilon>0\) is nilpotent of rank two,
and continuity gives
\[
 \lim_{\varepsilon\downarrow0}
 \frac{f(A_\varepsilon,B;q)}
      {\|A_\varepsilon\|_{\F}^2\|B\|_{\F}^2}=c(q).
\]
\end{proof}

\begin{corollary}
\label{nx:dimension-three}
Every nilpotent \(A\in M_3(\mathbb C)\) satisfies
\[
 f(A,B;q)\le c(q)\|A\|_{\F}^2\|B\|_{\F}^2
 \qquad(B\in M_3(\mathbb C),\ q\in\mathbb R).
\]
In particular, for arbitrary \(a,b,c\in\mathbb C\),
\[
 A=\begin{pmatrix}0&a&c\\0&0&b\\0&0&0\end{pmatrix}
 \quad\Longrightarrow\quad
 f(A,B;q)\le c(q)(|a|^2+|b|^2+|c|^2)\|B\|_{\F}^2.
\]
If \(ab\ne0\), the last inequality is strict for every \(B\ne0\).
Equivalently, for a nilpotent \(3\times3\) matrix with \(A^2\ne0\),
\(\lambda_{\max}(\K_{A,q})<c(q)\|A\|_{\F}^2\).
\end{corollary}

\begin{proof}
A nilpotent \(3\times3\) matrix has rank at most two. In the displayed
triangular form, rank two is equivalent to \(ab\ne0\), and is also
equivalent to \(A^2\ne0\). Apply Theorem~\ref{nx:theorem}.
\end{proof}

Since nilpotence and rank are preserved by adjoints,
\eqref{eq:adjoint} also gives strictness when the rank-two
nilpotent matrix occurs in the second argument. The case \(abc\ne0\)
also explains the role of this theorem alongside Theorem~\ref{thm:binormal}.
The nonzero blocks of \(AA^*\) and \(A^*A\) act on coordinates
\(1,2\) and \(2,3\), respectively. Each is a Hermitian \(2\times2\)
matrix with a nonzero off-diagonal entry, so its leading eigenvector
has two nonzero coordinates. The left and right leading singular vectors
of \(A\) thus have exactly one nonzero coordinate in common. They are
neither orthogonal nor collinear.

In dimension three, Appendix~\ref{app:three-paper} gives a separate
factorisation of an \(8\times8\) determinant. In arbitrary dimension
the next two subsections prove the normal form and determinant estimate
used above. The last subsection gives an analytic proof for all
\(q\) when \(\operatorname{tr}(A^*A^2)=0\).

\subsection{A four-dimensional normal form}

At rank two the space \(\Ran A+\Ran A^*\) has dimension at most four.
Nilpotence determines an adapted orthonormal basis in which only four
entries of \(A\) can be nonzero. We can change the phase of \(A\) as
well as the common orthonormal basis for \(A,B\), since both operations
preserve \eqref{eq:conj}.

\begin{lemma}
\label{nx:normal-form}
Let \(A\) be nilpotent of rank two. After adjoining a zero block if
necessary, multiplying by a scalar of modulus one, and taking a unitary
similarity, \(A\) is an orthogonal direct sum of a (possibly absent) zero block and
\begin{equation}
\label{nx:canonical}
 N_4=N_4(a,b,c,d)=
 \begin{pmatrix}
 0&a&c&d\\
 0&0&b&0\\
 0&0&0&0\\
 0&0&0&0
 \end{pmatrix}.
\end{equation}
The parameters may be chosen with \(a,b>0,\ c,d\ge0\) if
\(A^2\ne0\), and with \(a=c=0,\ b,d>0\) if \(A^2=0\).
\end{lemma}

\begin{proof}
Suppose first that \(A^2\ne0\), and put \(U=\Ran A\).
The restriction \(A|_U\) is a nonzero nilpotent operator on the
two-dimensional space \(U\). Choose an orthonormal basis \(e_1,e_2\)
of \(U\) such that
\[
 \Ran A^2=\mathbb C e_1,\qquad
 Ae_1=0,\qquad Ae_2=a e_1,\qquad a>0.
\]
Since \(A(U)\subseteq\mathbb C e_1\), one has \(A^*e_2\perp U\).
Moreover \(A^*e_2\ne0\), for otherwise \(e_2\) would be orthogonal to
\(\Ran A=U\). Set
\[
 b=\|A^*e_2\|>0,\qquad e_3=A^*e_2/b.
\]
Then \(Ae_3=\zeta e_1+be_2\) for some \(\zeta\in\mathbb C\).
On \(W=\operatorname{span}\{e_1,e_2,e_3\}^{\perp}\), the range of
\(A\) is contained in \(\mathbb C e_1\). Normalising the orthogonal projection of \(A^*e_1\) onto
\(W\), when nonzero, gives a unit vector \(e_4\) with \(Ae_4=d e_1\)
and \(d>0\). If that projection vanishes, take \(d=0\) and choose any
unit vector \(e_4\in W\), adjoining a zero dimension first if needed.
The operator \(A\) vanishes on the orthogonal complement of \(\operatorname{span}\{e_1,e_2,e_3,e_4\}\),
and its range is contained in that span. This gives the claimed
reducing block, initially with \(\zeta\) in place of \(c\).

If \(\zeta\ne0\), set \(\omega=\zeta/|\zeta|\) and
\[
 V=\operatorname{diag}(1,\overline\omega,\overline\omega^2,
                         \overline\omega).
\]
Replacing the block by \(V^*(\omega N_4)V\) leaves \(a,b,d\)
unchanged and replaces \(\zeta\) by \(|\zeta|\). If \(\zeta=0\), use
\(\omega=1\).

If \(A^2=0\), its range is orthogonal to \(\Ran A^*\).
A singular value decomposition therefore gives two orthogonal
two-dimensional weighted shifts. Ordering the four singular vectors suitably
gives \eqref{nx:canonical} with \(a=c=0\) and \(b,d>0\).
\end{proof}

\subsection{A determinant test for strictness}

For the real matrix \(N_4(a,b,c,d)\) in \eqref{nx:canonical}, write
\(S=a^2+b^2+c^2+d^2\). For any real \(t\), set \(D=1+2t-t^2\) and \(N=t^2+2t-1\), and define
\begin{equation}
\label{nx:polynomial-operator}
 \mathcal L_t(X)
 =(1+t)^2SX-DXN_4N_4^{\mathsf T}
 -N\,N_4^{\mathsf T}N_4X
 +2t(N_4XN_4^{\mathsf T}+N_4^{\mathsf T}XN_4).
\end{equation}
When \(t\) is the parameter associated with \(q\) in
\eqref{nx:parameter}, this is the operator \(D(c(q)SI-\K_{N_4,q})\)
of \eqref{nx:deficit}.
The two scalar blocks used in the proof of Theorem~\ref{nx:theorem}
come from the matrix units \(E_{13},E_{14}\). Indeed,
\[
 \mathcal L_t(E_{13})=(1+t)^2SE_{13},\qquad
 \mathcal L_t(E_{14})=(1+t)^2SE_{14}.
\]
Since \(\mathcal L_t\) is self-adjoint, the orthogonal complement of
these two vectors is invariant. Let \(H_4(a,b,c,d,t)\) be its
\(14\times14\) matrix in the remaining matrix units, ordered by
rows, and put
\[
 P_4(a,b,c,d,t)=\det H_4(a,b,c,d,t)
 \in\mathbb Z[a,b,c,d,t].
\]

\begin{lemma}[Positivity of the reduced determinant]
\label{nx:arithmetic}
For \(a,b,c,d\ge0\) with \(b>0\) and \(a+d>0\),
\begin{equation}
\label{nx:det-positive}
 P_4(a,b,c,d,t)>0\qquad(t>-1/2).
\end{equation}
\end{lemma}

\begin{proof}
For the case \(q<-1\) in Theorem~\ref{nx:theorem} it suffices
to consider \(1-\sqrt2<t<0\). The same computation gives positivity
on the larger interval in \eqref{nx:det-positive}. Split the
range \(t>-1/2\) into three intervals and introduce \(u\ge0\) by
\[
 t=-\frac{u}{2+2u}\quad(-1/2<t\le0),\qquad
 t=\frac{u}{1+u}\quad(0\le t<1),\qquad
 t=1+u\quad(t\ge1).
\]
After clearing denominators, all coefficients of \(P_4\) in the variables
\(a,b,c,d,u\) are nonnegative in each interval. In particular, the
coefficients of \(a^{14}b^{14}\) and \(b^{14}d^{14}\) with exponent
zero in \(u\) are strictly positive in all three intervals.
Appendix~\ref{nx:four-certificate} gives the coefficient transformations,
the resulting integers, and their exact verification from the entries
of \eqref{nx:canonical}. If \(a>0\), the first monomial is positive.
If \(d>0\), the second is positive. At least one of these alternatives
holds. Dividing by the positive denominator factor gives
\eqref{nx:det-positive}.
\end{proof}

\begin{corollary}[The sharp lower endpoint at nilpotent rank two]
\label{nx:negative-endpoint}
If one of \(A,B\) is nilpotent of rank two and the other is nonzero,
then
\[
 f(A,B;0)>\gamma\|A\|_{\F}^2\|B\|_{\F}^2,
 \qquad \gamma=\frac{1-\sqrt2}{2}.
\]
In each dimension \(n\ge3\), the infimum of the normalised left-hand
side on this class is \(\gamma\).
\end{corollary}

\begin{proof}
Write \(\rho=\sqrt2-1\), so that \(\gamma=-\rho/2\). As \(q\to-\infty\),
the parameter \(t\) tends to \(-\rho\). At this endpoint
\(D=0\), \(N=-4\rho\) and \((1+t)^2=2\rho^2\), so expansion of
\eqref{nx:polynomial-operator} gives, for every \(X\in M_4(\C)\),
\[
 \langle X,\mathcal L_{-\rho}X\rangle
 =4\rho\bigl(f(X,N_4;0)-\gamma S\|X\|_{\F}^2\bigr),
 \qquad S=\|N_4\|_{\F}^2 .
\]
For \(A=N_4\) and \(U=S\), the right-hand side of
\eqref{nx:deficit} and the operator \eqref{nx:polynomial-operator}
are polynomials in \(t\) that agree on an interval. Thus the same
decomposition holds at \(t=-\rho\). Here \((1+t)^2=2\rho^2>0\), and
the inertia argument of Lemma~\ref{nx:inertia} gives at most one
negative eigenvalue. Since \(-\rho>-1/2\),
Lemma~\ref{nx:arithmetic} gives \(P_4(a,b,c,d,-\rho)>0\), and the
two scalar blocks are positive. Hence the full determinant is positive,
which excludes both a negative eigenvalue and a zero eigenvalue.

Now let \(A\) be nilpotent of rank two. Using the normal form and
adjoining common zeros if necessary, write \(A=N_4\oplus0\) and
\(B=\left(\begin{smallmatrix}X&Y\\ Z&W\end{smallmatrix}\right)\).
The product formula \eqref{eq:exp} gives
\[
 f(B,A;0)=f(X,N_4;0)+\|N_4Y\|_{\F}^2.
\]
The bound for \(X\) is strict if \(X\ne0\). Each of the three
remaining blocks contributes \(-\gamma S\) times its squared norm to
\(f(B,A;0)-\gamma S\|B\|_{\F}^2\), in addition to the nonnegative
term displayed above. Hence the lower bound is strict for \(B\ne0\).
The adjoint symmetry \eqref{eq:adjoint} transfers it to a nilpotent
matrix in the first argument as well.

To compute the infimum, put \(b=1+\sqrt2\),
\(B=E_{11}+bE_{22}\), and
\(A_\varepsilon=E_{12}+\varepsilon E_{23}\) for \(\varepsilon\ge0\).
The products are \(BA_\varepsilon=E_{12}+b\varepsilon E_{23}\)
and \(A_\varepsilon B=bE_{12}\), so
\[
 \frac{f(A_\varepsilon,B;0)}
      {\|A_\varepsilon\|_{\F}^2\|B\|_{\F}^2}
 =\frac{1-b+b^2\varepsilon^2}{(1+b^2)(1+\varepsilon^2)}
 =\gamma+\frac{3\sqrt2}{4}\frac{\varepsilon^2}{1+\varepsilon^2}.
\]
The value \(\gamma\) is attained at \(\varepsilon=0\), when the first
matrix has rank one. For \(\varepsilon>0\) it has rank two, and the
quotient tends to \(\gamma\) as \(\varepsilon\downarrow0\).
Extending both matrices by zero gives the same quotient in every
dimension \(n\ge3\).
\end{proof}

Strict positivity distinguishes the nilpotent case from the full
rank-two problem for \(q<-1\). Indeed \(t\ne0\), so
the diagonal matrix \(\operatorname{diag}(1,-t)\) has rank two and
attains equality with \(E_{21}\) as its second argument, by direct
substitution in \eqref{eq:exp}. Extending both matrices by zero produces a
singular deficit in every dimension. Thus any determinant test for
arbitrary rank-two matrices must allow zeros.

\subsection{An independent proof for the graded case}
\label{sx:gr:section}

The entry \(c\) in \eqref{nx:canonical} joins the ends of the chain
\(e_3\mapsto e_2\mapsto e_1\). When this entry vanishes, one can
place \(e_2,e_4\) in a common middle space so that \(A\) maps each
space only into the preceding one. This gives a proof by estimates on
five orthogonal subspaces. Since \(N_4^2=abE_{13}\), the trace
\(\operatorname{tr}(N_4^*N_4^2)=abc\) detects exactly this condition
when \(A^2\ne0\).

\begin{proposition}
\label{sx:gr:theorem}
Let \(A\in M_n(\mathbb C)\) be nilpotent of rank two and suppose that
\(\operatorname{tr}(A^*A^2)=0\). Then, for every \(q\in\mathbb R\)
and every \(B\ne0\),
\[
 f(A,B;q)<c(q)\|A\|_{\F}^2\|B\|_{\F}^2.
\]
\end{proposition}

\begin{proof}
For \(A^2=0\), Theorem~\ref{thm:square-fixed} gives the strict
inequality because \(\|A\|_{\mathrm{op}}^2<\|A\|_{\F}^2\) at rank two. Suppose
\(A^2\ne0\). The vanishing of the trace is invariant under unitary
similarity and multiplication of \(A\) by a phase. The formula above
therefore gives \(c=0\) in \eqref{nx:canonical}. Grouping the basis as
\(\mathbb Ce_1\oplus\operatorname{span}\{e_2,e_4\}\oplus\mathbb Ce_3\),
and using Proposition~\ref{sx:lr:support} for the zero block,
reduces the proof to
\begin{equation}
 A=\begin{pmatrix}0&v^*&0\\0&0&w\\0&0&0\end{pmatrix}
 \quad\text{on }\mathbb C\oplus\mathbb C^m\oplus\mathbb C,
 \qquad v,w\ne0.
 \label{sx:gr:A}
\end{equation}
Here \(m=2\), or \(m=1\) after the unused direction \(e_4\) is
removed when \(d=0\).
Put \(r_v=\|v\|^2\), \(r_w=\|w\|^2\), \(S=r_v+r_w\),
\(C=c(q)\), and \(q_+=\max\{q,0\}\). We use
\begin{equation}
 C\ge\max\{1,q,1+q\},\qquad C-q>0,\qquad
 (C-1)(C-q)=\frac{(1+q)^2}{4}.
 \label{sx:gr:C}
\end{equation}
For \(q\ge0\), one also has \(C>\max\{1,q\}\).

In the diagonal sector we shall apply Theorem~\ref{thm:square-fixed}
to its two adjacent rank-one pieces, using
\begin{equation}
 f(N,X;q)\le C\|N\|_{\F}^2\|X\|_{\F}^2
 \quad\text{if }\operatorname{rank}N=1,\ N^2=0.
 \label{sx:gr:rank-one}
\end{equation}

Number the block spaces in \eqref{sx:gr:A} by \(0,1,2\), and let
\(\mathcal E_k=\{B:B_{ij}=0\text{ if }j-i\ne k\}\),
\(-2\le k\le2\). These spaces are orthogonal and invariant under
\(\mathscr K_{A,q}\), since the matrices \(AA^*,A^*A\) are block diagonal,
and each cross term in \eqref{eq:K} shifts both block indices
simultaneously. We prove the strict bound on each sector.

\smallskip
\noindent\emph{The diagonal sector.}
For \(B=\operatorname{diag}(x,Z,y)\), direct multiplication gives
\begin{align*}
 f(A,B;q)
 &=r_v|x|^2+q\|v^*Z\|^2
   -(1+q)\operatorname{Re}(\overline{x}\,v^*Zv)\\
 &\quad+\|Zw\|^2+qr_w|y|^2
   -(1+q)\operatorname{Re}(\overline{y}\,w^*Zw).
\end{align*}
The two lines are the functionals of the rank-one square-zero maps
\(\left(\begin{smallmatrix}0&v^*\\0&0\end{smallmatrix}\right)\)
and \(\left(\begin{smallmatrix}0&w\\0&0\end{smallmatrix}\right)\),
applied to \(\operatorname{diag}(x,Z)\) and
\(\operatorname{diag}(Z,y)\), respectively. Thus
\[
 f(A,B;q)\le CS\|B\|_{\F}^2-C(r_w|x|^2+r_v|y|^2).
\]
If \(x\ne0\) or \(y\ne0\), the term subtracted on the right is
positive. If \(x=y=0\),
\(f(A,B;q)\le(r_w+q_+r_v)\|Z\|_{\F}^2<CS\|Z\|_{\F}^2\) for \(Z\ne0\),
because \(CS-(r_w+q_+r_v)=(C-1)r_w+(C-q_+)r_v>0\) by
\eqref{sx:gr:C}.

\smallskip
\noindent\emph{The upper adjacent sector.}
Write \(B_{01}=x^*\) and \(B_{12}=y\), with \(x,y\in\mathbb C^m\).
All other blocks vanish.
The products \(BA,AB\) have only a \((0,2)\) block, equal to
\(\alpha=x^*w\) and \(\beta=v^*y\), respectively. Consequently,
\begin{align*}
 f(A,B;q)
 &=|\alpha|^2+q|\beta|^2
       -(1+q)\operatorname{Re}(\overline\alpha\beta)\\
 &\le C(|\alpha|^2+|\beta|^2)
 \le C\max\{r_v,r_w\}(\|x\|^2+\|y\|^2)<CS\|B\|_{\F}^2
\end{align*}
for \(B\ne0\).

\smallskip
\noindent\emph{The lower adjacent sector.}
Write \(B_{10}=x\), \(B_{21}=y^*\), with \(x,y\in\mathbb C^m\).
The products are block diagonal, and their only common block position
is \((1,1)\). Thus
\begin{align*}
 f(A,B;q)
 &=r_v\|x\|^2+|y^*w|^2+q|v^*x|^2+qr_w\|y\|^2\\
 &\quad-(1+q)\operatorname{Re}\bigl((x^*w)(y^*v)\bigr).
\end{align*}
Writing \(X=\|x\|\), \(Y=\|y\|\), we obtain
\[
 f(A,B;q)\le(X,Y)H_q\binom XY,\qquad
 H_q=\begin{pmatrix}
 r_v(1+q_+)&|1+q|\sqrt{r_v r_w}/2\\
 |1+q|\sqrt{r_v r_w}/2&(1+q)r_w
 \end{pmatrix}.
\]
For \(q\ge0\), \(H_q>0\), since
\(\det H_q=3(1+q)^2r_v r_w/4>0\). Hence
\(\lambda_{\max}(H_q)<\operatorname{tr}H_q=(1+q)S\le CS\).
For \(q<0\), both diagonal entries of \(CSI-H_q\) are positive and
\[
 \det(CSI-H_q)
 =C(C-1)r_v^2+C(C-1-q)r_w^2+(C^2-C+1)r_v r_w>0.
\]
Thus \(H_q<CSI\) in this case as well.

\smallskip
\noindent\emph{The two extreme sectors.}
For \(B\in\mathcal E_2\), both products vanish. For
\(B\in\mathcal E_{-2}\), put \(z=B_{20}\). The products are
orthogonal and \(f(A,B;q)=(r_v+qr_w)|z|^2<CS|z|^2\) if \(z\ne0\),
because \(CS-r_v-qr_w=(C-1)r_v+(C-q)r_w>0\).
The deficit is the orthogonal sum of the five restrictions, each
positive definite, which proves the claim.
\end{proof}

\section{The remaining negative-parameter problem}
\label{sec:open}

It remains to prove \eqref{eq:conj} for arbitrary \(A,B\in M_n(\C)\),
\(n\ge2\), when \(q<-1\). By
Proposition~\ref{pr:symmetry}, division by \(q<0\) turns it into a
lower bound at \(p=1/q\),
\begin{equation}\label{eq:open-reciprocal}
 f(B,A;p)\ge c_-(p)\Pi,\qquad -1<p<0,\qquad
 \Pi=\|A\|_{\F}^2\|B\|_{\F}^2.
\end{equation}
For \(p\le-1\) the same lower bound already follows by applying
Theorem~\ref{thm:projection} at \(1/p\). At the endpoint \(p=0\) it
would follow by continuity from \eqref{eq:open-reciprocal}.
Proposition~\ref{qz:lower-endpoint} gives its equivalent formulation
in terms of the lower deficit for the relaxation-rate functional.

We first use stable rank and singular coordinates to restrict a possible
counterexample, then derive an exact test and compare it with the plane
projection from Part~\ref{part:projection}. The rank-two reduction locates
a family attaining equality. The final subsection examines the bound
near that family and near rank-one matrices with nonzero trace.

\subsection{Restrictions on a possible counterexample}

Fix \(q<-1\). By Corollary~\ref{cor:stable-rank-global}, any pair
violating \eqref{eq:conj} must satisfy
\[
 x:=\max\{\sr(A),\sr(B)\}<c(1/q)<c(0).
\]
For either \(X=A\) or \(X=B\), let \(s_1\ge\dots\ge s_n\) be its
singular values. Since \(\sr(X)=1+\sum_{j\ge2}s_j^2/s_1^2\), we
must have
\begin{equation}\label{eq:open-singular-tail}
 \frac{\sum_{j\ge2}s_j^2}{s_1^2}
 <c(1/q)-1<\frac{\sqrt2-1}{2}.
\end{equation}
Thus the leading singular term carries strictly more than
\(1/c(0)=2(\sqrt2-1)\) of the squared Frobenius norm of each matrix.
At \(q=-2\) the stronger parameter-dependent threshold is
\(c(-1/2)=(1+\sqrt{10})/4\), so the other singular values together
carry less than \((\sqrt{10}-3)/4\) times the leading squared
singular value. At rank one the bound holds for every second argument
(Corollary~\ref{sx:lr:rank-one-support}). For \(q<-1\), a nonzero
rank-one first argument admits an equality partner precisely when its
square vanishes, by compression to a plane and
Theorem~\ref{thm:two-dimensional}. We quantify the strict inequality
away from this family in Proposition~\ref{prop:near-rank-one}.

The relative product norms further restrict the pair. By
\eqref{eq:balance}, we have \(f(A,B;q)\le0\) if
\(\|BA\|_{\F}\le\|AB\|_{\F}\), since \(1+q<0<1-q\).
Set \(u=\|[B,A]\|_{\F}/\sqrt\Pi\). From
\(BA-qAB=q[B,A]+(1-q)BA\) and
\(\|BA\|_{\F}\le\sqrt{\Pi/x}\), Cauchy--Schwarz gives
\[
 \frac{f(A,B;q)}{\Pi}\le q u^2+\frac{1-q}{\sqrt x}\,u.
\]
Consequently a violation would require both \(\|BA\|_{\F}>\|AB\|_{\F}\)
and
\begin{equation}\label{eq:open-commutator-window}
 \left(u-\frac{1-q}{2|q|\sqrt x}\right)^2
    <\frac{g(q)/x-c(q)}{|q|}.
\end{equation}
In particular \(u<1\), since the quadratic upper bound is decreasing
for \(u\ge1\) and its value at \(1\) is at most \(1<c(q)\).
At the stable-rank threshold \(x=c(1/q)\), the right-hand side of
\eqref{eq:open-commutator-window} vanishes.

\subsection{Singular coordinates and stationary pairs}
\label{sc:section}

Proposition~\ref{sc:averaged-allq} gives a positive semidefinite
deficit for the adjoint average even when \(q<-1\). In singular
coordinates the difference between this deficit and the one for
\(f\) is diagonal. This yields an additional restriction on a
possible violating pair.

Fix \(B\in M_n(\mathbb C)\) and two orthonormal systems
\((u_i)_{i=1}^m,(v_i)_{i=1}^m\), where \(1\le m\le n\). For
\(z=(z_1,\ldots,z_m)\in\mathbb C^m\), set
\(A_z=\sum_i z_i u_i v_i^*\), so \(\|A_z\|_{\F}^2=z^*z\).
The compressions of \(B\) to the two systems have entries
\(U_{ij}=u_i^*Bu_j\) and \(V_{ij}=v_i^*Bv_j\). Define the
Hermitian matrix \(C_B\in M_m(\mathbb C)\) by
\[
 (C_B)_{ij}
 =\tfrac12\bigl(\overline{U_{ji}}V_{ji}
                       +U_{ij}\overline{V_{ij}}\bigr).
\]
For fixed \(q\), write
\[
 a_i=\|Bu_i\|^2+q\|B^*v_i\|^2,\qquad
 b_i=\|Bv_i\|^2+q\|B^*u_i\|^2 .
\]
Form the diagonal matrix \(E_q\) and the Hermitian matrix \(D_q\)
by
\begin{align}
 E_q&=\operatorname{diag}(a_i-b_i)_{i=1}^m ,
 \label{sc:epsilon}\\
 D_q&=c(q)\|B\|_{\F}^2 I_m
      -\tfrac12\operatorname{diag}(a_i+b_i)_{i=1}^m+(1+q)C_B .
 \label{sc:D}
\end{align}

\begin{proposition}\label{sc:translation}
For every real \(q\),
\begin{align}
 c(q)\|A_z\|_{\F}^2\|B\|_{\F}^2-r_q(A_z,B)
 &=z^*D_qz,\qquad D_q\succeq0 ,
 \label{sc:r-form}\\
 c(q)\|A_z\|_{\F}^2\|B\|_{\F}^2-f(A_z,B;q)
 &=z^*(D_q-E_q/2)z .
 \label{sc:f-form}
\end{align}
Replacing \(A_z\) in the second line by \(A_z^*\) gives
\(z^*(D_q+E_q/2)z\). Hence \eqref{eq:conj} in a given dimension
and at a given parameter is equivalent to
\begin{equation}
 D_q-E_q/2\succeq0,\qquad D_q+E_q/2\succeq0
 \label{sc:equivalent}
\end{equation}
for all choices of \(B,m,(u_i),(v_i)\) in that dimension.
For \(q\ge-1\) both inequalities hold unconditionally.
\end{proposition}

\begin{proof}
Orthogonality gives
\(\|BA_z\|_{\F}^2=\sum_i|z_i|^2\|Bu_i\|^2\) and
\(\|A_zB\|_{\F}^2=\sum_i|z_i|^2\|B^*v_i\|^2\).
The mixed product is
\[
 \langle BA_z,A_zB\rangle
 =\sum_{i,j}\overline z_i z_j\overline{U_{ji}}V_{ji},
 \qquad
 \operatorname{Re}\langle BA_z,A_zB\rangle=z^*C_Bz .
\]
For \(A_z^*\), the norm terms exchange \(u_i,v_i\) whereas the real
mixed product is unchanged by cyclicity of the trace. Substitution
in \eqref{eq:exp} gives both formulas. Bound~\eqref{sc:averaged-sharp}
for every complex \(z\) proves \(D_q\succeq0\).
Every \(A\) admits a singular value decomposition of the form \(A_z\).
This gives the claimed equivalence, and Theorem~\ref{thm:projection}
gives \eqref{sc:equivalent} when \(q\ge-1\).
\end{proof}

If \(a_i\le b_i\) for every \(i\), then \(E_q\preceq0\) and the
upper bound follows from \eqref{sc:f-form} on the whole space of
linear combinations \(A_z\). More precisely, if a pair \((A_z,B)\)
violates the bound, its singular coefficients must satisfy
\[
 \sum_i (a_i-b_i)|z_i|^2 > 2 z^*D_qz \ge0 .
\]
In particular, at least one index with \(z_i\ne0\) must have
\(a_i>b_i\).

\paragraph{Necessary equations at a maximiser.}

A violation at a fixed \(q<-1\) and a fixed dimension \(n\)
would yield a maximising pair of value greater than \(c(q)\), by
compactness of the two Frobenius unit spheres. Such a pair must
satisfy the preceding imbalance condition and the following two
eigenvalue equations simultaneously.

\begin{proposition}[Stationarity]\label{sc:stationarity}
Every critical point of \(f(A,B;q)\) on the product
\(\|A\|_{\F}=\|B\|_{\F}=1\) satisfies, for \(\lambda=f(A,B;q)\),
\begin{align}
 B^*BA+q A BB^*-\tfrac{1+q}{2}(B^*AB+BAB^*)&=\lambda A ,
 \label{sc:stationarity-A}\\
 \K_{A,q}(B)&=\lambda B .
 \label{sc:stationarity-B}
\end{align}
At a global maximiser, \(\lambda\) is the largest eigenvalue of both
self-adjoint operators obtained by fixing one argument.
\end{proposition}

\begin{proof}
With \(B\) fixed, the quadratic form in \(A\) has the self-adjoint
operator given by the left side of \eqref{sc:stationarity-A}, as one
sees by expanding \eqref{eq:exp}. Its real differential at \(A\) in
direction \(H\) is twice the real part of the inner product of \(H\) with that
left side. With \(A\) fixed, the analogous operator is \(\K_{A,q}\)
of \eqref{eq:K}. The Lagrange multiplier equations on the two
unit spheres regarded as real manifolds therefore give the displayed equations, initially with
separate real multipliers. Taking inner products with \(A\) and \(B\)
shows that both multipliers equal \(f(A,B;q)\). Finally, a global
maximiser attains the maximal Rayleigh quotient in each argument
separately.
\end{proof}

\subsection{An exact test in the leading singular direction}

Lemma~\ref{lem:projection-test} gives a sufficient condition by
testing \(AB+tBA\) against a matrix \(H\). If we retain the individual
singular-value weights in the deficit, the search for \(H\) becomes
necessary and sufficient. This criterion can be used at \(q<-1\),
where the projection chosen in Theorem~\ref{thm:projection} can fail.

Fix a real \(q\) and a nonzero matrix \(A\). Choose a singular value
decomposition \(A=\sum_i s_i u_i v_i^*\), completed to orthonormal
bases with singular values in decreasing order. For a real number
\(U\ge S_2(A)\), put \(\delta=2s_1^2-U\) and \(k=1+t\), with
\(t\) from \eqref{nx:parameter}. The matrix units
\(e_{ij}=v_i u_j^*\) form an orthonormal eigenbasis of
\(UI-\mathcal T\), with weights \(d_{ij}=U-s_i^2-s_j^2\).
Only \(d_{11}=-\delta\) can be negative. For a matrix \(H\), put
\[
 c_{ij}(H)=v_i^*(A^*H+tHA^*)u_j .
\]

\begin{theorem}[Exact dual criterion]\label{thm:dual-test}
If \(\delta\le0\), the estimate
\(f(A,B;q)\le c(q)U\|B\|_{\F}^2\) holds for every \(B\).
If \(\delta>0\), it holds for every \(B\) if and only if there is a
nonzero \(H\in M_n(\C)\) such that \(c_{ij}(H)=0\) whenever
\(d_{ij}=0\), and
\begin{equation}
 |c_{11}(H)|^2-
 \delta\!\sum_{d_{ij}>0}\frac{|c_{ij}(H)|^2}{d_{ij}}
 \ \ge\ \frac{k^2\delta}{2}\|H\|_{\F}^2 .
 \label{eq:dual-test}
\end{equation}
\end{theorem}

\begin{proof}
If \(\delta\le0\), both terms of \eqref{nx:deficit} are positive
semidefinite. Suppose \(\delta>0\), write \(e=e_{11}\), \(\mathcal E=e^\perp\), and let
\(D_\perp=(UI-\mathcal T)|_{\mathcal E}\succeq0\).
Put \(\mathcal J_A=L_A+tR_A\), so \(\mathcal J_A(X)=AX+tXA\).
For a partner orthogonal to \(e\), both terms in \eqref{nx:deficit}
are nonnegative. Every other partner is a scalar multiple of \(e+Y\)
with \(Y\in\mathcal E\). By homogeneity, the desired bound is
therefore equivalent to
\begin{equation}
 m:=\min_{Y\in\mathcal E}
       \bigl(2\|\mathcal J_A(e+Y)\|_{\F}^2+k^2\|D_\perp^{1/2}Y\|_{\F}^2\bigr)
       \ \ge\ k^2\delta .
 \label{eq:dual-primal}
\end{equation}
This minimum is the squared distance of \((\sqrt2 \mathcal J_A e,0)\) to the
subspace \(\{(\sqrt2 \mathcal J_A Y,kD_\perp^{1/2}Y):Y\in\mathcal E\}\) of
\(M_n(\C)\oplus\mathcal E\). It equals the squared norm of the
orthogonal projection onto that subspace's orthogonal complement.

Write an element of the complement as \((H/\sqrt2,G/k)\), with
\(G\in\mathcal E\). Its orthogonality condition is
\[
 D_\perp^{1/2}G=-P_{\mathcal E}\mathcal J_A^*H ,
\]
where \(P_{\mathcal E}\) denotes orthogonal projection onto
\(\mathcal E\). In coordinates this is
\(\sqrt{d_{ij}}\,v_i^*G u_j=-c_{ij}(H)\) for \((i,j)\ne(1,1)\).
It has a solution exactly when \(c_{ij}(H)=0\) at the zero weights.
The solution of smallest norm has squared norm
\(\sum_{d_{ij}>0}|c_{ij}(H)|^2/d_{ij}\).

For any vector, the squared norm of its projection onto a subspace
equals the maximum of its squared inner product with unit vectors in
that subspace (with value zero for the zero subspace). In the present
case the squared inner product before normalisation is
\(|\langle H,\mathcal J_A e\rangle|^2=|c_{11}(H)|^2\), independent of \(G\).
For each admissible \(H\ne0\), choosing the least-norm \(G\) gives
the quotient
\[
 \frac{|c_{11}(H)|^2}{\|H\|_{\F}^2/2+
                    k^{-2}\sum_{d_{ij}>0}|c_{ij}(H)|^2/d_{ij}} .
\]
Vectors with \(H=0\) give zero. Since the target \(k^2\delta\) in
\eqref{eq:dual-primal} is positive, \(m\) reaches it precisely when
the quotient for some nonzero admissible \(H\) is at least
\(k^2\delta\). Clearing the denominator gives \eqref{eq:dual-test}.
\end{proof}

Taking \(U=\|A\|_{\F}^2\) tests the Frobenius bound. At rank at
least three this choice gives \(U>s_1^2+s_2^2\), so all weights
outside \((1,1)\) are positive. Taking \(U=S_2(A)\) instead tests
the Ky Fan bound for the first argument. When \(\delta>0\) in this
case, the weights vanish at \((1,j),(j,1)\) for every \(j\ge2\)
with \(s_j=s_2\), and only at these positions.

On the subspace \(\mathcal H\) of admissible test matrices, let
\(Q\) be the positive definite operator representing the denominator
of the quotient. Its numerator is \(|\langle H,P_{\mathcal H}\mathcal J_A e\rangle|^2\),
where \(P_{\mathcal H}\) is orthogonal projection onto \(\mathcal H\).
Thus the minimum \(m\) in \eqref{eq:dual-primal} is also the largest
generalised eigenvalue of these two forms. When \(m>0\), an optimal
test matrix is obtained by solving \(QH=P_{\mathcal H}\mathcal J_A e\).
If one imposes \(c_{1j}=c_{j1}=0\) for \(j>1\) and uses
\(d_{ij}\ge\delta\) for \(i,j>1\), the sufficient condition in
Lemma~\ref{lem:projection-test} follows with \(R=U-s_1^2\).
For the Frobenius bound, the two exact reductions minimise the
same deficit. Here one fixes only the coefficient along \(v_1u_1^*\),
while Theorem~\ref{sx:lr:reduction} fixes the full compression to
\(\Ran A\).

\paragraph{An optimal test at rank one.}
At rank one the dual quotient can be maximised explicitly. Its value
also illustrates why a strict inequality in \eqref{eq:dual-primal}
can coexist with an equality partner. Fix \(q<-1\), write \(A=suv^*\)
with unit \(u,v\) and \(s>0\), and take \(U=s^2\). Then \(\delta=s^2\), and all weights outside the
first row and column equal \(s^2\). The corresponding coefficients
\(c_{ij}(H)\) vanish for every \(H\), because
\(\mathcal J_A(e_{ij})=0\) for \(i,j>1\).
The zero-weight constraints, using \(t\ne0\), reduce to
\(u^*H=\alpha u^*\) and \(Hv=\beta v\) for some scalars
\(\alpha,\beta\). In these variables \(c_{11}(H)=s(\alpha+t\beta)\).

If \(u^*v\ne0\), evaluating \(u^*Hv\) gives \(\alpha=\beta\).
For fixed \(\alpha\), the admissible matrix of least Frobenius norm
is \(\alpha H_0\), where
\begin{equation}\label{eq:rank-one-test}
 H_0=uu^*+(I-uu^*)vv^*,\qquad
 m=\frac{2s^2(1+t)^2}{2-|u^*v|^2}.
\end{equation}
Indeed, every other admissible matrix with the same \(\alpha\) differs
from \(\alpha H_0\) by a matrix \(K=(I-uu^*)K(I-vv^*)\), orthogonal
to both summands of \(H_0\). Thus \(\|H_0\|_{\F}^2=2-|u^*v|^2\),
and the quotient in the proof gives \eqref{eq:rank-one-test}.
If \(u\perp v\), then \(uu^*+tvv^*\) is admissible and proportional
to \(\mathcal J_A e\), so it maximises the quotient and gives
\(m=2s^2(1+t^2)\). Both formulas give \(m>k^2\delta\). This
controls every partner with a nonzero coefficient along \(vu^*\).
When \(u\perp v\), the partner \(B=uu^*-tvv^*\) lies in the
zero-weight subspace of \(e_{11}^{\perp}\) and satisfies
\(\mathcal J_A B=0\). It therefore attains equality even though the
minimum in \eqref{eq:dual-primal} exceeds its threshold.

\subsection{Where the plane projection fails}
\label{sec:projection-failure}

For \(q<-1\) the parameter \(t\) lies in \((1-\sqrt2,0)\). Let \(A\)
have simple leading singular value \(s\) with unit singular vectors
\(u,v\) satisfying \(0<|\langle u,v\rangle|<1\). Suppose
\(\delta=2s^2-\|A\|_{\F}^2>0\), and put \(C=A-suv^*\) and
\(k=1+t\). For the original Frobenius bound take
\(R=\|C\|_{\F}^2\) in Lemma~\ref{lem:projection-test}. If \(P\)
projects orthogonally onto \(V=\operatorname{span}\{u,v\}\), then
\(H=P\) meets that lemma's conditions precisely when
\[
 \|C^*P+tPC^*\|_{\F}^2\le k^2\|C\|_{\F}^2 .
\]
Write \(C_{ij}\) for the blocks of \(C^*\) in \(V\oplus V^\perp\).
The blocks of the matrix on the left are
\(\left(\begin{smallmatrix}kC_{11}&tC_{12}\\C_{21}&0\end{smallmatrix}\right)\),
so the test reduces to
\begin{equation}\label{open:projection-imbalance}
 (1-k^2)\|C_{21}\|_{\F}^2\le
 (1+2t)\|C_{12}\|_{\F}^2+k^2\|C_{22}\|_{\F}^2 .
\end{equation}
All three coefficients are positive. When \(C_{21}=0\) the test
always succeeds, whereas a nonzero \(C_{21}\) must be offset by one
of the two blocks on the right.

In \(\C^3\), choose \(u=e_1\), \(v=(e_1+e_2)/\sqrt2\), and
\(A=suv^*+d e_2e_3^*\) with \(s>d>0\). The two summands have
orthogonal left and right singular vectors, so the singular values
are \(s,d,0\). Here \(V=\operatorname{span}\{e_1,e_2\}\) and
\(C^*=d e_3e_2^*\) is supported in the \((2,1)\) block. Thus
\eqref{open:projection-imbalance} fails for every \(q<-1\), however
small \(d/s\) may be. Proposition~\ref{prop:near-rank-one} proves
strict inequality on this family for sufficiently small \(d/s\)
at each fixed \(q<-1\).

For a numerical comparison, consider \(10\,000\) matrices in
\(M_4(\C)\) with lower two rows zero. For each matrix draw the real
and then the imaginary upper \(2\times4\) array from independent
standard normal variables and normalise the Frobenius norm to one.
With NumPy's PCG64 generator and seed \(20261130\), the largest
sampled values of \(\lambda_{\max}(\K_{A,q})/c(q)\) were
\(0.988915\), \(0.987795\), and \(0.987067\) at \(q=-2,-4,-8\),
respectively. On the same sample, \eqref{open:projection-imbalance}
failed for \(507\), \(1470\), and \(2299\) matrices. These are
sample maxima and counts for this particular distribution.
CKOS report separate numerical tests in dimensions up to fifteen
\cite{CKOS2023}.

\subsection{Rank two in terms of a contraction and two singular values}
\label{sec:rank-two-contraction}

For a rank-two first argument \(A\), scale \(A\) to have Frobenius norm
one. In Remark~\ref{sx:lr:rank-two} its squared singular values
\(w,1-w\) and the compression \(T\) to its range give the parameters
\[
 W=\operatorname{diag}(w,1-w),\qquad
 \tfrac12\le w<1,\qquad TT^*\preceq W,\qquad M=W-TT^* .
\]
Equivalently, \(W^{-1/2}T\) is a contraction. Every admissible \(w,T\)
is realised by a matrix \(A\in M_4(\C)\), and the remaining bound
asks whether the \(4\times4\) Hermitian matrix
\eqref{sx:lr:matrix-four} is positive semidefinite throughout this
parameter set. Several subsets are already settled.

\begin{itemize}
\item The two-sided support has dimension \(2+\rank M\) by
\eqref{sx:lr:dimension-M}. For \(M=0\), the range of \(A\) equals
the range of \(A^*\), so \(A=T\oplus0\) and
Theorem~\ref{thm:two-dimensional} applies. If \(M\ne0\), the support
can have dimension three or four.

\item Since \(A\) maps onto its range, \(A^2=0\) is equivalent to
\(T=0\), and nilpotence at rank two is equivalent to \(T^2=0\).
Theorem~\ref{nx:theorem} gives strict inequality for every nonzero
partner in the nilpotent case. If \(T=\alpha I\) for some
\(\alpha\in\C\), the identity \(A^2=\alpha A\) also puts \(A\) in
the quadratic class.

\item For \(w>1/2\), the leading left singular vector is
\(u=(e_1,0)\) in \eqref{sx:lr:blocks} and the corresponding right
singular vector is \(v=A^*u/\sqrt w\). Hence
\(
 |\langle u,v\rangle|=|T_{11}|/\sqrt w .
\)
Theorem~\ref{thm:binormal} covers both endpoints of this ratio.
For all \(w\), the stable rank is \(1/w\), so the bound also holds
whenever \(w\le1/c(1/q)\).
\end{itemize}

Thus a rank-two counterexample would have to satisfy \(M\ne0\),
\(T^2\ne0\), \(T\) nonscalar, \(0<|T_{11}|<\sqrt w\), and
\(w>1/c(1/q)\). The equality cases at \(M=0\) place a further
constraint on any determinant proof. For \(t\) from
\eqref{nx:parameter}, the normalised Schur blocks
\[
 T_z=\frac{1}{\sqrt{1+t^2+|z|^2}}
       \begin{pmatrix}1&z\\0&-t\end{pmatrix},\qquad z\in\C,
\]
have eigenvalues \(\{\mu,-t\mu\}\) with \(\mu\ne0\), so
Theorem~\ref{thm:two-dimensional} gives equality. Conjugating by a
unitary diagonalising \(T_zT_z^*\) puts the matrix into the above
parametrisation, where the larger squared singular value tends to
one as \(|z|\to\infty\). The determinant therefore vanishes on a
family accumulating at rank one. As shown in
Remark~\ref{sx:lr:rank-two}, nonnegativity of the determinant
throughout the parameter set would imply positive semidefiniteness
also at every zero.

\subsection{Local bounds near rank-two equality blocks and rank-one matrices}
\label{sec:local-two}

We examine two ways of approaching a square-zero matrix of rank one.
The finite blocks \(T_z\) lie on the rank-two face \(M=0\) and attain
equality. Rank-one matrices with nonzero trace give strict inequality.
In both cases the neighbourhoods below are taken in the whole matrix
space, so a perturbation may increase the rank.

\begin{proposition}[Local bound near a rank-two equality block]
\label{thm:local-two}
Fix \(q<-1\), \(n\ge2\) and an invertible \(T_0\in M_2(\C)\)
admitting a nonzero equality partner. There is a neighbourhood
\(\mathcal N\) of \(T_0\oplus0\) in \(M_n(\C)\) such that
\[
 f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2
 \qquad(A\in\mathcal N,\ B\in M_n(\C)).
\]
Within this neighbourhood equality with a nonzero \(B\) is possible
precisely for simultaneous unitary conjugates of \(A=T\oplus H\),
\(B=X\oplus0\), where \(T,X\in M_2(\C)\) attain the two-dimensional
CKOS bound and \(\|H\|_{\op}<s_2(T)\).
For such a pair the Frobenius bound is attained exactly when \(H=0\).
\end{proposition}

\begin{proof}
The assertion for \(n=2\) follows from Theorem~\ref{thm:two-dimensional}.
For \(n>2\), we choose block coordinates adapted to the two nonzero
eigenvalues and minimise over the complementary blocks of \(B\).
We then study the smallest eigenvalue of the resulting Schur complement
to second order in the off-diagonal block of \(A\).

The same theorem and Schur triangularisation allow us,
after a common unitary conjugation and scaling the first argument, to take
\[
 T_0=\begin{pmatrix}1&z\\0&-t\end{pmatrix},\qquad z\ge0 ,
 \qquad 1-\sqrt2<t<0 .
\]
The two eigenvalues of \(T_0\) are distinct and nonzero. For all
nearby \(A\), their spectral subspace remains two-dimensional and
converges to the original plane as \(A\to T_0\oplus0\). Indeed, it is
the range of the sum of the contour projections around those two
eigenvalues. Choosing orthonormal bases near the original ones puts
\(A\) in the form \(\left(\begin{smallmatrix}T&Z\\0&H\end{smallmatrix}\right)\)
with \((T,Z,H)\) near \((T_0,0,0)\).

Consider the deficit operator \(c(q)S_2(A)I-\K_{A,q}\). At the base
point its compression to partners whose upper-left block vanishes
is positive definite by \eqref{eq:support-remainder}, and it remains
so nearby. Its Schur complement on the upper-left block of the partner
is a \(4\times4\) Hermitian matrix, denoted by \(\mathscr D(T,Z,H)\).
It is real analytic in the real and imaginary entries of the blocks.
Indeed, \(S_2(A)\) is the trace of \(AA^*\) on the spectral subspace
for its two largest eigenvalues, which are separated from the remaining
ones near the base point. At \(Z=0\), the upper-left partner block
decouples and \(S_2(T\oplus H)=\|T\|_{\F}^2\), whence
\[
 \mathscr D(T,0,H)=c(q)\|T\|_{\F}^2 I-\K_{T,q}\succeq0 .
\]
At \(T=T_0\) its kernel is a line. In fact, row two of the square
factor in \eqref{eq:schur-gram} vanishes. After removing its row factors
\(\sqrt2,k,1\), the minor of the three remaining rows on the first
three columns is \((t-1)k^2\ell_z\), where
\(k=1+t\), \(y=z^2\), \(\ell=1+t^2\) and \(\ell_z=\ell+y\).
A generator of the kernel is
\[
 X_0=\begin{pmatrix}
 z(1-t^2+y)&-2ty\\
 -k^2\ell_z&-tz(t^2+y-1)
 \end{pmatrix}.
\]
Consequently the least eigenvalue \(\mu(T,Z,H)\) of \(\mathscr D\)
is simple and real analytic near the base point. Conjugation by
\(I_2\oplus(-I_{n-2})\) changes the sign of \(Z\) and fixes the
upper-left partner block, so \(\mu\) is even in \(Z\).

We compute its second derivative in these variables. Put
\(W_0=T_0T_0^*\), \(\lambda=c(q)\ell_z\), \(h=(1+q)/2\) and
\(V_0=hX_0T_0-qT_0X_0\). Thus \(\operatorname{vec}(V_0)\) is obtained
by applying the operator \(\mathsf V\) of \eqref{sx:lr:matrix-four},
with \(T=T_0\), to \(\operatorname{vec}(X_0)\). For any \(2\times(n-2)\) matrix \(Z\),
\begin{equation}
 \frac12\frac{d^2}{d\varepsilon^2}\mu(T_0,\varepsilon Z,0)
 \Big|_{\varepsilon=0}
 =\frac{\tr(ZZ^*N_0)}{\|X_0\|_{\F}^2},
 \label{eq:local-hessian}
\end{equation}
where
\begin{equation}
 N_0=c(q)\|X_0\|_{\F}^2I_2-X_0^*X_0
 -h^2X_0^*W_0(\lambda I_2-qW_0)^{-1}X_0
 -V_0(\lambda I_2-W_0)^{-1}V_0^* .
 \label{eq:local-two-matrix}
\end{equation}
To see this, set \(M=\varepsilon^2 ZZ^*\), \(W=W_0+M\) in
\eqref{sx:lr:Phi}, which applies since the perturbed matrix has
rank two at \(H=0\). The coefficient of \(\|X_0\|_{\F}^2\)
in the deficit is \(c(q)\tr W=\lambda+c(q)\tr M\), where
\(\lambda=c(q)\ell_z\) is its value at \(M=0\). Differentiating this
coefficient gives the term \(c(q)\|X_0\|_{\F}^2 I_2\) in \(N_0\).
Collecting the terms linear in \(M\) at \(X=X_0\) gives \(\tr(MN_0)\). In the column sum the weights at \(M=0\)
are \((\lambda-w_j)^{-1}\), the eigenvalues of
\((\lambda I_2-W_0)^{-1}\). All terms of \(\mathscr D\) are even
in \(\varepsilon\), so differentiation of its simple eigenvalue
gives \eqref{eq:local-hessian}.

To prove that the second derivative is positive in every nonzero
direction \(Z\), we establish \(N_0\succ0\). Put \(D=1+2t-t^2>0\),
\(\chi_q=\det(\lambda I_2-qW_0)\), \(\chi_1=\det(\lambda I_2-W_0)\).
Both determinants are positive by \eqref{sx:lr:eta}.
The determinant of \(N_0\) has the factorisation
\begin{align}
 D^6 \chi_q\chi_1\det N_0
 &=
4t^4k^4(k^2+y)^4
    \bigl[a(y^4+\ell^4)+b y(y^2+\ell^2)+d y^2\bigr]
,\label{eq:local-det-factor}\\
 a&=
(t^2 k^2+2)(2t^4+k^2)
.\notag
\end{align}
To see the signs of \(b\) and \(d\), put \(\xi=-t-1/t-5/2\).
Since \(-1/2<t<0\), we have \(\xi>0\), and
\begin{align*}
 b&=
\frac{(-t)^5}{8}
   (153+1950\xi+3876\xi^2+2520\xi^3+672\xi^4+64\xi^5)
,\\
 d&=
\frac{t^6}{16}
   (351+12108\xi+32948\xi^2+30048\xi^3+12560\xi^4+2496\xi^5+192\xi^6)
.
\end{align*}
These identities follow by writing each inverse as its adjugate divided
by its determinant, substituting \(Dc(q)=k^2\), \(Dh=2t\) and
\(Dq=t^2+2t-1\), and collecting the powers of \(y\).
Thus \(\det N_0>0\) for every \(z\ge0\). At \(z=0\), its first
diagonal entry is \(
2t^2 k^6\ell^2/[D(3t^2+2t+1)]
>0\).
Appendix~\ref{app:certificate} verifies the determinant identity and
this diagonal entry by exact polynomial arithmetic. Since the determinant
remains positive, the inertia of \(N_0\) is constant along \(z\ge0\).
The diagonal entry at zero therefore proves \(N_0\succ0\) for every
finite \(z\).

By \eqref{eq:local-hessian} and continuity, the Hessian of \(\mu\)
in the real and imaginary entries of \(Z\) stays positive definite
in a neighbourhood of \((T_0,0,0)\), with a positive lower bound.
Evenness gives zero first derivative at \(Z=0\) for each nearby
\(T,H\). Integrating the second derivative along the segment from
zero to \(Z\) gives
\[
 \mu(T,Z,H)\ge\mu(T,0,H)+a_0\|Z\|_{\F}^2
 \quad\text{for some }a_0>0 .
\]
The right side is positive if \(Z\ne0\). At \(Z=0\) every equality
partner is supported on the plane, since the complementary partner
block decouples and its deficit is positive definite. Conversely,
if \(T,X\) attain equality and \(\|H\|_{\op}<s_2(T)\), the two largest
singular values of \(T\oplus H\) are those of \(T\), so \(X\oplus0\)
attains the strengthened bound. Finally
\(\|T\oplus H\|_{\F}^2=S_2(T\oplus H)+\|H\|_{\F}^2\), proving the
last assertion.
\end{proof}

For fixed \(q,n\) this excludes additional Frobenius equality pairs
near each rank-two block \(T_z\oplus0\). The size of this neighbourhood may depend on \(z\). We now approach
rank one along matrices with nonzero trace. In that regime the
operator norm \(s_1(A)\) alone suffices for a strict bound,
strengthening the estimate with \(S_2(A)\).

\begin{proposition}[A quartic criterion near rank one]
\label{prop:near-rank-one}
Fix \(q<-1\). With \(t\) from \eqref{nx:parameter}, put
\(k=1+t\), \(\ell=1+t^2\) and
\[
 b_q=\frac{k^2t^2}{2(1-2t-t^2)\ell(1-t)^2}.
\]
In any dimension \(n\ge2\), let \(A\in M_n(\C)\) be nonzero
and let \(u,v\) be a leading singular pair. If
\[
 \frac{s_2(A)}{s_1(A)}<b_q|u^*v|^4,
\]
then \(f(A,B;q)<c(q)s_1(A)^2\|B\|_{\F}^2\) for every nonzero
\(B\in M_n(\C)\). In particular, when \(|u^*v|\ge\eta>0\), the single
threshold \(s_2(A)/s_1(A)<b_q\eta^4\) suffices.
\end{proposition}

\begin{proof}
Normalise \(s_1(A)=1\), put \(A_0=uv^*\) and let \(P\) be the
orthogonal projection onto a plane containing \(u,v\).
Write \(\alpha=|u^*v|\). After multiplication by a scalar of modulus
one and unitary similarity, the compression of \(A_0\) to the plane is
\[
 U_\alpha=\begin{pmatrix}\alpha&\sqrt{1-\alpha^2}\\0&0\end{pmatrix}.
\]
Write \(L_\alpha=c(q)I-\K_{U_\alpha,q}\). By the two-dimensional
bound, \(L_\alpha\succeq0\). The two eigenvalues of \(U_\alpha\) are
\(\alpha,0\), so \eqref{eq:det2} gives
\[
 \det L_\alpha=4k^4t^2\alpha^4/D^4.
\]
We next bound the product of the three largest eigenvalues of \(L_\alpha\).
For a Hermitian \(4\times4\) matrix \(L\), let \(e_3(L)\) be the sum of
its four principal minors of order three, equivalently the sum of the
four triple products of its eigenvalues. In the Gram factorisation
\eqref{eq:schur-gram}, set \(a=\alpha\), \(b=0\) and
\(z=\sqrt{1-\alpha^2}\). Summing the principal minors of
\(\mathcal C_t^*\mathcal C_t=D L_\alpha\) in those coordinates gives
\[
 D^3 e_3(L_\alpha)=
2 k^2 \bigl(\ell(1-t)^2+4t\alpha^2(\ell+t\alpha^2)\bigr)
 .
\]
Here \(t<0\) and \(\ell+t\alpha^2\ge1+t+t^2>0\), so
\(e_3(L_\alpha)\le e_3(L_0)\). For \(\alpha>0\) all four eigenvalues
are positive by the determinant formula. The product of the three
largest is at most \(e_3(L_\alpha)\). Using \(|q|D=1-2t-t^2\), we obtain
\[
 \lambda_{\min}(L_\alpha)\ge
 \frac{\det L_\alpha}{e_3(L_0)}=C_q\alpha^4,\qquad
 C_q:=\frac{2 k^2t^2}{D\ell(1-t)^2}=4|q|b_q .
\]
At \(\alpha=0\) the three positive eigenvalues are \(2\ell/D\),
\(k^2/D\) and \((1-t)^2/D\) by \eqref{eq:schur-gram}. Their product
is \(e_3(L_0)\). By continuity, \(\lambda_{\min}(L_\alpha)/\alpha^4\)
therefore tends to \(C_q\) as \(\alpha\downarrow0\).

Outside the plane, \eqref{eq:support-remainder} gives a deficit of
at least \((c(q)-1)\|B-PBP\|_{\F}^2\). Since \(c(q)-1=2t^2/D\)
and \(k^2\le\ell(1-t)^2\), we have \(c(q)-1\ge C_q\).
Thus \(c(q)I-\K_{A_0,q}\succeq C_q\alpha^4 I\) in every dimension.
The limit at zero shows that \(C_q\) is the best coefficient of
\(\alpha^4\) in this estimate at rank one.

It remains to compare \(A\) with \(A_0\). We have
\(\|A-A_0\|_{\op}=s_2(A)\), and estimating each term in \eqref{eq:K}
in the operator norm induced by the Frobenius norm gives
\[
 \|\K_{A,q}-\K_{A_0,q}\|_{\F\to\F}
 \le (1+|q|+|1+q|)(\|A\|_{\op}+\|A_0\|_{\op})\|A-A_0\|_{\op}
 =4|q|s_2(A).
\]
The hypothesis makes this perturbation strictly smaller than
\(4|q|b_q\alpha^4=C_q\alpha^4\). Thus \(c(q)I-\K_{A,q}\)
is positive definite. Rescaling \(A\) proves the stated estimate.
\end{proof}

If \(s_2(A)/s_1(A)\to0\) along a sequence violating the one-sided
Ky Fan bound at a fixed \(q<-1\), the proposition forces
\(|u^*v|\to0\). In the three-dimensional example of
Section~\ref{sec:projection-failure}, the overlap is \(1/\sqrt2\), so
the strict estimate holds as soon as \(d/s<b_q/4\). At \(q=-2\) we have
\(t=3-\sqrt{10}\) and \(b_{-2}=(11\sqrt{10}-20)/2880\approx0.00513370\).

The formula for \(b_q\) also gives its behaviour at both ends of the
parameter interval. As \(q\to-1^-\), the identity \((q+1)D=4t\) gives
\(b_q\sim t^2/2\sim(q+1)^2/32\). As \(q\to-\infty\), substituting the
limiting value \(t=1-\sqrt2\) gives \(b_q\to(3\sqrt2-4)/32\).
The dependence on \(q\) is nonmonotone. At \(q=-7\) we have \(t=-1/3\)
and \(b_{-7}=9/1120\), which exceeds both limits.

\begin{remark}[Fourth-order behaviour at the square-zero limit]
\label{rem:quartic-loss}
Fix \(q<-1\) and \(n\ge3\). In the notation of
Proposition~\ref{thm:local-two} and its proof, set \(k=1+t\),
\(D=1+2t-t^2\) and \(\ell=1+t^2\). As \(z\to+\infty\), the smallest
coefficient of \(\|Z\|_{\F}^2\) in the transverse quadratic form
\eqref{eq:local-hessian} satisfies
\begin{equation}\label{eq:local-fourth-order}
 \frac{\lambda_{\min}(N_0)}{\|X_0\|_{\F}^2}
 \sim
\frac{t^2(2+t^2k^2)}{D\ell}
\,z^{-4}.
\end{equation}
For the Frobenius-normalised blocks \(T_z\), this coefficient vanishes
to fourth order in the distance to \(E_{12}\). The spectral gap along
the rank-one family \(U_\alpha\) has the same order in that distance.
\end{remark}

\begin{proof}
The matrices in \eqref{eq:local-two-matrix} satisfy
\(X_0/z^3\to\operatorname{diag}(1,-t)\), \(W_0/z^2\to E_{11}\)
and \(V_0/z^4\to(h+qt)E_{12}\). The formula therefore gives a diagonal
limit for \(N_0/z^6\). Writing \(c=c(q)\), its entries are
\[
 c\ell-1-\frac{h^2}{c-q}-\frac{(h+qt)^2}{c}=0,
 \qquad c\ell-t^2=\frac{k^2+2t^4}{D}>0,
\]
using \(Dc=k^2\), \(Dh=2t\) and \(Dq=t^2+2t-1\).
In \eqref{eq:local-det-factor}, the limits
\(\chi_q/z^4\to c(c-q)\) and \(\chi_1/z^4\to c(c-1)\), together with
\(c-q=2/D\) and \(c-1=2t^2/D\), give \(\det N_0/z^8\to t^2a/D^2\).
Dividing this determinant by \(\lambda_{\max}(N_0)\|X_0\|_{\F}^2\)
and substituting \(a=(t^2 k^2+2)(2t^4+k^2)\) yields
\eqref{eq:local-fourth-order}.

Scaling the base block by \(r>0\) preserves the transverse coefficient,
since \(\mu(rT_0,\varepsilon Z,0)=r^2\mu(T_0,\varepsilon Z/r,0)\).
For \(T_z=T_0/\sqrt{\ell+z^2}\), we have
\[
 \|T_z-E_{12}\|_{\F}^2=2(1-z/\sqrt{\ell+z^2})\sim\ell z^{-2}.
\]
Along the rank-one family, \(\|U_\alpha-E_{12}\|_{\F}\sim\alpha\),
so the equivalent in the proof of Proposition~\ref{prop:near-rank-one}
gives the last assertion.
\end{proof}

\begin{corollary}[Local bound near matrices supported on a plane]
\label{cor:local-support-plane}
Fix \(q<-1\) and \(n\ge2\). Suppose \(A_0\in M_n(\C)\) satisfies
\(A_0^2\ne0\) and \(\dim(\Ran A_0+\Ran A_0^*)\le2\).
There is an open neighbourhood \(\mathcal N\) of \(A_0\) in \(M_n(\C)\)
such that \(f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2\) for every
\(A\in\mathcal N\) and every \(B\in M_n(\C)\).
\end{corollary}
\begin{proof}
Choose a plane containing both ranges and write \(A_0=T\oplus0\)
in the corresponding orthogonal decomposition. If \(T\) has no
nonzero equality partner, Theorem~\ref{thm:two-dimensional} gives
\(c(q)\|T\|_{\F}^2 I-\K_{T,q}\succ0\). The other partner blocks have
a strictly positive lower bound by \eqref{eq:support-remainder}, since
\(c(q)\|T\|_{\F}^2-\|T\|_{\op}^2>0\). As \(S_2(A_0)=\|T\|_{\F}^2\),
the entire deficit \(c(q)S_2(A_0)I-\K_{A_0,q}\) is positive definite.
Both \(S_2(A)\) and \(\K_{A,q}\) depend continuously on \(A\), so
this strict bound persists in an open neighbourhood of \(A_0\).

If \(T\) admits an equality partner, its eigenvalues are
\(\lambda,-t\lambda\) by Theorem~\ref{thm:two-dimensional}.
Here \(t\ne0\), and \(\lambda=0\) would imply \(T^2=0\) by
Cayley--Hamilton. Thus \(T\) is invertible and
Proposition~\ref{thm:local-two} applies.
\end{proof}
For fixed \(q,n\), let \(K\) be a compact set of matrices satisfying
the hypotheses of Corollary~\ref{cor:local-support-plane}. The union
of the neighbourhoods supplied by the corollary is open and contains
\(K\), so \(K\) lies at positive Frobenius distance from the complement of that union.
This gives a common neighbourhood radius, in particular for the blocks
\(T_z\oplus0\) with \(|z|\le R\) for any fixed \(R\ge0\).

\subsection*{Open questions}

\begin{enumerate}
\item Does the upper bound \eqref{eq:conj} hold for all \(q<-1\)?
Equivalently, does the lower bound \eqref{eq:open-reciprocal} hold
throughout \(-1<p<0\)? The necessary conditions
\eqref{eq:open-singular-tail} and \eqref{eq:open-commutator-window}
restrict where a violation might occur.

\item Does the one-sided Ky Fan bound
\begin{equation}\label{eq:open-kyfan}
 f(A,B;q)\le c(q)S_2(A)\|B\|_{\F}^2
\end{equation}
hold for every \(q<-1\) and all pairs of complex matrices of the
same size? By \eqref{eq:adjoint}, an affirmative answer would give
both upper bounds in \eqref{eq:two-singular-bound}. When
\(\rank A\le2\), \eqref{eq:open-kyfan} is exactly the original
Frobenius inequality for that first argument. This covers all rank-one
matrices and all nilpotent matrices of rank two by
Corollary~\ref{sx:lr:rank-one-support} and Theorem~\ref{nx:theorem}.
In higher rank, Theorem~\ref{thm:binormal} covers coincident or
orthogonal leading singular directions, including binormal matrices
and weighted partial permutations. The bound passes to orthogonal
sums of admissible blocks by Corollary~\ref{sx:lr:sum-classes},
and hence covers all quadratic matrices by Corollary~\ref{sx:lr:quadratic}.
The mixed-norm criterion
\eqref{eq:negative-kyfan-threshold} supplies another sufficient
condition. Corollary~\ref{cor:local-support-plane} gives the bound in a
neighbourhood of every matrix supported on a plane whose square is nonzero.
For a necessary and sufficient test at a fixed \(A,q\),
take \(U=S_2(A)\) in Theorem~\ref{thm:dual-test}.

\item At rank two, is \eqref{sx:lr:matrix-four} positive semidefinite
throughout the parameter set above? In particular, can a pair with
\(M\ne0\) attain the Frobenius bound at \(q<-1\)? Proposition~\ref{thm:local-two}
excludes such equality near each finite block \(T_z\).
The transverse coefficient tends to zero at the quartic rate
in \eqref{eq:local-fourth-order}. For \(n\ge3\), does the Ky Fan bound
hold on a neighbourhood of \(E_{12}\) in \(M_n(\C)\)? The bound at
\(E_{12}\) itself follows from Theorem~\ref{thm:square-fixed}. Up to
unitary similarity and scaling, this is the only nonzero matrix
supported on a plane whose neighbourhood remains to be treated
(Corollary~\ref{cor:local-support-plane}). For \(n=2\),
Theorem~\ref{thm:two-dimensional} covers the entire space.

\item Does the sharp lower bound at \(p=0\) hold for \(f_0\)?
Proposition~\ref{qz:lower-endpoint} identifies the Hermitian mixed
term that must be controlled.

\item Can one construct a test matrix satisfying
\eqref{eq:dual-test} for every \(q<-1\) in the region
\eqref{eq:open-singular-tail}?

\item Can the analytic proof for graded nilpotent matrices in
Section~\ref{sx:gr:section} be extended to all rank-two nilpotents?
\end{enumerate}

\clearpage

\appendix

\part*{Appendices}\addcontentsline{toc}{frontmatter}{Appendices}

\section{An explicit determinant factorisation in dimension three}
\label{app:three-paper}

For the strictly upper triangular \(3\times3\) family one can prove
Corollary~\ref{nx:dimension-three} directly, without passing to the
four-dimensional normal form. Factoring the determinant of an
\(8\times8\) matrix reduces strict positivity to the signs of fifteen
polynomials in one real variable. We give the elimination recurrence
and all coefficients so that the determinant identity and the sign
argument can be checked separately. Appendix~\ref{app:certificate}
verifies the identity by exact polynomial arithmetic on the matrix
and tables displayed here.

By Schur triangularisation, every nilpotent matrix of size three
is unitarily similar to a strictly upper triangular matrix. A common
scalar phase and a diagonal unitary similarity make its three entries
real and nonnegative. Indeed, the two successive off-diagonal phases
first make \(a,b\) nonnegative, and the final phase adjustment in the
proof of Lemma~\ref{nx:normal-form} then makes \(c\) nonnegative
while preserving \(a,b\). Thus we may write
\[
 A=\begin{pmatrix}0&a&c\\0&0&b\\0&0&0\end{pmatrix},
 \qquad a,b,c\ge0.
\]
First assume \(a,b>0\), and set
\[
 x=a^2,\qquad y=b^2,\qquad z=c^2,\qquad S=x+y+z.
\]
Use \(t,D,N\) from \eqref{nx:parameter}, and put \(\beta=2t\).
Thus \(D>0\), \(Dc(q)=(1+t)^2\), and
\[
 1-\sqrt2<t<1+\sqrt2,\qquad t>-\frac37,
\]
where the last inequality follows from \(\sqrt2<10/7\).
Let
\(\mathcal L=D(c(q)SI-\K_{A,q})\).
The standard matrix unit \(E_{13}\) lies in the kernel of
\(\K_{A,q}\), hence is an eigenvector of \(\mathcal L\) with eigenvalue
\((1+t)^2S>0\). Denote by \(L_8\) the restriction of \(\mathcal L\)
to the orthogonal complement of \(E_{13}\). By Lemma~\ref{nx:inertia}, it suffices
to prove \(\det L_8>0\).

\subsection{The matrix and a short determinant recurrence}

Write the eight diagonal entries as
\[
\begin{array}{ll}
\ell_1=2t^2(x+z)+(1+t)^2y,
 &\ell_2=(1+t)^2(x+z)+2t^2y,\\
 \ell_3=(t-1)^2x+(1+t)^2y+2t^2z,
 &\ell_4=2x+2t^2y+(1+t)^2z,\\
 \ell_5=2x+(1+t)^2(y+z),
 &\ell_6=2t^2x+2y+(t-1)^2z,\\
 \ell_7=(1+t)^2x+(t-1)^2y+2z,
 &\ell_8=(1+t)^2x+2(y+z)
.
\end{array}
\]
In the ordered basis
\((E_{11},E_{12},E_{21},E_{22},E_{23},E_{31},E_{32},E_{33})\),
direct substitution into \eqref{eq:K} gives
\[
\begingroup\setlength{\arraycolsep}{3pt}
L_8=
\begin{pmatrix}
\ell_1&-Dbc&0&\beta a^2&\beta ac&0&\beta ac&\beta c^2\\
-Dbc&\ell_2&0&0&\beta ab&0&0&\beta bc\\
0&0&\ell_3&-Dbc&0&-Nac&\beta ab&\beta bc\\
\beta a^2&0&-Dbc&\ell_4&0&0&-Nac&\beta b^2\\
\beta ac&\beta ab&0&0&\ell_5&0&0&-Nac\\
0&0&-Nac&0&0&\ell_6&-Dbc&0\\
\beta ac&0&\beta ab&-Nac&0&-Dbc&\ell_7&0\\
\beta c^2&\beta bc&\beta bc&\beta b^2&-Nac&0&0&\ell_8
\end{pmatrix}.
\endgroup
\]
The principal block on indices \(2,4,6\) is diagonal. Let \(G\)
be the block on the complementary indices \(1,3,5,7,8\), and let
\(v_1,v_2,v_3\) be the respective coupling columns from \(2,4,6\)
to those indices. Their entries are
\[
 G=
 \begin{pmatrix}
 \ell_1&0&\beta ac&\beta ac&\beta c^2\\
 0&\ell_3&0&\beta ab&\beta bc\\
 \beta ac&0&\ell_5&0&-Nac\\
 \beta ac&\beta ab&0&\ell_7&0\\
 \beta c^2&\beta bc&-Nac&0&\ell_8
 \end{pmatrix},
\]
\[
 v_1=\begin{pmatrix}-Dbc\\0\\\beta ab\\0\\\beta bc\end{pmatrix},
 \qquad
 v_2=\begin{pmatrix}\beta a^2\\-Dbc\\0\\-Nac\\\beta b^2\end{pmatrix},
 \qquad
 v_3=\begin{pmatrix}0\\-Nac\\0\\-Dbc\\0\end{pmatrix}.
\]
The pivots \(\ell_2,\ell_4,\ell_6\) are positive for \(a,b>0\)
in the parameter interval above. The Schur-complement identity is
\begin{equation}
\label{tp:schur}
 B^{(0)}=G-\frac{v_1v_1^{\mathsf T}}{\ell_2}
          -\frac{v_2v_2^{\mathsf T}}{\ell_4}
          -\frac{v_3v_3^{\mathsf T}}{\ell_6},
 \qquad
 \det L_8=\ell_2\ell_4\ell_6\det B^{(0)}.
\end{equation}
The remaining determinant can be checked in four steps using the
following elimination recurrence. If \(b^{(0)}_{ij}\) are the entries
of \(B^{(0)}\), define
\begin{equation}
\label{tp:recurrence}
 b^{(k)}_{ij}
 =\frac{b^{(k-1)}_{kk}b^{(k-1)}_{ij}
       -b^{(k-1)}_{ik}b^{(k-1)}_{kj}}{\delta_{k-1}}
 \quad(k=1,2,3,4;\ i,j>k),
\end{equation}
where \(\delta_0=1\) and
\(\delta_{k-1}=b^{(k-2)}_{k-1,k-1}\) for \(k\ge2\).
In fact \(b^{(k)}_{ij}\) is the minor of \(B^{(0)}\) on rows
\(1,\ldots,k,i\) and columns \(1,\ldots,k,j\). The determinant
identity for adjacent bordered minors gives \eqref{tp:recurrence},
so the last entry \(b^{(4)}_{55}\) is \(\det B^{(0)}\). Symmetry
leaves \(10+6+3+1=20\) entries to update. All divisions can be
performed in \(\mathbb Q(a,b,c,t)\), since the pivots are nonzero at
\(a=b=1,c=t=0\), where \(B^{(0)}\) is positive diagonal.
After cancellation the determinant identity also holds at
specialisations where an intermediate pivot vanishes.

The result is
\begin{equation}
\label{tp:determinant}
 \det L_8=
4xy(1+t)^4H
 .
\end{equation}
Here \(H=H(x,y,z;t)\). It remains to show \(H>0\) for \(x,y>0\) and \(z\ge0\). The terms
that survive at \(xy=0\) have a short explicit expression. To display
them, define
\[
F=t^2(t-1)^2(t+1)^2,\quad
 U=(t+1)^2+2t^4,\quad
 V=t^2(t+1)^2+2,\quad
 W=(t+1)^2(t^2+1)
.
\]
Then
\begin{align}
 H={}&
2F\bigl[x(x+z)^5U+y(y+z)^5V\notag\\
 &\qquad{}+z\bigl((x+z)^5+(y+z)^5-z^5\bigr)W\bigr]+xyQ
 ,
 \label{tp:H}
\end{align}
where \(Q\) is homogeneous of degree four in \(x,y,z\). To write its
coefficients, use the reversal
\(p^\#(t)=\sum_{j=0}^{12}c_{12-j}t^j\) for a polynomial
\(p(t)=\sum_{j=0}^{12}c_jt^j\), padding with zeros if necessary.
Let \(p_0,\ldots,p_8\) be the polynomials specified in the two tables
below. Then
\begin{align}
 Q={}&
p_0x^4+p_1x^3y+p_2x^2y^2+p_1^\#xy^3+p_0^\#y^4
 \notag\\
 &+z(p_3x^3+p_4x^2y+p_4^\#xy^2+p_3^\#y^3)
 \notag\\
 &+z^2(p_5x^2+p_6xy+p_5^\#y^2)
 +z^3(p_7x+p_7^\#y)+p_8z^4
 .
 \label{tp:Q}
\end{align}
For their even and odd coefficients write
\[
 p_\nu(t)=E_\nu(t^2)+tO_\nu(t^2),\qquad
 E_\nu(u)=\sum_{j=0}^6e_{\nu j}u^j,\qquad
 O_\nu(u)=\sum_{j=0}^5o_{\nu j}u^j.
\]
The two coefficient tables are
\[
\begin{array}{c|rrrrrrr}
\nu&e_{\nu0}&e_{\nu1}&e_{\nu2}&e_{\nu3}&e_{\nu4}&e_{\nu5}&e_{\nu6}\\\hline
0&2&7&20&16&40&9&2\\
1&9&32&77&122&57&30&9\\
2&14&64&114&96&114&64&14\\
3&8&30&126&114&154&40&8\\
4&26&78&322&468&298&78&26\\
5&12&62&258&290&246&80&12\\
6&25&95&479&722&479&95&25\\
7&8&76&212&284&188&88&8\\
8&2&51&54&74&54&51&2
\end{array}
\]
and
\[
\begin{array}{c|rrrrrr}
\nu&o_{\nu0}&o_{\nu1}&o_{\nu2}&o_{\nu3}&o_{\nu4}&o_{\nu5}\\\hline
0&4&4&36&0&0&4\\
1&12&48&40&76&52&12\\
2&16&52&124&124&52&16\\
3&12&60&148&112&40&12\\
4&26&198&400&448&198&26\\
5&12&180&252&312&144&12\\
6&18&298&596&596&298&18\\
7&4&216&188&260&192&4\\
8&0&112&32&32&112&0
\end{array}.
\]
In particular \(p_2^\#=p_2\), \(p_6^\#=p_6\), and \(p_8^\#=p_8\).
As a check on the normalisation, at \(a=b=1,c=t=0\) the diagonal
entries of \(L_8\) are \(1,1,2,2,3,2,2,3\), with determinant \(144\).
The table gives \(Q(1,1,0;0)=2+9+14+9+2=36\), so
\eqref{tp:determinant} gives the same value. For general parameters
\eqref{tp:schur}--\eqref{tp:recurrence} compute the left side, and
\eqref{tp:H}--\eqref{tp:Q} and the tables specify each coefficient
on the right. As an independent check of the expansion, the
program of Appendix~\ref{app:certificate} computes the characteristic
polynomial of \(L_8\) directly and compares its constant term with
the right side of \eqref{tp:determinant} coefficient by coefficient.

\subsection{Positivity of the coefficient polynomials}

For \(t\ge0\), positivity of \(p_\nu(t)\) and \(p_\nu^\#(t)\)
follows from their nonnegative coefficients and positive constant terms.
For \(-3/7\le t\le0\), write \(t=-u\), with \(0\le u\le3/7\).
For any coefficient polynomial
\(p(t)=\sum_{j=0}^{12}c_jt^j\) occurring in \eqref{tp:Q}, put
\[
 d_j=7c_{2j}-3c_{2j+1}\quad(0\le j\le6),\qquad c_{13}=0.
\]
Pairing each even power with the following odd power and using
\(c_j\ge0\) gives
\[
 p(-u)=\sum_{j=0}^6u^{2j}(c_{2j}-uc_{2j+1})
 \ge\frac17\sum_{j=0}^6d_ju^{2j}.
\]
The necessary integer calculations are recorded below. In an entry
\(r/s\), the first value concerns \(p_\nu\) and the second
\(p_\nu^\#\). A single value applies to both.
\[
\begin{array}{c|r|r|r}
\nu&d_0&d_1&\min_{2\le j\le6}d_j\\\hline
0&2&37\,/\,63&14\,/\,4\\
1&27&80\,/\,54&63\\
2&50&292&98\\
3&20&30\,/\,160&56\\
4&104&-48&182\\
5&48&-106\,/\,128&84\\
6&121&-229&175\\
7&44&-116\,/\,40&56\\
8&14&21&14
\end{array}
\]
If \(d_1\ge0\), this gives \(p(-u)\ge d_0/7>0\).
For the negative values of \(d_1\), use \(u^2\le9/49\) to obtain
\[
 p(-u)\ge\frac{49d_0+9d_1}{343}>0.
\]
The numerators for \(\nu=4,5,6,7\) are respectively
\[
4664,\qquad1398,\qquad3868,\qquad1112
.
\]
The row \(\nu=4\) applies to both reciprocal polynomials. For
\(\nu=5,7\), only the unreversed polynomial has \(d_1<0\).
Thus all fifteen coefficient polynomials of \(Q\) are positive
throughout \(t\ge-3/7\).

\subsection{Completion of the proof}

The factors \(F,U,V,W\) in \eqref{tp:H} are nonnegative, as is
\((x+z)^5+(y+z)^5-z^5\) for \(x,y,z\ge0\). Since \(x,y>0\)
and \(p_2(t)>0\), the term \(p_2(t)x^2y^2\) in \(Q\) shows that
\(Q>0\), hence \(H>0\). Equation~\eqref{tp:determinant} gives
\(\det L_8>0\). Therefore
\[
 \det\mathcal L=(1+t)^2S\det L_8>0.
\]
Lemma~\ref{nx:inertia} now makes \(\mathcal L\) positive definite.
This proves the strict CKOS inequality when \(a,b>0\), equivalently
when \(A^2\ne0\). Finally, every nonnegative triple \((a,b,c)\)
is a limit of triples with \(a,b>0\). Continuity gives the
non-strict inequality on the boundary, completing the independent
proof of Corollary~\ref{nx:dimension-three}.

\section{Exact integer-arithmetic verification}
\label{app:certificate}
The program constructs the deficit from the canonical matrix \(A\).
In dimension three it compares all 64 entries with the displayed
matrix of Appendix~\ref{app:three-paper}, reads the printed
coefficient and sign tables, and checks the determinant factorisation
as an identity over \(\mathbb Z[a,b,c,t]\). It then applies the three
changes of variable directly to the determinant in dimensions three
and four and checks the counts and coefficients in the tables below.
The same run clears the denominators in \eqref{eq:local-two-matrix}
and verifies the determinant identity and the diagonal entry at \(z=0\)
used to prove Proposition~\ref{thm:local-two}. It also checks the exact
leading coefficient in \eqref{eq:local-fourth-order} and the sum of
principal minors used in Proposition~\ref{prop:near-rank-one} against
the printed formulas.

\subsection{The coefficient test in dimension four}
\label{nx:four-certificate}
For the canonical \(N_4\) in \eqref{nx:canonical}, write \(P_4=\det H_4\)
as in Lemma~\ref{nx:arithmetic}. Each \(E_{ij}\) gives a
column of \(\mathcal L_t\) by \eqref{nx:polynomial-operator}. Delete
the rows and columns for \(E_{13},E_{14}\). The constant term of the
characteristic polynomial of the resulting even-dimensional matrix
equals its determinant \(P_4\). Computation in the integer polynomial
ring gives degree \(28\) in \(t\) and homogeneity of degree \(28\) in
\(a,b,c,d\). Grouping the terms by powers of the weights gives \(546\)
weight monomials, each with even exponents.

For each of the three changes of variable in Lemma~\ref{nx:arithmetic},
clear the denominators by defining
\[
\begin{aligned}
 P_-(a,b,c,d,u)&=(2+2u)^{28}P_4\left(a,b,c,d,-\frac{u}{2+2u}\right),\\
 P_0(a,b,c,d,u)&=(1+u)^{28}P_4\left(a,b,c,d,\frac{u}{1+u}\right),\\
 P_+(a,b,c,d,u)&=P_4(a,b,c,d,1+u).
\end{aligned}
\]
Consider one weight monomial with coefficient
\(p(t)=\sum_{i=0}^{28}\alpha_i t^i\) in \(P_4\). Write \(\alpha_j^-\),
\(\alpha_j^0\) and \(\alpha_j^+\) for the coefficients of \(u^j\)
for the same monomial after the three substitutions. Expanding the
binomial powers gives, for \(0\le j\le28\),
\[
\begin{aligned}
 \alpha^-_j&=\sum_{i=0}^{j}\alpha_i(-1)^i2^{28-i}\binom{28-i}{j-i},
 &\alpha^0_j&=\sum_{i=0}^{j}\alpha_i\binom{28-i}{j-i},\\
 \alpha^+_j&=\sum_{i=j}^{28}\alpha_i\binom{i}{j}.
\end{aligned}
\]
The program computes all these integers and checks that each is
nonnegative. For a monomial \(\mu\), let \([\mu]P_\bullet\) denote its
coefficient, taking every unlisted exponent to be zero. The rightmost
columns give the two positive coefficients used in the proof.
\[
\begin{array}{c|r|r|r}
 &\text{positive coefficients}&[a^{14}b^{14}]P_\bullet &[b^{14}d^{14}]P_\bullet\\\hline
P_-&15086&392989507584&392989507584\\
 P_0&14830&1464&1464\\
 P_+&14830&3085959168&4227858432
\end{array}
\]

\subsection{A separate certificate in dimension three}
\label{nx:three-certificate}

For comparison with the factorisation in Appendix~\ref{app:three-paper},
we apply the coefficient test directly to its \(8\times8\) determinant.
Write
\[
 A_3=\begin{pmatrix}0&a&c\\0&0&b\\0&0&0\end{pmatrix},
 \qquad a,b,c\ge0,\qquad S_3=a^2+b^2+c^2,
\]
and, for a real parameter \(t\), put \(D=1+2t-t^2\) and
\(N=t^2+2t-1\). The corresponding polynomial operator is
\[
\begin{aligned}
 \mathcal L_t^{(3)}(X)
 ={}&(1+t)^2S_3X-DXA_3A_3^{\mathsf T}
       -NA_3^{\mathsf T}A_3X\\
 &+2t(A_3XA_3^{\mathsf T}+A_3^{\mathsf T}XA_3).
\end{aligned}
\]
The standard matrix unit \(E_{13}\) is an eigenvector with eigenvalue
\((1+t)^2S_3\). Let \(H_3(a,b,c,t)\) be the matrix of the restriction
to the orthogonal complement of \(E_{13}\), with the remaining eight
matrix units ordered by rows, and set \(P_3=\det H_3\). Thus \(H_3\) is
the matrix \(L_8\) of Appendix~\ref{app:three-paper}. For independent
indeterminates \(a,b,c,t\), the program checks that \(E_{13}\) is the
only matrix unit that spans an invariant line.

The polynomial \(P_3\) is homogeneous of degree \(16\) in the weights
and has degree \(16\) in \(t\). Grouping it by powers of \(a,b,c\)
gives \(28\) weight monomials, all with even exponents. The same
integer binomial transformations used for the four-dimensional
determinant, now with degree \(16\), yield the following counts and
the coefficient that ensures strict positivity.
\[
\begin{array}{c|c|r|r}
 t&\text{multiplier}&\text{positive coefficients}
   &[a^8b^8u^0]\\\hline
-u/(2+2u)&(2+2u)^{16}&450&3670016\\
 u/(1+u)&(1+u)^{16}&424&56\\
 1+u&1&424&55296
\end{array}
\]
Each of the other coefficients is also nonnegative.

The positive coefficient of \(a^8b^8u^0\) proves
\[
 P_3(a,b,c,t)>0
 \qquad(a,b>0,\ c\ge0,\ t>-1/2).
\]
For the parameter \(t\) associated with \(q\) in
\eqref{nx:parameter}, the omitted scalar eigenvalue is positive.
Lemma~\ref{nx:inertia} therefore gives
\[
 f(A_3,B;q)
 <c(q)(a^2+b^2+c^2)\|B\|_{\F}^2
 \qquad(a,b>0,\ B\ne0).
\]
Continuity supplies the non-strict inequality when \(ab=0\).
The phase reduction at the start of Appendix~\ref{app:three-paper}
covers complex nilpotent matrices, completing this second verification
in dimension three.

\subsection{Complete program}
The script \texttt{anc/verify\_ckos.py} is printed below and has been
tested with Python 3.12 and SymPy 1.14. From the directory containing
\texttt{CKOS\_synthesis\_v10.tex}, run \texttt{python anc/verify\_ckos.py}.
If the manuscript has a different name, pass its path as an argument.
The program reads the displayed entries, formulas and table rows between
paired \texttt{ckos} comments in the \LaTeX{} source. Its comparisons
thus use the numbers in the manuscript itself. The source compiles
independently of the program.
\lstset{basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true,
 lineskip=-0.25pt,showstringspaces=false,breaklines=true,breakatwhitespace=true,
 aboveskip=1ex,belowskip=1ex}
\begin{lstlisting}
"""Check the printed local and nilpotent determinant calculations.
Run from the project root: python anc/verify_ckos.py [path-to-manuscript.tex]
Requires Python 3.10+ and SymPy. All polynomial arithmetic is exact.
"""

import re
import sys
from collections import defaultdict
from math import comb
from pathlib import Path
import sympy as sp
from sympy.polys.matrices import DomainMatrix


def require(condition, message):
    if not condition:
        raise ValueError(message)


def printed_data(source):
    pattern = r"^%<ckos:(\w+)>\n(.*?)^%</ckos:\1>$"
    pairs = re.findall(pattern, source, re.M | re.S)
    require(len(dict(pairs)) == len(pairs), "Duplicate data block.")
    return dict(pairs)


def rows(block):
    return [[s.strip() for s in row.split("&")]
            for row in block.strip().split(r"\\") if row.strip()]


def polynomial(tex, variables):
    """Read sums, products and integer powers in marked displays."""
    raw = "".join(tex.split())
    for mark in (r"\notag", r"\\", r"\qquad", r"\quad",
                 r"\bigl", r"\bigr", "&", "{}"):
        raw = raw.replace(mark, "")
    raw = raw.replace("[", "(").replace("]", ")")
    raw = re.sub(r"\\frac\{([^{}]+)\}\{([^{}]+)\}", r"((\1)/(\2))", raw)
    names = sorted(variables, key=len, reverse=True)
    pattern = "|".join(map(re.escape, names)) + r"|\d+|[()+^/-]"
    tokens = re.findall(pattern, raw)
    require("".join(tokens) == raw, f"Unsupported notation: {raw}")
    # Build an expression solely from generated names and arithmetic.
    alias = {name: "v" + str(i) for i, name in enumerate(names)}
    expression, prev = [], None
    for tok in tokens:
        factor = tok.isdigit() or tok in alias
        if (factor or tok == "(") and (
            prev in alias or (prev and prev.isdigit()) or prev == ")"
        ):
            expression.append("*")
        expression.append("**" if tok == "^" else alias.get(tok, tok))
        prev = tok
    local = {alias[k]: v for k, v in variables.items()}
    return sp.sympify("".join(expression), locals=local)


def assignments(block, variables):
    for cell in re.split(r"&|,|\\\\", block.replace(r"\quad", "")):
        if cell.strip():
            name, rhs = cell.split("=")
            variables[name.strip()] = polynomial(rhs, variables)


def reduced_deficit(n):
    """Build the polynomial operator from its action on matrix units."""
    a, b, c, d, t = sp.symbols("a b c d t")
    weights = (a, b, c) if n == 3 else (a, b, c, d)
    A = sp.zeros(n)
    A[0, 1], A[1, 2], A[0, 2] = a, b, c
    if n == 4:
        A[0, 3] = d
    S = sum(w**2 for w in weights)
    D, N = 1 + 2*t - t**2, t**2 + 2*t - 1
    columns = []
    for i in range(n):
        for j in range(n):
            X = sp.zeros(n)
            X[i, j] = 1
            image = ((1+t)**2*S*X - D*X*A*A.T - N*A.T*A*X
                     + 2*t*(A*X*A.T + A.T*X*A))
            columns.append(sp.Matrix(list(image)))
    matrix = sp.Matrix.hstack(*columns)
    require(matrix == matrix.T, "The operator must be symmetric.")
    removed = (2,) if n == 3 else (2, 3)
    for j in range(n*n):
        isolated = all(matrix[i, j] == 0 for i in range(n*n) if i != j)
        require(isolated == (j in removed), "Unexpected invariant line.")
        if isolated:
            require(matrix[j, j] == (1+t)**2*S, "Wrong scalar block.")
    kept = [j for j in range(n*n) if j not in removed]
    return matrix.extract(kept, kept), weights, t


def grouped_determinant(matrix, weights, t):
    domain = DomainMatrix.from_Matrix(matrix).to_dense()
    # Matrices here have even order.
    determinant = domain.charpoly()[-1]
    order = [domain.domain.symbols.index(v) for v in (*weights, t)]
    grouped = defaultdict(dict)
    for monomial, coeff in determinant.to_dict().items():
        *powers, power_t = [monomial[j] for j in order]
        require(sum(powers) == 2*matrix.rows and all(
                j % 2 == 0 for j in powers), "Wrong weight powers.")
        grouped[tuple(powers)][power_t] = int(coeff)
    return grouped


def verify_factorisation(data, matrix, weights, t, grouped):
    a, b, c = weights
    values = dict(a=a, b=b, c=c, t=t, x=a*a, y=b*b, z=c*c,
                  D=1+2*t-t*t, N=t*t+2*t-1)
    values[r"\beta"] = 2*t
    assignments(data["diagonals"], values)
    entries = [[polynomial(v, values) for v in row]
               for row in rows(data["matrix"])]
    difference = sp.Matrix(entries) - matrix
    require(all(sp.expand(v) == 0 for v in difference),
            "An entry of the printed reduced matrix is incorrect.")

    even, odd, bounds = [rows(data[k]) for k in ("even", "odd", "bounds")]
    require(len(even) == len(odd) == len(bounds) == 9, "Wrong table size.")
    margins = {}
    for index, (erow, orow, brow) in enumerate(zip(even, odd, bounds)):
        require(all(int(r[0]) == index for r in (erow, orow, brow)),
                "Wrong row index.")
        require([len(erow), len(orow), len(brow)] == [8, 7, 4],
                "Wrong number of columns.")
        coeff = [0]*13
        coeff[::2], coeff[1::2] = map(int, erow[1:]), map(int, orow[1:])
        for side, seq in enumerate((coeff, coeff[::-1])):
            name = "p_" + str(index) + (r"^\#" if side else "")
            values[name] = sum(v*t**j for j, v in enumerate(seq))
            require(min(seq) >= 0 and seq[0] > 0, "Sign at positive t.")
            d = [7*seq[j] - 3*(seq[j+1] if j < 12 else 0)
                 for j in range(0, 13, 2)]
            for actual, field in zip((d[0], d[1], min(d[2:])), brow[1:]):
                pair = field.replace(r"\,", "").split("/")
                require(len(pair) <= 2 and actual == int(pair[
                        side if len(pair) == 2 else 0]), "Sign table mismatch.")
            require(min(d[2:]) >= 0 and d[0] > 0, "Lower bound failed.")
            if d[1] < 0:
                margin = 49*d[0] + 9*d[1]
                require(margin > 0, "Negative-interval test failed.")
                margins.setdefault(index, set()).add(margin)
        if index in (2, 6, 8):
            require(coeff == coeff[::-1], "Wrong reciprocal symmetry.")
    actual = [sorted(margins[k]) for k in sorted(margins)]
    printed = [int(v) for v in re.findall(r"\d+", data["margins"])]
    require(actual == [[v] for v in printed], "Mismatch in sign margins.")
    assignments(data["factors"], values)
    for name in ("Q", "H"):
        values[name] = polynomial(data[name], values)
    predicted = sp.Poly(polynomial(data["det"], values), *weights, t)
    coeffs = {w + (j,): v for w, row in grouped.items()
              for j, v in row.items()}
    require(predicted.as_dict() == coeffs, "Determinant identity failed.")
    print("Appendix A: all matrix entries, tables and polynomial identity OK.")


def transforms(degree):
    """Images of t**i on the three intervals, in ascending powers of u."""
    out = []
    for chart in range(3):
        matrix = [[0]*(degree+1) for _ in range(degree+1)]
        for i in range(degree+1):
            if chart == 2:
                for j in range(i+1):
                    matrix[i][j] = comb(i, j)
            else:
                factor = (-1)**i * 2**(degree-i) if chart == 0 else 1
                for j in range(i, degree+1):
                    matrix[i][j] = factor*comb(degree-i, j-i)
        out.append(matrix)
    return out


def verify_charts(data, n, grouped, size):
    degree = 2*size
    require(len(grouped) == (28 if n == 3 else 546)
            and max(max(row) for row in grouped.values()) == degree,
            "Unexpected monomial count or degree.")
    witness = ([(8, 8, 0)] if n == 3 else
               [(14, 14, 0, 0), (0, 14, 0, 14)])
    table = rows(data["table" + str(n)])
    require(len(table) == 3, "The three intervals are required.")
    for number, matrix in enumerate(transforms(degree)):
        positive, constant = 0, {}
        for w, row in grouped.items():
            converted = [sum(v*matrix[i][j] for i, v in row.items())
                         for j in range(degree+1)]
            require(min(converted) >= 0, "Negative coefficient.")
            positive += sum(v > 0 for v in converted)
            constant[w] = converted[0]
        result = [positive] + [constant[w] for w in witness]
        printed = [int(v) for v in table[number][-len(result):]]
        require(result == printed and min(result) > 0,
                "Wrong printed count or strict-positivity coefficient.")
        print("n =", n, "interval", number+1, ":", result)


def verify_local(data):
    """Clear the denominators in the local 2-by-2 Hessian matrix."""
    ring = sp.QQ.poly_ring("t", "z")
    t, z = ring.gens
    k, y, ell = 1+t, z*z, 1+t*t
    D, Dq = 1+2*t-t*t, t*t+2*t-1
    I = DomainMatrix.eye(2, ring).to_dense()
    T = DomainMatrix.from_list([[1, z], [0, -t]], ring)
    X = DomainMatrix.from_list([[z*(1-t*t+y), -2*t*y],
        [-k*k*(ell+y), -t*z*(t*t+y-1)]], ring)
    W, Xt = T*T.transpose(), X.transpose()
    Dlambda = k*k*(ell+y)
    C, E = I*Dlambda-W*Dq, I*Dlambda-W*D
    P = C.det()*E.det()
    DV = X*T*(2*t)-T*X*Dq
    norm_sq = sum(x*x for row in X.to_list() for x in row)
    # Q = D*P*N_0. The adjugates below are over QQ[t,z].
    Q = (I*(k*k*norm_sq)-Xt*X*D)*P
    Q -= Xt*W*C.adjugate()*X*(4*t*t*E.det())
    Q -= DV*E.adjugate()*DV.transpose()*C.det()

    t_expr = t.as_expr()
    values = {"t": t_expr, "k": k.as_expr(), "y": y.as_expr(),
              r"\ell": ell.as_expr(), "D": D.as_expr(),
              r"\xi": -t_expr-1/t_expr-sp.Rational(5, 2)}
    for name in ("a", "b", "d"):
        values[name] = sp.cancel(polynomial(data["local"+name], values))
    expected = ring.from_sympy(polynomial(data["localdet"], values))
    # D^6*chi_q*chi_1*det(N_0) equals det(Q)/P.
    require(Q.det() == P*expected, "Local determinant identity failed.")
    anchor = polynomial(data["localanchor"], values)
    numerator = Q[0, 0].element.evaluate(z, 0).as_expr()
    denominator = (D*P).evaluate(z, 0).as_expr()
    require(sp.cancel(numerator-denominator*anchor) == 0,
            "Local diagonal entry at z=0 is incorrect.")
    # det(N_0)/(tr(N_0)*||X_0||^2) = expected/(D*tr(Q)*norm_sq).
    # Compare the leading coefficients in z, retaining t as a symbol.
    z_expr = z.as_expr()
    numerator = sp.Poly(expected.as_expr(), z_expr)
    trace_q = Q[0, 0].element + Q[1, 1].element
    denominator = sp.Poly((D*trace_q*norm_sq).as_expr(), z_expr)
    rate = polynomial(data["localrate"], values)
    require(denominator.degree()-numerator.degree() == 4
            and sp.cancel(numerator.LC()-rate*denominator.LC()) == 0,
            "Incorrect fourth-order coefficient.")
    print("Local determinant, diagonal entry and fourth-order coefficient OK.")


def verify_rank_one_gap(data):
    """Check the third symmetric function from the two-dimensional Gram factor."""
    t, alpha, z = sp.symbols("t alpha z")
    k, ell = 1+t, 1+t*t
    root_two = sp.sqrt(2)
    factor = sp.Matrix([
        [root_two*t*z, root_two*z, root_two*alpha, 0],
        [0, 0, 0, root_two*t*alpha],
        [0, k*alpha, -k*z, 0],
        [k*alpha, 0, 0, (1-t)*z],
    ])
    gram = factor.T*factor
    minors = sum(gram.minor_submatrix(i, i).det() for i in range(4))
    values = {"t": t, "k": k, r"\ell": ell, r"\alpha": alpha}
    expected = polynomial(data["rankeThree"], values)
    error = sp.rem(minors-expected, z*z+alpha*alpha-1, z)
    require(sp.expand(error) == 0, "Incorrect rank-one gap identity.")
    print("Rank-one gap identity OK.")


def main(path):
    data = printed_data(path.read_text(encoding="utf-8"))
    for n in (3, 4):
        matrix, weights, t = reduced_deficit(n)
        grouped = grouped_determinant(matrix, weights, t)
        if n == 3:
            verify_factorisation(data, matrix, weights, t, grouped)
        verify_charts(data, n, grouped, matrix.rows)
    verify_local(data)
    verify_rank_one_gap(data)
    print("All exact checks passed.")


if __name__ == "__main__":
    default = Path(__file__).resolve().with_name("CKOS_synthesis_v10.tex")
    if default.parent.name == "anc" and not default.is_file():
        default = default.parent.parent / default.name
    main(Path(sys.argv[1]) if len(sys.argv) > 1 else default)
\end{lstlisting}

\clearpage

\phantomsection

\end{document}